\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amssymb,lmodern,microtype}
\usepackage[textwidth=145mm,textheight=240mm,headheight=14pt,
            headsep=14pt,hcentering,vcentering]{geometry}
\usepackage{graphicx,needspace,placeins,enumitem,etoolbox}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,shapes.geometric}
\definecolor{linkink}{RGB}{27,61,123}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=linkink,
            citecolor=linkink,urlcolor=linkink,bookmarksnumbered=true,
            pdfdisplaydoctitle=true]{hyperref}
\hypersetup{
  pdftitle={Dimensions of fast escaping sets in direct tracts},
  pdfauthor={Weiwei Cui and Xing-Yu Li},
  pdfsubject={Questions 9.8, 9.9, 9.10 and 9.14 of Bergweiler and Rempe on the escaping set in transcendental dynamics},
  pdfkeywords={Transcendental entire functions, direct tracts, fast escaping set, Hausdorff dimension, packing dimension, Wiman--Valiron theory}}

\definecolor{branchblue}{RGB}{36,82,124}
\definecolor{centreteal}{RGB}{39,111,103}
\definecolor{excludedred}{RGB}{142,66,58}

\definecolor{figink}{HTML}{26374A}
\definecolor{figframe}{HTML}{D3DEE7}
\definecolor{figbrown}{HTML}{8D551F}
\definecolor{figpurple}{HTML}{715394}
\tikzset{
  diagram/.style={x=1cm,y=1cm,font=\footnotesize,text=figink,
    >={Latex[length=2mm,width=1.35mm]}},
  panel/.style={draw=figframe,line width=.6pt,rounded corners=2pt},
  heading/.style={anchor=north west,inner sep=0pt,
    font=\footnotesize\headingfont,text=figink},
  map/.style={->,draw=figink,line width=.7pt},
  guide/.style={draw=figink!50,line width=.45pt,densely dashed},
  leader/.style={draw=figink!55,line width=.4pt},
  tract/.style={fill=centreteal!9,draw=centreteal,line width=.6pt},
  hole/.style={fill=white,draw=centreteal,line width=.5pt},
  source/.style={fill=centreteal!38,draw=centreteal!85!black,line width=.45pt},
  image/.style={fill=branchblue!8,draw=branchblue,line width=.55pt}}

\makeatletter
\g@addto@macro\@adjustvertspacing{%
  \abovedisplayskip=8.5pt plus 2pt minus 2pt
  \belowdisplayskip=8.5pt plus 2pt minus 2pt
  \abovedisplayshortskip=3pt plus 1pt
  \belowdisplayshortskip=6pt plus 2pt minus 1pt\relax}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-19pt plus -4pt minus -3pt}{10pt plus 2pt minus 1pt}%
  {\normalfont\large\scshape\centering}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-15pt plus -3pt minus -2pt}{7pt plus 1pt minus 1pt}%
  {\normalfont\bfseries\def\@secnumfont{\bfseries}}}
\renewcommand{\@captionfont}{\normalfont\footnotesize}
\renewcommand{\@captionheadfont}{\normalfont\footnotesize\scshape}
\patchcmd{\@maketitle}{\topskip42\p@}{\topskip22\p@}{}{}
\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@19\p@}{}{}
\patchcmd{\@settitle}{\baselineskip14\p@}{\large\baselineskip16\p@}{}{}
\patchcmd{\proof}{\topsep6\p@\@plus6\p@}{\topsep10\p@\@plus2\p@\@minus1\p@}{}{}
\makeatother
\newcommand{\headingfont}{\sffamily\bfseries}
\newcommand{\runin}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\allowdisplaybreaks[1]
\setlist[itemize]{label=\textbullet,leftmargin=1.65em,topsep=6pt,itemsep=3pt,parsep=0pt}

\newtheoremstyle{result}{11pt plus 2pt minus 2pt}{11pt plus 2pt minus 2pt}
  {\itshape}{}{\bfseries}{.}{.55em}{}
\newtheoremstyle{exposition}{11pt plus 2pt minus 2pt}{11pt plus 2pt minus 2pt}
  {\normalfont}{}{\bfseries}{.}{.55em}{}
\newtheoremstyle{observation}{10pt plus 2pt minus 2pt}{10pt plus 2pt minus 2pt}
  {\normalfont}{}{\itshape}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{exposition}

\theoremstyle{observation}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\diam}{\operatorname{diam}}

\newcommand{\hdim}{\dim_{\mathrm H}}
\newcommand{\pdim}{\dim_{\mathrm P}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\calI}{\mathcal I}
\newcommand{\calD}{\mathcal D}

\newcommand{\MD}{M_D}
\newcommand{\AD}{A_R(f,D)}
\newcommand{\ann}[2]{\{z:#1<|z|<#2\}}

\newcommand{\eps}{\varepsilon}
\title[Dimensions of fast escaping sets]{Dimensions of fast escaping sets in direct tracts}
\author{Weiwei Cui}
\address{Research Center for Mathematics and Interdisciplinary Sciences,
Shandong University, Qingdao, 266237, China}
\email{weiwei.cui@sdu.edu.cn}
\author{Xing-Yu Li}
\address{Department of Mathematics, The University of Manchester,
Oxford Road, Manchester M13 9PL, United Kingdom}
\email{xingyu.li@manchester.ac.uk}
\AtBeginDocument{\begingroup\small\setbox0=\hbox{\(x_1\)}\endgroup}
\begin{document}
\begin{abstract}
The fast escaping set \(A(f)\) of every transcendental entire function
\(f\) has packing dimension two. If the maximum modulus satisfies
\(\log\log M(r,f)\le(\log r)^{q+o(1)}\) for some \(q\ge1\),
then \(\hdim A(f)\ge1+1/q\). In particular, \(\hdim A(f)=2\) if
\(f\) has finite order. These results answer
Questions~9.8, 9.9, 9.10 and~9.14 of Bergweiler and Rempe.
Our proof uses an estimate for the Dirichlet integral of a subharmonic
function associated with a direct tract. For entire functions of finite order, we give a second proof
using the Nevanlinna characteristic.

The same dimension bounds hold for fast escape within any direct tract or union
of direct tracts, with the maximum modulus taken over the chosen set.
For any finite family of direct tracts, we may even prescribe an arbitrary
itinerary, measuring escape at each step by the maximum modulus
in the prescribed tract.

If \(f\) has no multiply connected Fatou components, both dimension bounds
hold for the fast escaping points in the Julia set. We also show that
the fast escaping set of any finite composition of transcendental
entire functions of finite order has Hausdorff dimension two.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

For a transcendental entire function \(f\), write
\[
 M(r)=M(r,f)=\max_{|z|=r}|f(z)|,\qquad
 I(f)=\{z:|f^n(z)|\to\infty\}.
\]
Eremenko~\cite[Theorem~1]{Eremenko} proved that the
\emph{escaping set} \(I(f)\) is never empty. This paper
concerns the Hausdorff dimension \(\hdim\) and the packing dimension
\(\pdim\) of \(I(f)\) and of its subset of points which escape as fast as
possible. The definitions are recalled in Section~\ref{growthsub}.

Let \(M^n\) denote the \(n\)-th iterate of \(M\), with
\(M^0(r)=r\). Following Rippon and
Stallard~\cite[\S\S1--2]{RSFast}, choose \(R>0\) with \(M(r)>r\) for
\(r\ge R\) and define the \emph{fast escaping set} \(A(f)\) by
\[
 A_R(f)=\{z:|f^n(z)|\ge M^n(R)\text{ for all }n\ge0\},
 \qquad A(f)=\bigcup_{m\ge0}f^{-m}(A_R(f)).
\]
Clearly, \(A(f)\subset I(f)\).
The definition agrees with that of Bergweiler and
Hinkkanen~\cite[\S4]{BH} (see~\cite[\S2]{RSFast}). It is independent
of \(R\), since
\(A_{R'}(f)\subset A_R(f)\subset f^{-k}(A_{R'}(f))\) if \(R'>R\) and
\(M^k(R)\ge R'\).

\runin{Fast escape in a direct tract}
Let \(D\subset\C\) be an unbounded domain with unbounded complement, and
let \(f\colon\overline D\to\C\) be continuous. Then \(D\) is called a
\emph{direct tract} of \(f\) if \(f\) is holomorphic in \(D\) and there is
\(B>0\) such that \(|f|>B\) in \(D\) and \(|f|=B\) on
\(\partial D\)~\cite[Definition~4.7]{BR}.
We do not require \(f\colon D\to\{|w|>B\}\) to be a covering map.
In particular, \(f\) may have critical points in \(D\).

Every large circle meets \(D\). As \(|f|=B\) on \(\partial D\),
the maximum of \(|f|\) on \(\overline D\cap\{|z|=r\}\) is attained
in \(D\). Following~\cite[(2.7)]{BRS}, we put
\[
             \MD(r)=\max\{|f(z)|:z\in D,\ |z|=r\}.
\]
By Section~\ref{growthsub}, \(\MD\) is eventually strictly
increasing and \(\MD(r)>r\) for large \(r\).
With \(\MD^0(r)=r\), we define the \emph{fast escaping level} in \(D\) for
sufficiently large \(R\) by
\begin{equation}\label{level}
 \AD=\{z:f^n(z)\in D,\ |f^n(z)|\ge\MD^n(R)
                                  \text{ for every }n\ge0\}.
\end{equation}

\begin{theorem}\label{dimension}
Let \(D\) be a direct tract of \(f\).
For every sufficiently large \(R\) there is a compact set
\(K_R\subset\AD\) with \(\pdim K_R=2\). If, for some \(q\ge1\),
\begin{equation}\label{growth}
       \log\log\MD(r)\le(\log r)^{q+o(1)}\qquad(r\to\infty),
\end{equation}
then \(\hdim K_R\ge 1+1/q\).
\end{theorem}

We prove this in Sections~\ref{local}--\ref{sec:haus}. If \(f\) has several
direct tracts, the theorem applies to each of them separately. Indeed,
at each step the image of a small region contains a whole annulus, in
which we can again choose regions in the same tract.

The proof does not require \(D\) to be connected. We may thus also take
\(D\) to be a union of direct tracts. The regions chosen at
successive steps may then lie in different tracts (Fig.~\ref{fig:onestep}c).
We call the sequence of tracts visited by an orbit its \emph{itinerary}.

Here \(\MD\) is taken over the whole union and the itinerary is not
prescribed. For any finite family of tracts of \(f\), however, we can
prescribe an arbitrary itinerary, using at each step the maximum modulus
in the prescribed tract (see Section~\ref{sec:switch}).

Without a growth condition even \(I(f)\) can have Hausdorff dimension
one~\cite[Theorem~1.1]{RempeStallard}.

We recall three questions of Bergweiler and Rempe~\cite{BR}, using their numbering.

\smallskip
\noindent\textbf{Question~9.8.}\enspace
Let \(f\) be a transcendental entire function. If
\(\log\log M(r,f)\le(\log r)^{q+o(1)}\) as \(r\to\infty\)
for some \(q\ge1\), must \(\hdim I(f)\ge 1+1/q\)?

\smallskip
\noindent\textbf{Question~9.9.}\enspace
Does \(\hdim I(f)=2\) hold for every transcendental entire
function \(f\) of finite order?

\smallskip
\noindent\textbf{Question~9.14.}\enspace
Does \(\pdim I(f)=2\) hold for every transcendental entire
function \(f\)?

\smallskip
Here \emph{finite order} means that \(\log\log M(r)=O(\log r)\).
Question~9.10 asks whether sufficiently slow growth implies
\(\hdim I(f)=2\). Theorem~\ref{dimension}, applied to
\(D=\{|f|>B\}\), gives a positive answer to all four questions, even with
\(A_R(f)\) or \(A(f)\) in place of \(I(f)\).

\begin{theorem}\label{global}
Let \(f\) be a transcendental entire function and let \(R>0\) be such
that \(M(r)>r\) for all \(r\ge R\). Then
\[
              \pdim A_R(f)=\pdim A(f)=\pdim I(f)=2.
\]
If \eqref{growth} holds with \(M\) in place of \(\MD\), then
\begin{equation}\label{globalbound}
              \hdim I(f)\ge \hdim A(f)=\hdim A_R(f)\ge 1+1/q .
\end{equation}
In particular, the three dimensions in \eqref{globalbound} are two if
\(f\) has finite order.
\end{theorem}

\begin{proof}
Let \(D=\{|f|>B\}\), including all its components. Its complement is
unbounded, since \(\infty\) is an essential singularity, and
\(\MD(r)=M(r)\) for large \(r\). Apply Theorem~\ref{dimension}
with \(R'\ge R\) sufficiently large. Then
\(K_{R'}\subset A_{R'}(f)\subset A_R(f)\subset A(f)\subset I(f)\).
We have \(\dim f^{-m}(A_R(f))\le\dim A_R(f)\) for either dimension
(see \cite[Lemma~2.1]{FuSu} and \cite[Lemma~3.1]{RempeStallard}; the
proof also works for packing dimension). Countable stability gives
equality of the dimensions of \(A_R(f)\) and \(A(f)\).
Finite order gives \eqref{growth} with \(q=1\).
\end{proof}

\filbreak
The points constructed in Theorem~\ref{dimension} often lie in
the Julia set. For a transcendental entire (or meromorphic) function \(f\), the \emph{Fatou
set} \(F(f)\) is the largest open set on which all iterates are defined and
form a normal family. We denote its complement in \(\C\) by \(J(f)\), the \emph{Julia
set}. The analogue of
Theorem~\ref{global} is as follows.

\begin{theorem}\label{globaljulia}
Let \(f\) be a transcendental entire function with no multiply
connected Fatou components. For \(R\) as in Theorem~\ref{global},
\[
                     \pdim(A_R(f)\cap J(f))=2 .
\]
If \eqref{growth} holds with \(M\) in place of \(\MD\), then
\(\hdim(A_R(f)\cap J(f))\ge1+1/q\). In particular, if \(f\) has
finite order, then \(\hdim J(f)=2\).
\end{theorem}

We prove this in Section~\ref{location}. If \(f\) is bounded on a
curve tending to infinity, then it has no multiply connected Fatou
components \cite[Theorem~10]{BergweilerSurvey}. Theorem~\ref{globaljulia} can fail
for functions with multiply connected Fatou components, since
Bishop~\cite{Bishop} constructed such functions of arbitrarily slow
growth with \(\hdim J(f)=1\) (see also \cite[after Question~9.10]{BR}).

\runin{Earlier results}
Recall that \(f\) belongs to the \emph{Eremenko--Lyubich class}
\(\mathcal B\) if the closure \(S(f)\) of its critical and finite
asymptotic values is bounded. For finite-order functions in
\(\mathcal B\), the result \(\hdim J(f)=2\) goes back to
Bara\'nski~\cite[Theorem~A]{Baranski} and
Schubert~\cite[Satz~1.1.1]{Schubert}. Their constructions also give
\(\hdim I(f)=2\) (see \cite[Theorem~9.6]{BR}). For \(f\in\mathcal B\)
satisfying the growth condition of Question~9.8, Bergweiler,
Karpi\'nska and Stallard~\cite[Theorem~1.1]{BKS} proved that
\(\hdim J(f)\ge1+1/q\). Rippon and Stallard
\cite[remark following Theorem~1.1]{RSRegularity} observed that the same
bound holds for \(\hdim A(f)\). Thus Questions~9.8 and~9.9 have
positive answers for \(f\in\mathcal B\) (see also
\cite[Theorems~9.4 and 9.6]{BR}).

If \(f\in\mathcal B\) and \(B\) is large, every
component \(D\) of \(\{|f|>B\}\) is a \emph{logarithmic tract},
that is, \(f\colon D\to\{|w|>B\}\) is a universal
covering~\cite[\S2]{EL}. Functions outside \(\mathcal B\) may also have
such a tract. For example, \(e^{z^2}\cos\sqrt z\) has both a logarithmic
tract and a direct tract which is not logarithmic \cite[\S8]{BRS}. The latter has infinitely
many holes and contains critical points with unbounded critical values.

The following results hold for every logarithmic tract \(D\). Bergweiler,
Rippon and Stallard~\cite[Theorems~6.1 and 6.2]{BRS} considered the
points whose orbits stay in \(D\) and eventually enter \(\AD\). They
proved that this set has upper box dimension two (see
\cite[Chapter~3]{Falconer}) and that its closure has Hausdorff dimension
greater than one. Under \eqref{growth},
Bergweiler, Karpi\'nska and Stallard~\cite[Theorem~1.2]{BKS} proved that
the points escaping to infinity within \(D\) form a set of Hausdorff
dimension at least \(1+1/q\).

For a direct tract \(D\) with piecewise smooth boundary, Bergweiler, Rippon
and Stallard~\cite[Theorems~3.2 and 3.3]{BRS} showed that \(\AD\) is
nonempty and all its components are unbounded. See also Xuan and
Zheng~\cite[Definition~3.4 and Theorem~3.7]{XZ}.
For simply connected direct tracts, Waterman~\cite[Theorem~1.1]{WVWaterman}
showed, under a restriction on the singular values, that the points of
\(J(f)\) with bounded orbit form a set of Hausdorff dimension greater than
one.

Further results are known for functions which need not belong to
\(\mathcal B\). Bergweiler and Karpi\'nska
\cite[Theorem~1.1]{BK} proved \(\hdim(I(f)\cap J(f))=2\) under a
two-sided regular growth hypothesis. Sixsmith~\cite[Corollary~1.1]{Sixsmith}
proved \(\hdim A(f)=2\) for functions of genus zero with all but
finitely many zeros in a sector of opening less than \(\pi\).
For packing dimension Bergweiler~\cite[Theorem~1.1 and the following
paragraph]{BergweilerPacking} proved \(\pdim I(f)=2\) when
\(\log\log M(r)/\log\log r\to\infty\), and
\(\pdim(I(f)\cap J(f))=2\) if in addition \(f\) has no multiply
connected Fatou components.

Rempe and Stallard~\cite[Corollary~1.2]{RempeStallard} showed that every
\(d\in[1,2]\) occurs as \(\hdim I(f)\) for some \(f\in\mathcal B\).
For \(1<d<2\) they used examples of Stallard~\cite{Stallard} satisfying
\(\log\log M(r)\le (\log r)^{q+o(1)}\) with \(d=1+1/q\).
Fu and Su~\cite[Theorem~1.1]{FuSu} realised the same range with
\(S(f)\subset\{-1,0,1\}\) and the same growth bound for \(1<d<2\).
Since \(A_R(f)\subset I(f)\), the lower bound for \(\hdim A_R(f)\) is sharp
even in the Speiser class.

\runin{Extensions}
For an entire function \(f\), Theorem~\ref{dimension} gives \(\hdim I(f)=2\)
if \(\log\log M_D(r)=O(\log r)\) in just one direct tract \(D\), even if
\(f\) has infinite order in another (see Proposition~\ref{outside}).

Our results also extend to non-autonomous iteration. At step \(n\), we
consider a pair \((g_n,D_n)\), where \(D_n\) is a direct tract of \(g_n\).
Writing \(M_n\) for the maximum modulus of \(g_n\) in \(D_n\), we set
\[
             z_{n+1}=g_n(z_n),\qquad R_{n+1}=M_n(R_n),
\]
where \(z_0=z\) and \(R_0=R\). Under suitable uniform growth assumptions,
Theorem~\ref{thm:switch} gives the same dimension bounds as
Theorem~\ref{dimension} for the set (compare Huang and Yao~\cite{HY})
\[
             \mathcal A_R=\{z:z_n\in D_n,\ |z_n|\ge R_n
             \text{ for all }n\ge 0\}.
\]
In particular, for a single function, we may prescribe an arbitrary
itinerary among any finite family of its direct tracts, measuring escape
at each step by the maximum modulus in the prescribed tract.

If \(F\) is a finite composition of transcendental entire functions of
finite order, then \(\hdim A_R(F)=2\), although \(F\) may have infinite
order (Corollary~\ref{cor:period}). For entire functions with bounded
growth exponents \(q_n\), Theorem~\ref{prop:sharp} gives the sharp lower
bound \(1+1/\limsup q_n\) for \(\hdim\mathcal A_R\).

\runin{Outline of the main proofs}
Eremenko's proof that \(I(f)\) is not empty uses the theory of
Wiman~\cite{Wiman} and Valiron~\cite{Valiron}. For \(r\) outside a set
of finite logarithmic measure, \(f\) behaves like a monomial of large
degree on a small disc about any point \(z_r\) with \(|z_r|=r\) and
\(|f(z_r)|=M(r)\) (see Hayman~\cite{Hayman} and
\cite[Theorem~4.4]{BR}).
In Macintyre's formulation, the exponent is given by the slope of the
convex function \(t\mapsto\log M(e^t)\) at \(t=\log r\)
(see \cite[following (2.11)]{BRS}). This slope will also play a central
role in our construction. For every \(K>1\) and all such \(r\)
sufficiently large, the image of this disc contains the annulus
\(\{w:M(r)/K<|w|<K\,M(r)\}\) \cite[Lemma~4.5]{BR}. By iterating
this covering, Eremenko obtained closed discs
\(\Delta_0,\Delta_1,\ldots\) tending to infinity with
\(f(\Delta_n)\supset\Delta_{n+1}\), and hence a point whose orbit passes
through them in turn (Fig.~\ref{fig:iteration}a,b).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[diagram]
\node[heading] at (0,4.55) {(a) Iterating the covering};
\node[heading] at (8.72,4.55) {(b) One disc};
\node[heading] at (11.62,4.55) {(c) Many discs};
\begin{scope}
\clip[rounded corners=2pt] (0,0) rectangle (8.3,4.1);
\fill[centreteal!9] plot[smooth,tension=.6] coordinates {(-0.81,3.67) (-0.59,3.69) (-0.37,3.69) (-0.15,3.68) (0.07,3.64) (0.29,3.61) (0.51,3.57) (0.73,3.53) (0.95,3.52) (1.17,3.51) (1.39,3.53) (1.61,3.56) (1.83,3.59) (2.05,3.62) (2.27,3.64) (2.49,3.64) (2.71,3.63) (2.93,3.59) (3.15,3.54) (3.37,3.48) (3.59,3.42) (3.81,3.36) (4.03,3.31) (4.25,3.26) (4.47,3.21) (4.69,3.15) (4.91,3.06) (5.13,2.91) (5.35,2.68) (5.48,2.46) (5.56,2.26) (5.60,2.05) (5.56,1.85) (5.48,1.66) (5.35,1.47) (5.13,1.26) (4.91,1.11) (4.69,0.99) (4.47,0.89) (4.25,0.79) (4.03,0.70) (3.81,0.62) (3.59,0.57) (3.37,0.53) (3.15,0.52) (2.93,0.52) (2.71,0.54) (2.49,0.57) (2.27,0.59) (2.05,0.60) (1.83,0.60) (1.61,0.58) (1.39,0.55) (1.17,0.51) (0.95,0.47) (0.73,0.43) (0.51,0.41) (0.29,0.41) (0.07,0.43) (-0.15,0.46) (-0.37,0.50) (-0.59,0.54) (-0.81,0.56)} -- cycle;
\fill[branchblue,fill opacity=.13,even odd rule] (6.0,2.05) circle[radius=1.52] (6.0,2.05) circle[radius=2.08];
\draw[branchblue!75,line width=.5pt] (6.0,2.05) circle[radius=1.52] (6.0,2.05) circle[radius=2.08];
\fill[branchblue,fill opacity=.13,even odd rule] (6.0,2.05) circle[radius=3.42] (6.0,2.05) circle[radius=4.36];
\draw[branchblue!75,line width=.5pt] (6.0,2.05) circle[radius=3.42] (6.0,2.05) circle[radius=4.36];
\draw[centreteal,line width=.7pt] plot[smooth,tension=.6] coordinates {(-0.81,3.67) (-0.59,3.69) (-0.37,3.69) (-0.15,3.68) (0.07,3.64) (0.29,3.61) (0.51,3.57) (0.73,3.53) (0.95,3.52) (1.17,3.51) (1.39,3.53) (1.61,3.56) (1.83,3.59) (2.05,3.62) (2.27,3.64) (2.49,3.64) (2.71,3.63) (2.93,3.59) (3.15,3.54) (3.37,3.48) (3.59,3.42) (3.81,3.36) (4.03,3.31) (4.25,3.26) (4.47,3.21) (4.69,3.15) (4.91,3.06) (5.13,2.91) (5.35,2.68) (5.48,2.46) (5.56,2.26) (5.60,2.05) (5.56,1.85) (5.48,1.66) (5.35,1.47) (5.13,1.26) (4.91,1.11) (4.69,0.99) (4.47,0.89) (4.25,0.79) (4.03,0.70) (3.81,0.62) (3.59,0.57) (3.37,0.53) (3.15,0.52) (2.93,0.52) (2.71,0.54) (2.49,0.57) (2.27,0.59) (2.05,0.60) (1.83,0.60) (1.61,0.58) (1.39,0.55) (1.17,0.51) (0.95,0.47) (0.73,0.43) (0.51,0.41) (0.29,0.41) (0.07,0.43) (-0.15,0.46) (-0.37,0.50) (-0.59,0.54) (-0.81,0.56)};
\draw[guide] (6.0,2.05) circle[radius=0.95];
\draw[hole] (4.67,2.49) circle[radius=0.05];
\draw[hole] (4.64,1.53) circle[radius=0.055];
\draw[hole] (3.60,2.55) circle[radius=0.075];
\draw[hole] (3.34,1.59) circle[radius=0.065];
\draw[hole] (2.98,2.13) circle[radius=0.06];
\draw[hole] (2.82,1.12) circle[radius=0.055];
\draw[hole] (2.72,2.93) circle[radius=0.055];
\draw[hole] (1.38,2.57) circle[radius=0.075];
\draw[hole] (1.28,1.63) circle[radius=0.07];
\draw[hole] (0.88,2.17) circle[radius=0.06];
\draw[hole] (0.58,1.10) circle[radius=0.065];
\draw[hole] (0.65,3.07) circle[radius=0.06];
\end{scope}
\draw[panel] (0,0) rectangle (8.3,4.1);
\draw[source] (5.052,2.116) circle[radius=0.16];
\draw[source] (4.200,2.110) circle[radius=0.18];
\draw[source] (2.120,2.000) circle[radius=0.25];
\fill[centreteal!75!black] (5.102,2.146) circle[radius=.035];
\fill[centreteal!75!black] (4.150,2.140) circle[radius=.035];
\fill (6.0,2.05) circle[radius=.03] node[below right,inner sep=1.5pt] {\(0\)};
\draw[map] (5.03,2.32) .. controls (4.95,2.87) and (5.05,2.99) .. node[right,pos=.66,inner sep=2.5pt] {\(f\)} (5.15,3.64);
\draw[map] (4.15,2.33) .. controls (4.10,3.26) and (3.53,3.94) .. node[above right,pos=.45,inner sep=1.5pt] {\(f\)} (2.68,3.89);
\node at (7.47,1.02) {\(A_1\)};
\node at (2.53,0.28) {\(A_2\)};
\node[text=centreteal!80!black] at (.42,2.05) {\(D\)};
\node[inner sep=1pt] at (5.07,1.76) {\(\Delta_0\)};
\node[inner sep=1pt] at (4.22,1.71) {\(\Delta_1\)};
\node at (2.12,1.58) {\(\Delta_2\)};
\draw[leader] (6.0,2.05) -- (6.64,2.76);
\node[inner sep=1pt] at (6.42,2.27) {\(r_0\)};
\filldraw[fill=centreteal!7,draw=centreteal!85!black,line width=.6pt] (10.0,2.32) circle[radius=1.28];
\filldraw[fill=centreteal!7,draw=centreteal!85!black,line width=.6pt] (12.92,2.32) circle[radius=1.28];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.45pt] (10.18,2.48) ellipse[x radius=.56,y radius=.48];
\filldraw[fill=centreteal!48,draw=centreteal!85!black,line width=.4pt] (10.30,2.42) ellipse[x radius=.23,y radius=.19];
\fill (10.34,2.44) circle[radius=.032];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.420,3.120) ellipse[x radius=0.113,y radius=0.105];
\fill[centreteal!75!black] (12.380,3.062) circle[radius=.017];
\fill[centreteal!75!black] (12.380,3.120) circle[radius=.017];
\fill[centreteal!75!black] (12.380,3.178) circle[radius=.017];
\fill[centreteal!75!black] (12.458,3.062) circle[radius=.017];
\fill[centreteal!75!black] (12.458,3.120) circle[radius=.017];
\fill[centreteal!75!black] (12.458,3.178) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.880,3.120) ellipse[x radius=0.146,y radius=0.135];
\fill[centreteal!75!black] (12.829,3.046) circle[radius=.017];
\fill[centreteal!75!black] (12.829,3.120) circle[radius=.017];
\fill[centreteal!75!black] (12.829,3.194) circle[radius=.017];
\fill[centreteal!75!black] (12.929,3.046) circle[radius=.017];
\fill[centreteal!75!black] (12.929,3.120) circle[radius=.017];
\fill[centreteal!75!black] (12.929,3.194) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (13.280,3.120) ellipse[x radius=0.146,y radius=0.135];
\fill[centreteal!75!black] (13.229,3.046) circle[radius=.017];
\fill[centreteal!75!black] (13.229,3.120) circle[radius=.017];
\fill[centreteal!75!black] (13.229,3.194) circle[radius=.017];
\fill[centreteal!75!black] (13.329,3.046) circle[radius=.017];
\fill[centreteal!75!black] (13.329,3.120) circle[radius=.017];
\fill[centreteal!75!black] (13.329,3.194) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.380,2.720) ellipse[x radius=0.113,y radius=0.105];
\fill[centreteal!75!black] (12.340,2.662) circle[radius=.017];
\fill[centreteal!75!black] (12.340,2.720) circle[radius=.017];
\fill[centreteal!75!black] (12.340,2.778) circle[radius=.017];
\fill[centreteal!75!black] (12.418,2.662) circle[radius=.017];
\fill[centreteal!75!black] (12.418,2.720) circle[radius=.017];
\fill[centreteal!75!black] (12.418,2.778) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.840,2.720) ellipse[x radius=0.146,y radius=0.135];
\fill[centreteal!75!black] (12.789,2.646) circle[radius=.017];
\fill[centreteal!75!black] (12.789,2.720) circle[radius=.017];
\fill[centreteal!75!black] (12.789,2.794) circle[radius=.017];
\fill[centreteal!75!black] (12.889,2.646) circle[radius=.017];
\fill[centreteal!75!black] (12.889,2.720) circle[radius=.017];
\fill[centreteal!75!black] (12.889,2.794) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (13.240,2.720) ellipse[x radius=0.146,y radius=0.135];
\fill[centreteal!75!black] (13.189,2.646) circle[radius=.017];
\fill[centreteal!75!black] (13.189,2.720) circle[radius=.017];
\fill[centreteal!75!black] (13.189,2.794) circle[radius=.017];
\fill[centreteal!75!black] (13.289,2.646) circle[radius=.017];
\fill[centreteal!75!black] (13.289,2.720) circle[radius=.017];
\fill[centreteal!75!black] (13.289,2.794) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (13.640,2.720) ellipse[x radius=0.135,y radius=0.125];
\fill[centreteal!75!black] (13.593,2.651) circle[radius=.017];
\fill[centreteal!75!black] (13.593,2.720) circle[radius=.017];
\fill[centreteal!75!black] (13.593,2.789) circle[radius=.017];
\fill[centreteal!75!black] (13.685,2.651) circle[radius=.017];
\fill[centreteal!75!black] (13.685,2.720) circle[radius=.017];
\fill[centreteal!75!black] (13.685,2.789) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.080,2.320) ellipse[x radius=0.113,y radius=0.105];
\fill[centreteal!75!black] (12.040,2.262) circle[radius=.017];
\fill[centreteal!75!black] (12.040,2.320) circle[radius=.017];
\fill[centreteal!75!black] (12.040,2.378) circle[radius=.017];
\fill[centreteal!75!black] (12.118,2.262) circle[radius=.017];
\fill[centreteal!75!black] (12.118,2.320) circle[radius=.017];
\fill[centreteal!75!black] (12.118,2.378) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.420,2.320) ellipse[x radius=0.113,y radius=0.105];
\fill[centreteal!75!black] (12.380,2.262) circle[radius=.017];
\fill[centreteal!75!black] (12.380,2.320) circle[radius=.017];
\fill[centreteal!75!black] (12.380,2.378) circle[radius=.017];
\fill[centreteal!75!black] (12.458,2.262) circle[radius=.017];
\fill[centreteal!75!black] (12.458,2.320) circle[radius=.017];
\fill[centreteal!75!black] (12.458,2.378) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.880,2.320) ellipse[x radius=0.146,y radius=0.135];
\fill[centreteal!75!black] (12.829,2.246) circle[radius=.017];
\fill[centreteal!75!black] (12.829,2.320) circle[radius=.017];
\fill[centreteal!75!black] (12.829,2.394) circle[radius=.017];
\fill[centreteal!75!black] (12.929,2.246) circle[radius=.017];
\fill[centreteal!75!black] (12.929,2.320) circle[radius=.017];
\fill[centreteal!75!black] (12.929,2.394) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (13.280,2.320) ellipse[x radius=0.146,y radius=0.135];
\fill[centreteal!75!black] (13.229,2.246) circle[radius=.017];
\fill[centreteal!75!black] (13.229,2.320) circle[radius=.017];
\fill[centreteal!75!black] (13.229,2.394) circle[radius=.017];
\fill[centreteal!75!black] (13.329,2.246) circle[radius=.017];
\fill[centreteal!75!black] (13.329,2.320) circle[radius=.017];
\fill[centreteal!75!black] (13.329,2.394) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (13.680,2.320) ellipse[x radius=0.135,y radius=0.125];
\fill[centreteal!75!black] (13.633,2.251) circle[radius=.017];
\fill[centreteal!75!black] (13.633,2.320) circle[radius=.017];
\fill[centreteal!75!black] (13.633,2.389) circle[radius=.017];
\fill[centreteal!75!black] (13.725,2.251) circle[radius=.017];
\fill[centreteal!75!black] (13.725,2.320) circle[radius=.017];
\fill[centreteal!75!black] (13.725,2.389) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.380,1.920) ellipse[x radius=0.113,y radius=0.105];
\fill[centreteal!75!black] (12.340,1.862) circle[radius=.017];
\fill[centreteal!75!black] (12.340,1.920) circle[radius=.017];
\fill[centreteal!75!black] (12.340,1.978) circle[radius=.017];
\fill[centreteal!75!black] (12.418,1.862) circle[radius=.017];
\fill[centreteal!75!black] (12.418,1.920) circle[radius=.017];
\fill[centreteal!75!black] (12.418,1.978) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.840,1.920) ellipse[x radius=0.146,y radius=0.135];
\fill[centreteal!75!black] (12.789,1.846) circle[radius=.017];
\fill[centreteal!75!black] (12.789,1.920) circle[radius=.017];
\fill[centreteal!75!black] (12.789,1.994) circle[radius=.017];
\fill[centreteal!75!black] (12.889,1.846) circle[radius=.017];
\fill[centreteal!75!black] (12.889,1.920) circle[radius=.017];
\fill[centreteal!75!black] (12.889,1.994) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (13.240,1.920) ellipse[x radius=0.146,y radius=0.135];
\fill[centreteal!75!black] (13.189,1.846) circle[radius=.017];
\fill[centreteal!75!black] (13.189,1.920) circle[radius=.017];
\fill[centreteal!75!black] (13.189,1.994) circle[radius=.017];
\fill[centreteal!75!black] (13.289,1.846) circle[radius=.017];
\fill[centreteal!75!black] (13.289,1.920) circle[radius=.017];
\fill[centreteal!75!black] (13.289,1.994) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (13.640,1.920) ellipse[x radius=0.135,y radius=0.125];
\fill[centreteal!75!black] (13.593,1.851) circle[radius=.017];
\fill[centreteal!75!black] (13.593,1.920) circle[radius=.017];
\fill[centreteal!75!black] (13.593,1.989) circle[radius=.017];
\fill[centreteal!75!black] (13.685,1.851) circle[radius=.017];
\fill[centreteal!75!black] (13.685,1.920) circle[radius=.017];
\fill[centreteal!75!black] (13.685,1.989) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.420,1.520) ellipse[x radius=0.113,y radius=0.105];
\fill[centreteal!75!black] (12.380,1.462) circle[radius=.017];
\fill[centreteal!75!black] (12.380,1.520) circle[radius=.017];
\fill[centreteal!75!black] (12.380,1.578) circle[radius=.017];
\fill[centreteal!75!black] (12.458,1.462) circle[radius=.017];
\fill[centreteal!75!black] (12.458,1.520) circle[radius=.017];
\fill[centreteal!75!black] (12.458,1.578) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (12.880,1.520) ellipse[x radius=0.146,y radius=0.135];
\fill[centreteal!75!black] (12.829,1.446) circle[radius=.017];
\fill[centreteal!75!black] (12.829,1.520) circle[radius=.017];
\fill[centreteal!75!black] (12.829,1.594) circle[radius=.017];
\fill[centreteal!75!black] (12.929,1.446) circle[radius=.017];
\fill[centreteal!75!black] (12.929,1.520) circle[radius=.017];
\fill[centreteal!75!black] (12.929,1.594) circle[radius=.017];
\filldraw[fill=centreteal!24,draw=centreteal!85!black,line width=.35pt] (13.280,1.520) ellipse[x radius=0.146,y radius=0.135];
\fill[centreteal!75!black] (13.229,1.446) circle[radius=.017];
\fill[centreteal!75!black] (13.229,1.520) circle[radius=.017];
\fill[centreteal!75!black] (13.229,1.594) circle[radius=.017];
\fill[centreteal!75!black] (13.329,1.446) circle[radius=.017];
\fill[centreteal!75!black] (13.329,1.520) circle[radius=.017];
\fill[centreteal!75!black] (13.329,1.594) circle[radius=.017];
\node[below,inner sep=0pt] at (10.0,0.86) {\(\Delta_0\), enlarged};
\node[below,inner sep=0pt] at (12.92,0.86) {\(\Delta_0\), enlarged};
\end{tikzpicture}
\caption{Iterating the covering of an annulus with one disc and with many discs at each step.}
\label{fig:iteration}
\end{figure}

Bergweiler, Rippon and Stallard~\cite[Theorems~2.2, 2.3 and 3.2]{BRS}
extended this theory to direct tracts. Using potential theory, they
showed that an orbit can remain in \(D\) and escape at least as fast as
the iterates of \(\MD\). To bound the dimensions of the set of such
points from below we need many discs at each step
(Fig.~\ref{fig:iteration}c), and we must control the size and
distribution of their successive pullbacks.

By varying \(r\) we obtain many such discs. At a point of maximum
modulus, however, \(\log|f(re^{i\theta})|\) is maximal as a function of
\(\theta\), so its derivative \(-\Im(zf'(z)/f(z))\) vanishes. In the
coordinate \(\log z\) the centres therefore lie on analytic curves (see
\cite[Chapter~II, \S3]{Valiron} and Fig.~\ref{fig:centres}a). For
\(f(z)=e^z\), for example, they are the positive real numbers. If the
discs have radius about \(1/\sigma\) in this coordinate, only about
\(\sigma\) disjoint ones fit along a curve of length one, whereas a
square of side one has room for about \(\sigma^2\). When each disc of a
nested construction contains about \(\sigma^k\) discs which are smaller
by a factor of about \(\sigma\), one expects a set of dimension \(k\).
Discs centred on such curves thus suggest only the lower bound one.

For entire functions of regular growth, Bergweiler and
Karpi\'nska~\cite[Theorem~1.2 and Lemma~5.2]{BK} found suitable centres
in a set of positive density. We shall find them without this
assumption, in a set of positive area close to a point of maximum
modulus. Their proof estimates \(zf'/f\) in terms of the zeros of \(f\).
We use instead an estimate for the Dirichlet integral of \(\log|f|\),
which applies in a direct tract. The discs about our centres fill a
fixed proportion of the area of a rectangle in the coordinate \(\log z\)
(Fig.~\ref{fig:centres}b and Proposition~\ref{locallemma}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[diagram,
  classical/.style={fill=figbrown!25,draw=figbrown,line width=.4pt}]
\node[heading] at (0.00,3.42) {(a) Points of maximum modulus};
\draw[guide] (0.00,1.50) -- (6.05,1.50);
\foreach \s in {0,1.5}{\begin{scope}[shift={(0,\s)}]
  \draw[figbrown!70,line width=.4pt] plot[smooth] coordinates {(0.000,0.623) (0.302,0.609) (0.605,0.597) (0.907,0.590) (1.210,0.591) (1.512,0.600) (1.815,0.621) (2.118,0.652) (2.420,0.692) (2.722,0.739) (3.025,0.790) (3.328,0.842) (3.630,0.891) (3.932,0.934) (4.235,0.969) (4.537,0.995) (4.840,1.012) (5.143,1.018) (5.445,1.015) (5.747,1.005) (6.050,0.990)};
  \foreach \x/\y/\r in {0.09/0.619/0.051,0.22/0.613/0.050,0.34/0.607/0.049,0.47/0.602/0.048,0.59/0.597/0.047,0.70/0.594/0.046,0.82/0.591/0.045,
    0.93/0.590/0.044,1.04/0.589/0.043,1.15/0.590/0.042,1.26/0.591/0.041,1.36/0.594/0.040,1.46/0.598/0.040,1.56/0.603/0.039,
    1.66/0.609/0.038,1.76/0.616/0.038,1.85/0.624/0.037,1.94/0.632/0.036,2.03/0.642/0.036,2.12/0.652/0.035,2.21/0.663/0.035,
    2.30/0.674/0.034,2.38/0.686/0.033,2.47/0.699/0.033,2.55/0.711/0.032,2.63/0.724/0.032,2.71/0.737/0.032,2.79/0.750/0.031,
    2.87/0.763/0.031,2.94/0.776/0.030,3.02/0.789/0.030,3.09/0.802/0.029,3.17/0.815/0.029,3.24/0.827/0.029,3.31/0.839/0.028,
    3.38/0.851/0.028,3.45/0.863/0.027,3.52/0.874/0.027,3.59/0.884/0.027,3.66/0.895/0.026,3.72/0.905/0.026,3.79/0.914/0.026,
    3.85/0.923/0.026,3.92/0.932/0.025,3.98/0.940/0.025,4.04/0.948/0.025,4.10/0.955/0.024,4.17/0.962/0.024,4.23/0.969/0.024,
    4.29/0.974/0.024,4.35/0.980/0.023,4.41/0.985/0.023,4.46/0.990/0.023,4.52/0.994/0.023,4.58/0.998/0.022,4.64/1.002/0.022,
    4.69/1.005/0.022,4.75/1.008/0.022,4.80/1.010/0.021,4.86/1.012/0.021,4.91/1.014/0.021,4.97/1.015/0.021,5.02/1.016/0.021,
    5.07/1.017/0.020,5.12/1.018/0.020,5.17/1.018/0.020,5.22/1.018/0.020,5.27/1.018/0.020,5.32/1.017/0.019,5.37/1.017/0.019,
    5.42/1.016/0.019,5.47/1.015/0.019,5.52/1.014/0.019,5.57/1.012/0.019,5.62/1.011/0.018,5.66/1.009/0.018,5.71/1.007/0.018,
    5.76/1.005/0.018,5.80/1.003/0.018,5.85/1.001/0.018,5.89/0.999/0.017,5.94/0.996/0.017,5.98/0.994/0.017}
    \draw[classical] (\x,\y) circle[radius=\r];
\end{scope}}
\draw[leader] (2.62,2.29) -- (2.38,2.55) node[above,inner sep=1.5pt,text=figink] {\(\log z_r\)};
\draw[panel] (0.00,0) rectangle ++(6.05,3.0);
\draw[leader,->] (4.10,-.24) -- (5.10,-.24) node[right,inner sep=2.5pt,text=figink] {\(\log|z|\)};
\node[heading] at (8.15,3.42) {(b) A set of positive area};
\draw[guide] (8.15,1.50) -- (14.20,1.50);
\foreach \s in {0,1.5}{\begin{scope}[shift={(8.15,\s)}]
  \draw[figbrown!55,line width=.4pt] plot[smooth] coordinates {(0.000,0.623) (0.302,0.609) (0.605,0.597) (0.907,0.590) (1.210,0.591) (1.512,0.600) (1.815,0.621) (2.118,0.652) (2.420,0.692) (2.722,0.739) (3.025,0.790) (3.328,0.842) (3.630,0.891) (3.932,0.934) (4.235,0.969) (4.537,0.995) (4.840,1.012) (5.143,1.018) (5.445,1.015) (5.747,1.005) (6.050,0.990)};
  \fill[centreteal,fill opacity=.15] plot[smooth cycle,tension=.7] coordinates {(1.770,0.589) (1.754,0.767) (1.638,0.906) (1.461,0.960) (1.311,0.971) (1.193,0.975) (1.090,0.978) (0.985,0.980) (0.868,0.973) (0.731,0.948) (0.584,0.881) (0.493,0.749) (0.465,0.589) (0.451,0.418) (0.527,0.264) (0.689,0.189) (0.850,0.174) (0.983,0.189) (1.090,0.212) (1.186,0.230) (1.293,0.238) (1.434,0.245) (1.611,0.288) (1.738,0.416)};
  \draw[guide] (0.28,0.129) rectangle ++(1.62,0.92);
  \foreach \x/\y in {0.886/0.234,1.445/0.904,1.711/0.582,0.686/0.872,1.128/0.279,1.382/0.299,1.069/0.702,0.740/0.476,0.508/0.445,
    0.976/0.474,0.934/0.921,0.826/0.688,1.473/0.549,0.537/0.686,0.648/0.261,1.225/0.497,1.663/0.812,1.317/0.717,
    1.186/0.917,1.619/0.360}
    \draw[source,line width=.35pt] (\x,\y) circle[radius=0.0502];
  \fill[centreteal,fill opacity=.15] plot[smooth cycle,tension=.7] coordinates {(3.699,0.791) (3.690,0.968) (3.577,1.107) (3.396,1.157) (3.241,1.156) (3.126,1.148) (3.030,1.150) (2.930,1.166) (2.802,1.185) (2.635,1.186) (2.452,1.125) (2.358,0.971) (2.372,0.791) (2.417,0.627) (2.529,0.502) (2.683,0.444) (2.815,0.419) (2.927,0.405) (3.030,0.397) (3.136,0.397) (3.254,0.404) (3.397,0.424) (3.561,0.484) (3.671,0.619)};
  \draw[guide] (2.22,0.331) rectangle ++(1.62,0.92);
  \foreach \x/\y in {3.110/0.437,2.921/0.946,3.406/0.467,3.531/1.085,3.506/0.898,2.517/0.560,3.080/0.931,2.550/0.821,2.925/1.126,
    3.643/0.977,2.927/0.611,2.620/0.676,2.635/1.145,2.403/0.991,3.015/0.769,3.178/0.773,3.233/0.939,2.656/0.492,
    2.710/0.826,3.092/0.609,3.411/0.628,2.768/0.634,3.640/0.653,3.661/0.817,2.780/1.147,2.860/0.782,3.509/0.742,
    3.346/0.796,2.593/0.972,2.961/0.442,2.810/0.461,2.437/0.690,3.257/0.445,2.493/1.103,3.382/0.970,3.378/1.117,
    3.073/1.107,2.762/0.986,3.256/0.619,2.403/0.845,3.552/0.527,3.225/1.114}
    \draw[source,line width=.35pt] (\x,\y) circle[radius=0.0351];
  \fill[centreteal,fill opacity=.15] plot[smooth cycle,tension=.7] coordinates {(5.629,0.920) (5.597,1.088) (5.492,1.222) (5.335,1.285) (5.195,1.309) (5.076,1.317) (4.970,1.314) (4.867,1.303) (4.757,1.288) (4.623,1.267) (4.463,1.213) (4.342,1.088) (4.295,0.920) (4.289,0.737) (4.396,0.589) (4.586,0.536) (4.751,0.541) (4.873,0.557) (4.970,0.564) (5.067,0.557) (5.188,0.542) (5.349,0.541) (5.529,0.597) (5.630,0.743)};
  \draw[guide] (4.16,0.460) rectangle ++(1.62,0.92);
  \foreach \x/\y in {5.281/1.163,4.318/0.735,4.687/0.661,5.413/0.842,4.458/0.698,5.256/0.967,4.314/0.854,4.420/0.921,5.092/1.081,
    4.919/1.184,4.977/1.084,5.169/0.672,5.216/0.568,4.830/0.886,4.622/0.870,5.423/0.693,4.947/0.879,4.979/0.592,
    4.858/0.584,4.869/0.783,4.417/0.802,5.182/0.872,4.713/0.917,5.574/1.069,5.138/0.976,5.099/0.581,4.732/1.256,
    5.427/1.225,4.654/1.021,5.327/1.052,5.403/1.123,5.436/0.587,5.022/0.980,4.794/0.988,5.208/1.073,4.559/0.975,
    5.595/0.962,5.158/1.181,5.046/0.682,4.333/0.971,4.570/0.666,4.431/1.158,4.742/0.568,5.216/1.278,5.597/0.728,
    5.500/0.907,5.471/1.027,5.113/0.775,4.909/0.982,5.607/0.845,5.331/0.568,4.462/1.031,4.623/1.238,4.920/0.685,
    4.378/0.636,4.523/1.210,4.366/1.073,5.097/1.288,4.991/0.779,4.746/1.076,5.299/0.867,4.854/1.273,4.648/0.760,
    5.520/1.162,5.039/1.186,4.749/0.800,4.556/1.100,5.230/0.768,5.502/0.779,5.326/1.259,5.382/0.953,4.489/0.580,
    4.511/0.879,5.293/0.666,5.343/0.762,4.616/0.563,4.667/1.145,5.064/0.876,4.795/1.173,4.797/0.687,4.538/0.777,
    4.976/1.286,4.863/1.084,5.536/0.637}
    \draw[source,line width=.35pt] (\x,\y) circle[radius=0.0245];
\end{scope}}
\draw[panel] (8.15,0) rectangle ++(6.05,3.0);
\draw[leader,->] (12.25,-.24) -- (13.25,-.24) node[right,inner sep=2.5pt,text=figink] {\(\log|z|\)};
\draw[guide] (6.17,1.50) -- (8.03,1.50);
\draw[guide] (6.17,3.00) -- (8.03,3.00);
\draw[<->,draw=figink,line width=.5pt] (6.98,1.50) -- node[right,inner sep=2.5pt] {\(2\pi\)} (6.98,3.00);
\end{tikzpicture}
\caption{Discs centred on a curve and discs centred in a set of positive area.}
\label{fig:centres}
\end{figure}

We work in the coordinate \(w=\log z\). Suppose that \(f(e^w)\) has
a univalent logarithm \(T\) on a disc and that the image of this disc
contains a disc of radius greater than \(\pi\). Since
\(\exp\circ T=f\circ\exp\), the corresponding part of \(D\) is
mapped over a whole annulus.

As in Wiman--Valiron theory we look for such discs near a point of
maximum modulus, but we do not use its estimates. We want a set of
centres of positive area. To find it we follow the increase
of \(\log|f|\) along horizontal segments towards the maximum.
An estimate for its Dirichlet integral between two levels shows
that this increase cannot be confined to a set of small area.

To obtain a disc we must also rule out holes in the tract. Even a
small disc centred at a point of large modulus in \(D\) may cross
\(\partial D\), and we do not assume that \(f\) extends across this
boundary. As \(|f|=B\) there, however, the function
\(\max\{\log|f|-c,0\}\), \(c>\log B\), can be extended by zero to a
subharmonic function. The integral estimate gives a circle on
which this function is positive and which encloses Riesz mass less
than one. By the winding number argument of~\cite[Lemma~9.1]{BRS}
this mass is an integer. Hence it vanishes and the function is
harmonic throughout the disc.

Let \(I\) be an interval of length \(\ell\) on which the slope of
\(\log\MD(e^t)\) lies between \(\sigma\) and \(2\sigma\).
Proposition~\ref{locallemma} gives \(\asymp(\sigma\ell)^2\) disjoint
discs over \(I\), of radius \(\asymp1/\sigma\). Their images have
bounded size, and we use only one annulus in each
image. The Dirichlet integral also shows that at
most \(O(\sigma\ell)\) of these discs lead to the same annulus.

There may be many such intervals over one annulus, of very different
lengths. In a logarithmic tract Bergweiler, Karpi\'nska and Stallard
\cite[Lemma~3.2]{BKS} could select pieces of comparable size. Here the
discs associated with an interval of length \(\ell\) occupy a total area
comparable to \(\ell^2\). If all intervals are short, their lengths can
add up to nearly one while the sum of their squares is small. We
therefore assign mass in proportion to length. At the scales of
successive pullbacks this gives the packing dimension estimate
(Section~\ref{sec:pdim}). At intermediate scales we compare the radius of
a ball with the length of the interval containing its centre
(Lemma~\ref{ball}).

The exponent \(q\) enters through the number of intervals between
\(N\) and \(2N\), at most \(N^{q+o(1)}\) by \eqref{growth}. Their average
length is therefore at least \(N^{1-q-o(1)}\). We also have to show
that the orbits do not favour the places where the intervals are short.
Working backwards, we find that at time \(n\) the orbit of a point
chosen at random with respect to our mass distribution is in the annulus
\(\ann{e^k}{e^{k+1}}\) with probability at most \(C^n/k\)
(Section~\ref{sec:hdim}). This allows us to average over all intervals
between \(N\) and \(2N\), and H\"older's inequality leads to the exponent
\(1+1/q\).

\runin{A second proof in the finite-order case}
In Appendix~\ref{app:nev} we adapt the method of Cui~\cite{Cui}, based on
the Nevanlinna characteristic, to prove that \(\hdim A_R(f)=2\) for every
transcendental entire function \(f\) of finite order and \(R\) as in
Theorem~\ref{global}. If \(f\) has no
multiply connected Fatou components, the same argument gives
\(\hdim(A_R(f)\cap J(f))=2\).

\Needspace{12\baselineskip}
\section{Preliminaries}\label{growthsub}

We write \(B(a,r)\) for the open disc of centre \(a\) and radius
\(r\). We denote planar area measure by \(\dd A\), and write \(|Y|\) for length or area
according to the dimension of \(Y\). The relation \(X\lesssim Y\)
means \(X\le CY\), and \(X\asymp Y\) means that both inequalities
hold. Constants may change from line to line. In the construction
they are uniform over all pieces and generations once the initial
disc has been chosen.

\runin{Hausdorff and packing dimension}
Let \(E\subset\C\) and \(s\ge0\). The \(s\)-dimensional
\emph{Hausdorff measure} of \(E\) is
\[
 \mathcal H^s(E)=\lim_{\delta\downarrow0}\,\inf\Bigl\{\sum_i(\diam U_i)^s:
     E\subset\bigcup_iU_i,\ \diam U_i\le\delta\Bigr\},
\]
where the infimum is over countable covers. The \emph{Hausdorff
dimension} \(\hdim E\) is the infimum of all \(s\) with
\(\mathcal H^s(E)=0\). For a bounded set \(E\) let \(N_\delta(E)\) be the
least number of sets of diameter at most \(\delta\) which cover \(E\). The
\emph{packing dimension} of an arbitrary set \(E\) is
\[
 \pdim E=\inf\Bigl\{\sup_i\,\limsup_{\delta\downarrow0}
     \frac{\log N_\delta(E_i)}{\log(1/\delta)}:
     E\subset\bigcup_iE_i\Bigr\},
\]
where the infimum is over countable covers by bounded sets. It is
usually defined by packings with disjoint balls, and the two definitions
agree \cite[Proposition~3.9]{Falconer}. We have
\(\hdim E\le\pdim E\le2\). Both dimensions are countably stable and
invariant under bi-Lipschitz maps \cite[Chapter~3]{Falconer}.

We shall bound them from below by means of a finite Borel measure
\(\mu\) with \(\mu(E)>0\). If there are constants \(H\) and \(r_0\) such
that \(\mu(B(z,r))\le Hr^s\) for all \(z\in E\) and \(0<r<r_0\), then
\(\hdim E\ge s\). This is the \emph{mass distribution principle}
\cite[\S4.1]{Falconer}. If the \emph{upper local dimension}
\[
        \limsup_{r\downarrow0}\frac{\log\mu(B(z,r))}{\log r}
\]
is at least \(s\) for every \(z\in E\), then \(\pdim E\ge s\)
\cite[Proposition~2.3(c)]{FalconerT}. Thus the Hausdorff dimension
requires an estimate at all small radii, while for the packing dimension
a sequence of radii tending to zero suffices at each point.

\runin{Growth in a direct tract}
We recall the growth estimate of Bergweiler, Rippon and
Stallard~\cite[Theorem~2.1]{BRS} and explain why it applies here.
Put
\begin{equation}\label{functions}
      P(t)=\log\MD(e^t),\qquad
      V_D(z)=\begin{cases}\log(|f(z)|/B)&z\in D,\\0&z\notin D.\end{cases}
\end{equation}
The function \(V_D\) is continuous, harmonic off \(\partial D\)
and satisfies the submean inequality on \(\partial D\). Hence it
is subharmonic in the plane. It is nonconstant, hence unbounded.
Comparison with \(a\log|z|+b\) on annuli shows that its maximum
on \(|z|=e^t\) is convex in \(t\). Whenever \(|z|=e^t\) meets \(D\), this maximum equals
\(P(t)-\log B\). Every larger circle then meets \(D\), by the
maximum principle applied to the part of \(D\) inside that circle.
We claim that
\begin{equation}\label{rapid}
 P'_+(t)\longrightarrow\infty,\qquad
 P(t)/t\longrightarrow\infty,\qquad
 \MD(cr)/\MD(r)\longrightarrow\infty\quad(c>1).
\end{equation}
Here \(P'_+\) is the right derivative. Choose \(B'>B\) different
from the moduli of all critical values of \(f|_D\). This excludes
only countably many numbers. Let \(D_1\) be a component of
\(\{z\in D:|f(z)|>B'\}\). Its boundary lies in \(D\), since
\(|f|=B\) on \(\partial D\), and is locally an analytic arc by
the choice of \(B'\). The maximum principle shows that \(D_1\)
is unbounded, and its complement contains \(\C\setminus D\).
It is thus a direct tract in the sense of \cite[Definition~2.1]{BRS}.
The theorem of Fuchs in \cite[Theorem~2.1]{BRS} gives
\[
         \frac{P(t)}{t}\ge
         \frac{\log M_{D_1}(e^t)}{t}\longrightarrow\infty .
\]
Convexity gives \(P'_+(t)\to\infty\), and the third limit in
\eqref{rapid} follows from \(P(t+\log c)-P(t)\ge P'_+(t)\log c\).
We use \(P^{-1}\) on the tail where \(P\) is strictly increasing.

We shall work on intervals \(I\) of length at most one on which
\(\sigma\le P'_+\le2\sigma\). Convexity gives
\[
             \sigma|I|\le |P(I)|\le 2\sigma|I|.
\]
The factor two is chosen for convenience. Any fixed factor
\(\lambda>1\) would do, with different constants. For instance,
\(32u\) in \eqref{eq:upper} would become \(16\lambda u\).

The length of \(P(I)\) will determine the number of discs
we can select. We first work on one such interval. In Section~\ref{sec:intervals} we obtain
such intervals by cutting wherever the slope \(P'_+\) passes a power
of two (Fig.~\ref{fig:windows}a).

\Needspace{16\baselineskip}
\section{Local inverse branches}\label{local}

For a logarithmic tract \(D\), the covering gives a conformal
map \(g\colon D\to\{\Re w>\log B\}\) with \(f=\exp\circ g\).
If \(0\notin D\), composing \(g\) with \(\exp\) on each component
of \(\mathcal T=\exp^{-1}(D)\) gives the usual logarithmic
transform~\cite[\S2]{EL}. For a direct tract we work on individual
discs in \(\mathcal T\), taking a logarithm \(T\) of \(f(e^w)\) so that
\begin{equation}\label{lift}
                        \exp\circ T=f\circ\exp .
\end{equation}
Suppose, for instance, that \(f\) is entire and \(T\) is univalent
on a disc \(\Delta\). A square \(Q\subset T(\Delta)\) of side
greater than \(2\pi\) projects onto an annulus which may contain
a critical or asymptotic value of \(f\). For any lift \(\eta\in Q\)
of such a value, \(\exp(T^{-1}(\eta))\) is a regular preimage
by \eqref{lift} (Fig.~\ref{fig:local-branch-singular-values}).
We only use the inverse branch taking values in \(\Delta\).
The square \(Q\) itself need not lie in \(\mathcal T\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[diagram,x=8.6mm,y=8.4mm,
  trajectory/.style={->,draw=pathcolour,line width=.8pt},
  point/.style={circle,fill,inner sep=1.45pt}]
\definecolor{pathcolour}{HTML}{AA4B20}
\definecolor{criticalcolour}{HTML}{9C3153}
\draw[panel] (.10,4.73) rectangle (6.16,8.17);
\draw[panel] (8.31,4.73) rectangle (14.40,8.17);
\draw[panel] (.10,.08) rectangle (6.16,3.53);
\draw[panel] (8.31,.08) rectangle (14.40,3.53);
\node[heading] at (.27,8.02) {\(w\)-plane};
\node[heading] at (8.48,8.02) {\(\eta\)-plane};
\node[heading] at (.27,3.38) {\(z\)-plane};
\node[heading] at (8.48,3.38) {\(\xi\)-plane};
\draw[map] (6.36,6.45) -- node[above=1pt] {\(T\)} (8.11,6.45);
\draw[map] (6.36,1.80) -- node[above=1pt] {\(f\)} (8.11,1.80);
\draw[map] (3.13,4.58) -- node[right=2pt] {\(\exp\)} (3.13,3.68);
\draw[map] (11.36,4.58) -- node[right=2pt] {\(\exp\)} (11.36,3.68);
\filldraw[tract] (2.97,6.40) circle[x radius=1.03,y radius=1.055];
\node[text=centreteal!80!black,anchor=west,inner sep=2pt] at (3.86,7.22) {\(\Delta\)};
\draw[trajectory] (.59,5.66) .. controls (1.38,5.79) and (1.92,5.53) .. (2.62,5.93)
  .. controls (3.19,6.24) and (3.57,5.93) .. (4.08,5.84)
  .. controls (4.75,5.70) and (5.17,5.85) .. (5.70,5.91);
\node[anchor=west,text=pathcolour,inner sep=1pt] at (.52,5.22) {\(\widetilde\gamma(t)\)};
\node[anchor=east,text=pathcolour,inner sep=1pt] at (5.86,5.22) {\(\Re\widetilde\gamma(t)\to+\infty\)};
\draw[criticalcolour,line width=1pt] (1.06,6.52)--++(.13,.13) (1.06,6.65)--++(.13,-.13);
\node[text=criticalcolour,anchor=south west,inner sep=2pt] at (1.14,6.66) {\(w_c\)};
\node[point,pathcolour] at (2.62,6.52) {};
\node[point,criticalcolour] at (3.34,6.52) {};
\node[text=pathcolour,anchor=south,inner sep=3.5pt] at (2.62,6.52) {\(w_a\)};
\node[text=criticalcolour,anchor=south,inner sep=3.5pt] at (3.34,6.52) {\(w_v\)};
\filldraw[tract]
  (9.55,6.03) .. controls (9.43,6.93) and (9.94,7.50) .. (10.84,7.60)
  .. controls (11.82,7.71) and (12.64,7.49) .. (12.90,6.74)
  .. controls (13.20,5.83) and (12.62,5.13) .. (11.45,5.08)
  .. controls (10.48,4.99) and (9.67,5.28) .. cycle;
\filldraw[image] (10.24,5.48) rectangle (12.07,7.29);
\node[text=branchblue,anchor=south west,inner sep=3pt] at (10.24,5.48) {\(Q\)};
\node[text=centreteal!80!black,anchor=west,inner sep=1pt] at (13.10,7.32) {\(T(\Delta)\)};
\draw[leader] (12.66,7.12) -- (13.05,7.30);
\node[point,pathcolour] at (10.84,6.45) {};
\node[point,criticalcolour] at (11.52,6.45) {};
\node[text=pathcolour,anchor=south,inner sep=3.5pt] at (10.84,6.45) {\(\eta_a\)};
\node[text=criticalcolour,anchor=south,inner sep=3.5pt] at (11.52,6.45) {\(\eta_v\)};
\filldraw[tract] (2.98,1.78) ellipse[x radius=1.12,y radius=.82,rotate=6];
\node[text=centreteal!80!black,anchor=west,inner sep=2pt] at (3.86,2.52) {\(\exp\Delta\)};
\draw[trajectory] (.56,.86) .. controls (1.40,1.04) and (1.85,.89) .. (2.42,1.32)
  .. controls (3.01,1.70) and (3.55,1.14) .. (4.08,1.13)
  .. controls (4.78,1.12) and (5.27,1.17) .. (5.72,1.26);
\node[anchor=west,text=pathcolour,inner sep=1pt] at (.52,.46) {\(\gamma(t)\)};
\node[anchor=east,text=pathcolour,inner sep=1pt] at (5.86,.56) {\(\gamma(t)\to\infty\)};
\draw[criticalcolour,line width=1pt] (1.06,1.92)--++(.13,.13) (1.06,2.05)--++(.13,-.13);
\node[text=criticalcolour,anchor=south west,inner sep=2pt] at (1.14,2.06) {\(c\)};
\node[point,pathcolour] at (2.64,1.88) {};
\node[point,criticalcolour] at (3.32,1.88) {};
\node[text=pathcolour,anchor=south,inner sep=3pt] at (2.64,1.88) {\(z_a\)};
\node[text=criticalcolour,anchor=south,inner sep=3pt] at (3.32,1.88) {\(z_v\)};
\fill[branchblue!8,even odd rule] (11.36,1.80) circle[radius=1.17] (11.36,1.80) circle[radius=.55];
\draw[branchblue,line width=.55pt] (11.36,1.80) circle[radius=1.17] (11.36,1.80) circle[radius=.55];
\node[text=branchblue,anchor=west,inner sep=2pt] at (12.68,2.86) {\(\exp Q\)};
\draw[leader] (12.30,2.50) -- (12.66,2.82);
\fill (11.36,1.80) circle[radius=.03];
\node[below,inner sep=2pt] at (11.36,1.80) {\(0\)};
\node[point,criticalcolour] at (10.55,2.02) {};
\node[text=criticalcolour,anchor=east,inner sep=1pt] at (9.86,2.42) {\(v=f(c)\)};
\draw[leader] (9.88,2.38) -- (10.48,2.07);
\draw[trajectory] (14.05,.86) .. controls (13.50,1.00) and (12.86,1.16) .. (12.54,1.44)
  .. controls (12.42,1.55) and (12.32,1.67) .. (12.22,1.82);
\node[point,pathcolour] at (12.13,1.95) {};
\node[text=pathcolour,anchor=south west,inner sep=2pt] at (12.13,1.95) {\(a\)};
\node[text=pathcolour,anchor=east,inner sep=1pt] at (14.22,.42) {\(f(\gamma(t))\to a\)};
\end{tikzpicture}
\caption{Regular preimages of a critical value \(v\) and an asymptotic value \(a\).}
\label{fig:local-branch-singular-values}
\end{figure}

For a direct tract as in \cite[Definition~2.1]{BRS}, Wiman--Valiron
theory gives such a disc about a point of maximum modulus. Let \(z_r\)
be a point on \(|z|=r\) with
\(|f(z_r)|=\MD(r)\), and put \(a(r)=P'_+(\log r)\), with \(P\)
as in \eqref{functions}. This slope takes the place of the central
index in Wiman--Valiron theory. By \cite[Theorem~2.3]{BRS}, for each \(\beta>1\) there is a
\(c>0\) such that, for all large \(r\) outside a set of finite
logarithmic measure, \(\log f\) is univalent on
\(\{z:|z-z_r|<c\,r/a(r)\}\) and
\[
  f\bigl(\{z:|z-z_r|<c\,r/a(r)\}\bigr)
  \supset\Bigl\{w:\frac{\MD(r)}{\beta}\le|w|\le\beta\,\MD(r)\Bigr\}.
\]
In logarithmic coordinates the radius of this disc is about \(c/a(r)\).

For a dimension estimate we need control over the area occupied
by the centres of such discs. Bergweiler and Karpi\'nska~\cite[Theorem~1.2 and Lemma~5.2]{BK}
found many points with controlled logarithmic derivative under a
regular growth assumption. Bergweiler~\cite[Lemma~3.3]{BergweilerPacking}
used local logarithms mapping onto rectangles in his proof for
packing dimension.

Proposition~\ref{locallemma} gives many discs of this kind near a maximum
point instead of one. For an interval of length \(\ell\) on which the
slope of \(P\) is comparable to \(\sigma\), there are
\(\asymp(\sigma\ell)^2\) of them. They have radius \(\asymp1/\sigma\),
and a logarithm of \(f(e^w)\) maps each of them over a disc of radius
\(10\) (Fig.~\ref{fig:commute}). The condition on the slope
replaces the exceptional set of radii.

\Needspace{17\baselineskip}
\begin{proposition}\label{locallemma}
Let \(I\) be an open interval of length
\(\ell\le1\) on which \(\sigma\le P'_+\le2\sigma\). If \(\sigma\ell\)
is sufficiently large, there is a finite family \(\calD_I\) of discs
\(\Delta=B(w_\Delta,d)\) in \(\mathcal T\) with pairwise disjoint
closures and common radius \(d\asymp1/\sigma\) such that the following
hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.1em,topsep=5pt,itemsep=4pt,parsep=0pt]
\item \(\#\calD_I\asymp(\sigma\ell)^2\). The discs lie in \(I+i\R\), at
distance at least \(\ell/4\) from its boundary, and in a horizontal
strip of height at most \(\ell\).
\item On a neighbourhood of \(\overline\Delta\) there is a univalent
logarithm \(T_\Delta\) of \(f(e^w)\). It satisfies
\(|T_\Delta'|\asymp\sigma\) on \(\overline\Delta\) and
\(T_\Delta(\Delta)\supset B(T_\Delta(w_\Delta),10)\).
\item The number \(y_\Delta=\Re T_\Delta(w_\Delta)\) lies in \(P(I)\), at
distance at least \(10\) from its endpoints. For every \(s\in\R\),
\begin{equation}\label{count}
   \#\{\Delta\in\calD_I:s\le y_\Delta<s+1\}\le C\sigma\ell .
\end{equation}
\end{enumerate}
The comparison constants and the threshold for \(\sigma\ell\) are
absolute.
\end{proposition}

There are \(\asymp(\sigma\ell)^2\) numbers \(y_\Delta\) in the
interval \(P(I)\), which has length \(\asymp\sigma\ell\). Thus an
interval of length one contains \(\asymp\sigma\ell\) of them on
average. The point of \eqref{count} is that the upper bound holds for
every such interval.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[diagram,
  small/.style={source,line width=.3pt},
  marked/.style={fill=excludedred!55,draw=excludedred!85!black,line width=.3pt},
  classical/.style={fill=figbrown!22,draw=figbrown,line width=.45pt},
  brs/.style={fill=figpurple!75,draw=figpurple!80!black,line width=.35pt}]
\begin{scope}
\clip[rounded corners=2pt] (0,4) rectangle ++(6.05,3.0);
\fill[centreteal!9] (0,4) rectangle ++(6.05,3.0);
\fill[centreteal!24] plot coordinates {(3.034,3.250) (2.947,3.500) (2.871,3.750) (2.804,4.000) (2.748,4.250) (2.702,4.500) (2.666,4.750) (2.640,5.000) (2.625,5.250) (2.620,5.500) (2.625,5.750) (2.640,6.000) (2.666,6.250) (2.702,6.500) (2.748,6.750) (2.804,7.000) (2.871,7.250) (2.947,7.500) (3.034,7.750) (4.034,7.750) (3.947,7.500) (3.871,7.250) (3.804,7.000) (3.748,6.750) (3.702,6.500) (3.666,6.250) (3.640,6.000) (3.625,5.750) (3.620,5.500) (3.625,5.250) (3.640,5.000) (3.666,4.750) (3.702,4.500) (3.748,4.250) (3.804,4.000) (3.871,3.750) (3.947,3.500) (4.034,3.250)} -- cycle;
\fill[excludedred!24] plot coordinates {(3.489,3.250) (3.402,3.500) (3.326,3.750) (3.259,4.000) (3.203,4.250) (3.157,4.500) (3.121,4.750) (3.095,5.000) (3.080,5.250) (3.075,5.500) (3.080,5.750) (3.095,6.000) (3.121,6.250) (3.157,6.500) (3.203,6.750) (3.259,7.000) (3.326,7.250) (3.402,7.500) (3.489,7.750) (3.569,7.750) (3.482,7.500) (3.406,7.250) (3.339,7.000) (3.283,6.750) (3.237,6.500) (3.201,6.250) (3.175,6.000) (3.160,5.750) (3.155,5.500) (3.160,5.250) (3.175,5.000) (3.201,4.750) (3.237,4.500) (3.283,4.250) (3.339,4.000) (3.406,3.750) (3.482,3.500) (3.569,3.250)} -- cycle;
\draw[centreteal!80,line width=.45pt] plot[smooth] coordinates {(3.034,3.250) (2.947,3.500) (2.871,3.750) (2.804,4.000) (2.748,4.250) (2.702,4.500) (2.666,4.750) (2.640,5.000) (2.625,5.250) (2.620,5.500) (2.625,5.750) (2.640,6.000) (2.666,6.250) (2.702,6.500) (2.748,6.750) (2.804,7.000) (2.871,7.250) (2.947,7.500) (3.034,7.750)};
\draw[centreteal!80,line width=.45pt] plot[smooth] coordinates {(4.034,3.250) (3.947,3.500) (3.871,3.750) (3.804,4.000) (3.748,4.250) (3.702,4.500) (3.666,4.750) (3.640,5.000) (3.625,5.250) (3.620,5.500) (3.625,5.750) (3.640,6.000) (3.666,6.250) (3.702,6.500) (3.748,6.750) (3.804,7.000) (3.871,7.250) (3.947,7.500) (4.034,7.750)};
\draw[guide] plot[smooth] coordinates {(0.620,3.250) (0.620,3.500) (0.620,3.750) (0.620,4.000) (0.620,4.250) (0.620,4.500) (0.620,4.750) (0.620,5.000) (0.620,5.250) (0.620,5.500) (0.620,5.750) (0.620,6.000) (0.620,6.250) (0.620,6.500) (0.620,6.750) (0.620,7.000) (0.620,7.250) (0.620,7.500) (0.620,7.750)};
\draw[guide] plot[smooth] coordinates {(4.370,3.250) (4.370,3.500) (4.370,3.750) (4.370,4.000) (4.370,4.250) (4.370,4.500) (4.370,4.750) (4.370,5.000) (4.370,5.250) (4.370,5.500) (4.370,5.750) (4.370,6.000) (4.370,6.250) (4.370,6.500) (4.370,6.750) (4.370,7.000) (4.370,7.250) (4.370,7.500) (4.370,7.750)};
\draw[hole] (1.595,6.325) circle[radius=0.070];
\draw[hole] (1.857,4.600) circle[radius=0.070];
\draw[hole] (5.308,6.250) circle[radius=0.070];
\draw[hole] (3.270,5.060) circle[radius=0.070];
\draw[small] (2.739,5.586) circle[radius=0.056];
\draw[small] (2.748,5.777) circle[radius=0.056];
\draw[small] (2.764,5.018) circle[radius=0.056];
\draw[small] (2.753,5.399) circle[radius=0.056];
\draw[small] (2.815,4.662) circle[radius=0.056];
\draw[small] (2.767,5.225) circle[radius=0.056];
\draw[small] (2.947,4.950) circle[radius=0.056];
\draw[small] (2.953,6.069) circle[radius=0.056];
\draw[small] (2.931,5.487) circle[radius=0.056];
\draw[small] (2.979,6.261) circle[radius=0.056];
\draw[small] (2.943,5.319) circle[radius=0.056];
\draw[small] (2.954,5.113) circle[radius=0.056];
\draw[fill=centreteal!85!black,draw=centreteal!60!black,line width=.4pt] (2.961,5.687) circle[radius=0.056];
\draw[small] (3.004,4.752) circle[radius=0.056];
\draw[marked] (3.172,4.663) circle[radius=0.056];
\draw[marked] (3.122,5.214) circle[radius=0.056];
\draw[marked] (3.116,5.405) circle[radius=0.056];
\draw[marked] (3.116,5.592) circle[radius=0.056];
\draw[marked] (3.121,5.774) circle[radius=0.056];
\draw[marked] (3.133,5.974) circle[radius=0.056];
\draw[marked] (3.150,6.153) circle[radius=0.056];
\draw[marked] (3.171,6.329) circle[radius=0.056];
\draw[small] (3.274,5.692) circle[radius=0.056];
\draw[small] (3.283,5.861) circle[radius=0.056];
\draw[small] (3.299,6.059) circle[radius=0.056];
\draw[small] (3.305,5.497) circle[radius=0.056];
\draw[small] (3.352,6.254) circle[radius=0.056];
\draw[small] (3.314,5.330) circle[radius=0.056];
\draw[small] (3.489,6.172) circle[radius=0.056];
\draw[small] (3.475,5.962) circle[radius=0.056];
\draw[small] (3.517,6.346) circle[radius=0.056];
\draw[small] (3.484,5.045) circle[radius=0.056];
\draw[small] (3.532,4.669) circle[radius=0.056];
\draw[small] (3.511,4.851) circle[radius=0.056];
\draw[small] (3.483,5.588) circle[radius=0.056];
\draw[small] (3.489,5.772) circle[radius=0.056];
\draw[small] (3.491,5.228) circle[radius=0.056];
\draw[small] (3.491,5.419) circle[radius=0.056];
\draw[classical] (4.370,5.500) circle[radius=0.135];
\draw[brs] (4.370,5.500) circle[radius=0.056];
\end{scope}
\begin{scope}
\clip[rounded corners=2pt] (0,0) rectangle ++(6.05,3.0);
\fill[centreteal!9] (0,0) rectangle ++(6.05,3.0);
\fill[centreteal!24] plot coordinates {(3.633,3.433) (3.665,3.207) (3.692,2.985) (3.716,2.767) (3.736,2.551) (3.752,2.338) (3.765,2.127) (3.774,1.917) (3.780,1.708) (3.782,1.500) (3.780,1.292) (3.774,1.083) (3.765,0.873) (3.752,0.662) (3.736,0.449) (3.716,0.233) (3.692,0.015) (3.665,-0.207) (3.633,-0.433) (2.746,-0.622) (2.780,-0.374) (2.810,-0.130) (2.837,0.110) (2.859,0.346) (2.877,0.580) (2.891,0.812) (2.901,1.042) (2.907,1.271) (2.909,1.500) (2.907,1.729) (2.901,1.958) (2.891,2.188) (2.877,2.420) (2.859,2.654) (2.837,2.890) (2.810,3.130) (2.780,3.374) (2.746,3.622)} -- cycle;
\fill[excludedred!24] plot coordinates {(3.240,3.517) (3.272,3.281) (3.301,3.049) (3.326,2.821) (3.347,2.597) (3.364,2.374) (3.378,2.154) (3.387,1.935) (3.393,1.717) (3.395,1.500) (3.393,1.283) (3.387,1.065) (3.378,0.846) (3.364,0.626) (3.347,0.403) (3.326,0.179) (3.301,-0.049) (3.272,-0.281) (3.240,-0.517) (3.169,-0.532) (3.202,-0.294) (3.231,-0.061) (3.256,0.169) (3.277,0.395) (3.294,0.619) (3.308,0.841) (3.317,1.062) (3.323,1.281) (3.325,1.500) (3.323,1.719) (3.317,1.938) (3.308,2.159) (3.294,2.381) (3.277,2.605) (3.256,2.831) (3.231,3.061) (3.202,3.294) (3.169,3.532)} -- cycle;
\draw[centreteal!80,line width=.45pt] plot[smooth] coordinates {(3.633,3.433) (3.665,3.207) (3.692,2.985) (3.716,2.767) (3.736,2.551) (3.752,2.338) (3.765,2.127) (3.774,1.917) (3.780,1.708) (3.782,1.500) (3.780,1.292) (3.774,1.083) (3.765,0.873) (3.752,0.662) (3.736,0.449) (3.716,0.233) (3.692,0.015) (3.665,-0.207) (3.633,-0.433)};
\draw[centreteal!80,line width=.45pt] plot[smooth] coordinates {(2.746,3.622) (2.780,3.374) (2.810,3.130) (2.837,2.890) (2.859,2.654) (2.877,2.420) (2.891,2.188) (2.901,1.958) (2.907,1.729) (2.909,1.500) (2.907,1.271) (2.901,1.042) (2.891,0.812) (2.877,0.580) (2.859,0.346) (2.837,0.110) (2.810,-0.130) (2.780,-0.374) (2.746,-0.622)};
\draw[guide] plot[smooth] coordinates {(5.464,3.044) (5.430,2.875) (5.400,2.704) (5.374,2.534) (5.352,2.362) (5.334,2.190) (5.320,2.018) (5.310,1.846) (5.304,1.673) (5.302,1.500) (5.304,1.327) (5.310,1.154) (5.320,0.982) (5.334,0.810) (5.352,0.638) (5.374,0.466) (5.400,0.296) (5.430,0.125) (5.464,-0.044)};
\draw[guide] plot[smooth] coordinates {(2.429,3.689) (2.381,3.449) (2.338,3.208) (2.302,2.965) (2.270,2.722) (2.245,2.479) (2.225,2.235) (2.210,1.990) (2.202,1.745) (2.199,1.500) (2.202,1.255) (2.210,1.010) (2.225,0.765) (2.245,0.521) (2.270,0.278) (2.302,0.035) (2.338,-0.208) (2.381,-0.449) (2.429,-0.689)};
\draw[hole] (4.620,0.876) circle[radius=0.070];
\draw[hole] (4.424,2.197) circle[radius=0.070];
\draw[hole] (1.266,0.698) circle[radius=0.070];
\draw[hole] (3.232,1.889) circle[radius=0.070];
\draw[small] (3.683,1.428) circle[radius=0.047];
\draw[small] (3.678,1.267) circle[radius=0.047];
\draw[small] (3.670,1.906) circle[radius=0.047];
\draw[small] (3.671,1.585) circle[radius=0.047];
\draw[small] (3.645,2.210) circle[radius=0.047];
\draw[small] (3.662,1.732) circle[radius=0.047];
\draw[small] (3.518,1.972) circle[radius=0.048];
\draw[small] (3.513,1.011) circle[radius=0.048];
\draw[small] (3.519,1.511) circle[radius=0.048];
\draw[small] (3.501,0.845) circle[radius=0.048];
\draw[small] (3.510,1.655) circle[radius=0.048];
\draw[small] (3.506,1.832) circle[radius=0.048];
\draw[fill=centreteal!85!black,draw=centreteal!60!black,line width=.4pt] (3.495,1.339) circle[radius=0.048];
\draw[small] (3.478,2.145) circle[radius=0.048];
\draw[marked] (3.338,2.233) circle[radius=0.049];
\draw[marked] (3.357,1.750) circle[radius=0.049];
\draw[marked] (3.360,1.583) circle[radius=0.049];
\draw[marked] (3.360,1.420) circle[radius=0.049];
\draw[marked] (3.358,1.261) circle[radius=0.049];
\draw[marked] (3.353,1.086) circle[radius=0.049];
\draw[marked] (3.347,0.929) circle[radius=0.049];
\draw[marked] (3.339,0.774) circle[radius=0.049];
\draw[small] (3.222,1.330) circle[radius=0.050];
\draw[small] (3.218,1.180) circle[radius=0.050];
\draw[small] (3.211,1.004) circle[radius=0.050];
\draw[small] (3.193,1.502) circle[radius=0.050];
\draw[small] (3.175,0.829) circle[radius=0.050];
\draw[small] (3.186,1.651) circle[radius=0.050];
\draw[small] (3.047,0.894) circle[radius=0.051];
\draw[small] (3.050,1.084) circle[radius=0.050];
\draw[small] (3.033,0.735) circle[radius=0.051];
\draw[small] (3.041,1.911) circle[radius=0.051];
\draw[small] (3.018,2.252) circle[radius=0.051];
\draw[small] (3.026,2.087) circle[radius=0.051];
\draw[small] (3.034,1.421) circle[radius=0.051];
\draw[small] (3.031,1.255) circle[radius=0.051];
\draw[small] (3.029,1.746) circle[radius=0.051];
\draw[small] (3.027,1.573) circle[radius=0.051];
\draw[classical] (2.199,1.500) circle[radius=0.132];
\draw[brs] (2.199,1.500) circle[radius=0.055];
\end{scope}
\draw[leader] (2.931,5.737) -- (2.30,6.62) node[above left,inner sep=1pt] {\(\Delta\)};
\draw[leader] (3.525,1.379) -- (4.35,2.52) node[above right,inner sep=1pt] {\(\exp\Delta\)};
\draw[leader] (4.47,5.60) -- (4.72,5.86) node[above right,inner sep=1pt] {\(w_*\)};
\node[fill=centreteal!9,inner sep=1.5pt] at (0.62,4.24) {\(x\)}; \node[fill=centreteal!9,inner sep=1.5pt] at (4.37,4.24) {\(x+h\)};
\node[text=centreteal!80!black] at (5.72,6.65) {\(\mathcal T\)};
\draw[leader] (2.10,1.60) -- (1.80,1.90) node[above left,inner sep=1pt] {\(e^{w_*}\)};
\node[fill=centreteal!9,inner sep=1.5pt] at (5.37,.24) {\(|z|=e^x\)};
\node[fill=centreteal!9,inner sep=1.5pt] at (1.80,.24) {\(|z|=e^{x+h}\)};
\node[text=centreteal!80!black] at (.35,.35) {\(D\)};
\draw[guide] (8.77,4.58) -- (8.77,6.55);
\draw[guide] (12.67,4.58) -- (12.67,6.42);
\fill[excludedred!24] (11.166,4.58) rectangle (11.244,6.46);
\draw[leader] (8.45,4.58) -- (13.90,4.58);
\draw[leader] (8.77,4.52) -- ++(0,.12); \node[below,inner sep=2pt] at (8.77,4.54) {\(p\)};
\draw[leader] (10.72,4.52) -- ++(0,.12); \node[below,inner sep=2pt] at (10.72,4.54) {\(p+\frac u2\)};
\draw[leader] (11.70,4.52) -- ++(0,.12); \node[below,inner sep=2pt] at (11.70,4.54) {\(p+\frac{3u}4\)};
\draw[leader] (12.67,4.52) -- ++(0,.12); \node[below,inner sep=2pt] at (12.67,4.54) {\(p+u\)};
\draw[fill=centreteal!26,fill opacity=.55,draw=centreteal!85!black,line width=.45pt] (10.798,5.360) circle[radius=0.33];
\draw[fill=centreteal!26,fill opacity=.55,draw=centreteal!85!black,line width=.45pt] (11.631,5.920) circle[radius=0.33];
\draw[fill=centreteal!26,fill opacity=.55,draw=centreteal!85!black,line width=.45pt] (11.484,5.060) circle[radius=0.33];
\draw[fill=excludedred!22,fill opacity=.6,draw=excludedred!85!black,line width=.5pt] (11.205,5.720) circle[radius=0.33];
\draw[fill=excludedred!22,fill opacity=.6,draw=excludedred!85!black,line width=.5pt] (11.205,4.990) circle[radius=0.33];
\draw[fill=centreteal!55,fill opacity=.7,draw=centreteal!60!black,line width=.7pt] (11.051,6.24) circle[radius=0.33];
\fill (11.051,6.24) circle[radius=.03];
\draw[leader] (11.321,6.43) -- (11.72,6.70) node[right,inner sep=1.5pt] {\(B(T_\Delta(w_\Delta),10)\)};
\draw[classical] (12.67,5.55) circle[radius=.50];
\draw[brs] (12.67,5.55) circle[radius=.13];
\draw[line width=.6pt] (8.77,5.45) -- ++(0,0.21) (8.68,5.45) -- ++(.18,0) (8.68,5.66) -- ++(.18,0);
\node[right,inner sep=0pt] at (8.97,5.555) {\(2\pi\)};
\fill[centreteal!55,fill opacity=.22,even odd rule] (10.925,1.5) circle[radius=0.745] (10.925,1.5) circle[radius=0.903];
\draw[centreteal!85!black,line width=.4pt] (10.925,1.5) circle[radius=0.745] (10.925,1.5) circle[radius=0.903];
\fill[centreteal!55,fill opacity=.22,even odd rule] (10.925,1.5) circle[radius=0.943] (10.925,1.5) circle[radius=1.101];
\draw[centreteal!85!black,line width=.4pt] (10.925,1.5) circle[radius=0.943] (10.925,1.5) circle[radius=1.101];
\fill[centreteal!55,fill opacity=.22,even odd rule] (10.925,1.5) circle[radius=0.908] (10.925,1.5) circle[radius=1.066];
\draw[centreteal!85!black,line width=.4pt] (10.925,1.5) circle[radius=0.908] (10.925,1.5) circle[radius=1.066];
\fill[centreteal!80,fill opacity=.55,even odd rule] (10.925,1.5) circle[radius=0.805] (10.925,1.5) circle[radius=0.963];
\draw[centreteal!60!black,line width=.6pt] (10.925,1.5) circle[radius=0.805] (10.925,1.5) circle[radius=0.963];
\fill[excludedred!80,fill opacity=1,even odd rule] (10.925,1.5) circle[radius=0.910] (10.925,1.5) circle[radius=0.932];
\fill[figbrown!30,fill opacity=1,even odd rule] (10.925,1.5) circle[radius=1.165] (10.925,1.5) circle[radius=1.375];
\draw[figbrown,line width=.4pt] (10.925,1.5) circle[radius=1.165] (10.925,1.5) circle[radius=1.375];
\fill[figpurple!75,fill opacity=1,even odd rule] (10.925,1.5) circle[radius=1.240] (10.925,1.5) circle[radius=1.300];
\draw[guide] (10.925,1.5) circle[radius=0.34]; \fill (10.925,1.5) circle[radius=.03];
\draw[leader] (12.002,2.173) -- (12.48,2.42) node[right,inner sep=1.5pt] {\(\MD(e^{x+h})\)};
\draw[leader] (11.204,1.305) -- (12.48,0.55) node[right,inner sep=1.5pt] {\(\MD(e^x)\)};
\draw[panel] (0,4) rectangle ++(6.05,3.0);
\node[heading,fill=centreteal!9,inner sep=1.5pt] at (0.14,6.87) {\(w\)-plane};
\draw[panel] (8.15,4) rectangle ++(6.05,3.0);
\node[heading] at (8.29,6.87) {\(\eta\)-plane};
\draw[panel] (0,0) rectangle ++(6.05,3.0);
\node[heading,fill=centreteal!9,inner sep=1.5pt] at (0.14,2.87) {\(z\)-plane};
\draw[panel] (8.15,0) rectangle ++(6.05,3.0);
\node[heading] at (8.29,2.87) {\(\xi\)-plane};
\draw[map] (6.25,5.5) -- node[above=1pt] {\(T_\Delta\)} (7.95,5.5);
\draw[map] (6.25,1.5) -- node[above=1pt] {\(f\)} (7.95,1.5);
\draw[map] (3.025,3.88) -- node[right=2pt] {\(\exp\)} (3.025,3.12);
\draw[map] (11.175,3.88) -- node[right=2pt] {\(\exp\)} (11.175,3.12);
\draw[small] (.55,-0.42) circle[radius=.075]; \node[right,inner sep=3pt] at (.61,-0.42) {Proposition~\ref{locallemma}};
\draw[marked] (3.55,-0.42) circle[radius=.075]; \node[right,inner sep=3pt] at (3.61,-0.42) {\(s\le y_\Delta<s+1\)};
\draw[brs] (6.55,-0.42) circle[radius=.075]; \node[right,inner sep=3pt] at (6.61,-0.42) {\cite[Theorem~2.3]{BRS}};
\draw[classical] (10.15,-0.42) circle[radius=.09]; \node[right,inner sep=3pt] at (10.23,-0.42) {Wiman--Valiron disc};
\end{tikzpicture}
\caption{The discs of Proposition~\ref{locallemma} and their images; the diagram commutes by~\eqref{lift}.}
\label{fig:commute}
\end{figure}

Let \(x\) be the midpoint of \(I\) and put \(h=\ell/100\).
Choose \(w_*=x+h+i\vartheta\) with \(e^{w_*}\in D\) and
\(|f(e^{w_*})|=\MD(e^{x+h})\). We shall use the coordinates
\begin{equation}\label{normalise}
       w=x+i\vartheta+h\zeta,\qquad p=P(x),\qquad u=P(x+h)-p .
\end{equation}
Thus \(\sigma h\le u\le2\sigma h\), and \(\zeta=1\) corresponds to
\(w_*\). For \(|\zeta|<16\) put
\[
   F(\zeta)=e^{-p}f(e^w)\quad\text{and}\quad L(\zeta)=\log^+|F(\zeta)|
             \qquad\text{if } e^w\in D,
\]
and \(L(\zeta)=0\) if \(e^w\notin D\). The function \(f(e^w)\) need not
be defined for all these \(\zeta\). Its modulus, however, tends to
\(B<e^p\) at the boundary of \(\mathcal T\), so \(L\) vanishes near
this boundary. Locally, \(L\) is either zero or the positive part of
a harmonic function. In particular, it is locally Lipschitz,
subharmonic and harmonic where positive.

We have \(L(1)=u\). By the definition of \(\MD\) and the bounds for
\(P'_+\) on \(I\),
\begin{equation}\label{eq:upper}
  L(\zeta)\le\max\{P(x+h\Re\zeta)-p,0\}
          \le2\sigma h\max\{\Re\zeta,0\}\le32u .
\end{equation}
In particular, \(L=0\) for \(\Re\zeta\le0\). We look for centres
\(w_0=x+i\vartheta+ha\) with
\(a\in\mathcal R=[0,2]+i[-1/4,1/4]\).

Let \(m\) be the \emph{Riesz measure} of \(L\), that is, \(\Delta L=2\pi m\) in
the sense of distributions. It is a positive measure on
\(\{L=0\}\). Put \(\nabla L=0\) where \(L=0\). The following estimate will be
used twice. Between the levels \(u/2\) and \(3u/4\) it gives a set of
centres of positive area, and on a band of bounded width it gives
\eqref{count}.

\Needspace{10\baselineskip}
\begin{lemma}\label{energy}
For every Borel set \(U\subset(0,\infty)\),
\begin{equation}\label{band}
        \int_{B(0,4)\cap\{L\in U\}} |\nabla L|^2\dd A\lesssim u|U| .
\end{equation}
Moreover, \(m(B(0,4))\lesssim u\). The constants are absolute.
\end{lemma}

\begin{proof}
As \(L\) is harmonic wherever it is positive, we can integrate
by parts after smoothing the choice of levels. Take a nonnegative
\(\chi\in C_c^\infty(B(0,8))\) equal to one on \(B(0,4)\).
For \(0\le\psi\in C_c^\infty((0,\infty))\) let
\(\Phi(t)=\int_0^t(t-s)\psi(s)\dd s\), \(t\ge0\).
As \(\Phi\) vanishes near zero, \(\Phi(L)\) is smooth, and
\(\Delta\Phi(L)=\psi(L)|\nabla L|^2\). Thus
\[
 \int\chi\psi(L)|\nabla L|^2\dd A
   =\int\Phi(L)\Delta\chi\dd A
   \le 32u\|\Delta\chi\|_1\int_0^\infty\psi(s)\dd s .
\]
Here we used \eqref{eq:upper} and
\(0\le\Phi(t)\le t\int_0^\infty\psi(s)\dd s\). Comparing the two
measures on the positive real axis gives \eqref{band}. In the same way
\(2\pi m(B(0,4))\le\int L\,\Delta\chi\dd A\lesssim u\).
\end{proof}

\Needspace{8\baselineskip}
\begin{lemma}\label{centres}
There are absolute constants \(c>0\) and \(C\) with the following
property. Let \(\alpha\ge1\) and \(\rho=\alpha/u\). If \(u\) is
sufficiently large, depending on \(\alpha\), there is a Borel set
\(S\subset\mathcal R\) of area at least \(c\) such that every \(a\in S\)
satisfies
\begin{gather}
     \tfrac12u\le L(a)\le\tfrac34u,\qquad |\nabla L(a)|\ge cu,
          \label{high}\\
     L>\tfrac14u\ \text{ on } B(a,\rho),\qquad
     |\nabla L|\le Cu\ \text{ on } B(a,\rho/2). \label{gooddisc}
\end{gather}
\end{lemma}

\begin{proof}
Set \(Y=[u/2,3u/4]\).
The set \(V=\{\zeta\in B(1,1/4):L(\zeta)>3u/4\}\) has area
bounded below by an absolute constant. Indeed, the mean of \(L\)
over the disc is at least \(L(1)=u\), while \(L\le32u\).
Hence the projection of \(V\) on the imaginary axis has length
bounded below. On each horizontal segment from this axis to a
point of \(V\) (Fig.~\ref{fig:horizontal-crossing}), take the first point where \(L=3u/4\) and the
last point before it where \(L=u/2\). Between the two, \(L\)
stays in \(Y\) and increases by \(u/4\). Integrating over all such
heights gives
\[
      \int_{\mathcal R\cap\{L\in Y\}}|\nabla L|\dd A\ge 2c_1u
\]
for some absolute \(c_1>0\). Since \(|\mathcal R|=1\), at least
\(c_1u\) of this integral comes from the set
\(S_0=\{\zeta\in\mathcal R:L(\zeta)\in Y,\ |\nabla L(\zeta)|\ge c_1u\}\).
The Cauchy--Schwarz inequality and \eqref{band} with \(U=Y\) now give
\(c_1^2u^2\lesssim |S_0|u^2\). Thus \(|S_0|\gtrsim1\), and the points of
\(S_0\) satisfy \eqref{high}.
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[diagram,x=5.55cm,y=5.55cm]
\def\sliceheight{0.105}
\def\excursion{(.515,.25) .. controls (.519,.195) and (.540,.141) .. (.553,\sliceheight)
  .. controls (.565,.070) and (.590,.040) .. (.614,.040)
  .. controls (.638,.040) and (.665,.071) .. (.676,\sliceheight)
  .. controls (.688,.141) and (.702,.198) .. (.722,.25)}
\def\lowerlevel{(.802,.25) .. controls (.767,.218) and (.762,.150) .. (.792,\sliceheight)
  .. controls (.813,.044) and (.842,-.069) .. (.828,-.132)
  .. controls (.817,-.189) and (.807,-.224) .. (.814,-.25)}
\def\upperlevel{(.990,.25) .. controls (.942,.222) and (.924,.151) .. (.919,\sliceheight)
  .. controls (.913,.053) and (.915,.007) .. (.910,-.046)
  .. controls (.906,-.107) and (.919,-.181) .. (.950,-.25)}
\def\steeppart{(.65,-.126) .. controls (.78,-.142) and (.91,-.082) .. (1.04,-.119)
  -- (1.04,.204) .. controls (.93,.239) and (.79,.195) .. (.65,.208) -- cycle}
\def\centreset{(.844,-.089) .. controls (.834,-.066) and (.827,-.016) .. (.833,.014)
  .. controls (.835,.057) and (.855,.094) .. (.875,.099)
  .. controls (.895,.101) and (.906,.080) .. (.899,.054)
  .. controls (.888,.020) and (.891,-.039) .. (.882,-.071)
  .. controls (.871,-.105) and (.855,-.104) .. (.844,-.089) -- cycle}
\fill[figink!9] (-.33,-.25) rectangle (0,.25);
\node at (-.165,.045) {\(L=0\)};
\fill[centreteal!11] \excursion -- cycle;
\path[fill=centreteal!11,even odd rule]
  \lowerlevel -- (2,-.25) -- (2,.25) -- cycle
  \upperlevel -- (2,-.25) -- (2,.25) -- cycle;
\begin{scope}
  \clip (1,0) circle[radius=.25];
  \fill[figbrown!22] \upperlevel -- (2,-.25) -- (2,.25) -- cycle;
\end{scope}
\begin{scope}[even odd rule]
  \clip \lowerlevel -- (2,-.25) -- (2,.25) -- cycle
        \upperlevel -- (2,-.25) -- (2,.25) -- cycle;
  \fill[figpurple!27] \steeppart;
  \draw[figpurple,densely dashed,line width=.6pt] \steeppart;
\end{scope}
\begin{scope}
  \clip \steeppart;
  \draw[figpurple,densely dashed,line width=.7pt] \lowerlevel;
  \draw[figpurple,densely dashed,line width=.7pt] \upperlevel;
\end{scope}
\draw[centreteal,line width=.5pt] \excursion;
\draw[centreteal,line width=.5pt] \lowerlevel;
\draw[figbrown,line width=.5pt] \upperlevel;
\path[fill=centreteal!45,draw=centreteal!80!black,line width=.5pt] \centreset;
\draw[branchblue,line width=.6pt] (1,0) circle[radius=.25];
\draw[guide] (0,-.25) -- (2,-.25) -- (2,.25) -- (0,.25);
\draw[leader,->] (-.33,0) -- (2.10,0) node[right,inner sep=2pt,text=figink] {\(\Re\zeta\)};
\draw[leader,->] (0,-.25) -- (0,.30) node[above,inner sep=2pt,text=figink] {\(\Im\zeta\)};
\node[below left,inner sep=2pt] at (0,0) {\(0\)};
\node[below left,inner sep=2pt] at (2,0) {\(2\)};
\node[below left,inner sep=3pt] at (2,.25) {\(\mathcal R\)};
\draw[figink,line width=.55pt] (0,\sliceheight) -- (1.13,\sliceheight);
\draw[figink,line width=1.5pt] (.792,\sliceheight) -- (.919,\sliceheight);
\foreach \x in {0,.792,.919,1.13} \fill (\x,\sliceheight) circle[radius=1.35pt];
\node[left,inner sep=3pt] at (0,\sliceheight) {\(iy\)};
\node at (.30,-.13) {\(L<u/2\)};
\node[text=centreteal!75!black] at (.617,.188) {\(L\in Y\)};
\draw[leader] (.802,.25) -- (.745,.305);
\node[above left,inner sep=1pt,text=centreteal!75!black] at (.765,.300) {\(L=u/2\)};
\draw[leader] (.990,.25) -- (1.045,.305);
\node[above right,inner sep=1pt,text=figbrown] at (1.025,.300) {\(L=3u/4\)};
\draw[leader] (.862,.160) -- (1.335,.160) node[right,inner sep=2pt,text=figpurple] {\(S_0\)};
\fill (.862,.030) circle[radius=1.35pt];
\draw[leader] (.862,.030) -- (.715,.030) node[left,inner sep=2pt] {\(a\)};
\draw[leader] (.850,-.075) -- (.715,-.100) node[left,inner sep=2pt,text=centreteal!75!black] {\(S\)};
\node[text=figbrown] at (1.095,-.130) {\(V\)};
\draw[leader] (1.205,-.143) -- (1.335,-.160) node[right,inner sep=2pt,text=branchblue] {\(B(1,\tfrac14)\)};
\fill[figbrown] (1,0) circle[radius=1.5pt];
\node[below right,inner sep=2pt,text=figbrown] at (1,0) {\(1\)};
\end{tikzpicture}
\caption{A horizontal segment crossing the band \(u/2\le L\le 3u/4\).}
\label{fig:horizontal-crossing}
\end{figure}

For most \(a\in S_0\) we now want a disc about \(a\) on which \(L>u/4\).
We shall first find a circle on which this holds and then use
the winding number argument of Bergweiler, Rippon and
Stallard~\cite[Lemma~9.1]{BRS} to fill in the disc.

By \eqref{band} and \eqref{eq:upper},
\(\int_{B(0,4)}|\nabla L|^2\dd A\lesssim u^2\). Hence Fubini's theorem
and Lemma~\ref{energy} give, for large \(u\),
\[
 \int_{S_0}\int_{B(a,2\rho)}|\nabla L|^2\dd A\,\dd A_a
     \lesssim\rho^2u^2,\qquad
 \int_{S_0}m(B(a,2\rho))\dd A_a\lesssim\rho^2u=\frac{\alpha^2}u .
\]
Since \(|S_0|\gtrsim1\), there is an absolute constant \(C_1\) such that,
for large \(u\), every point \(a\) of a Borel set \(S\subset S_0\) of at
least half the area of \(S_0\) satisfies
\begin{equation}\label{smallmass}
 \int_{B(a,2\rho)}|\nabla L|^2\dd A\le C_1\rho^2u^2,\qquad
 m(B(a,2\rho))<1 .
\end{equation}

Fix \(a\in S\). By \eqref{smallmass} and polar integration,
some circle \(C_t=\partial B(a,t)\), \(\rho<t<2\rho\), satisfies
\(\int_{C_t}|\nabla L|^2\dd s\le C_1\rho u^2\). Hence
\[
 \operatorname{osc}_{C_t} L
 \le\left(2\pi t\int_{C_t}|\nabla L|^2\dd s\right)^{1/2}
 \le(4\pi C_1)^{1/2}\rho u=(4\pi C_1)^{1/2}\alpha .
\]
By subharmonicity, \(\max_{C_t}L\ge L(a)\ge u/2\). Thus \(L>u/4\) on
\(C_t\) for large \(u\). In particular, \(F\) is defined and
\(L=\log|F|\) near this circle, so Green's formula and
the Cauchy--Riemann equations give
\[
 m(B(a,t))=\frac1{2\pi}\int_{C_t}\partial_n L\dd s
 =\frac1{2\pi i}\int_{C_t}\frac{F'}F\dd\zeta\in\Z .
\]
The last integral is the winding number of \(F(C_t)\) about zero.
It only requires \(F\) near \(C_t\). By \eqref{smallmass},
\(0\le m(B(a,t))<1\), so \(m(B(a,t))=0\) and \(L\) is harmonic in
\(B(a,t)\). The minimum principle now gives \(L>u/4\) in this disc,
and in particular in \(B(a,\rho)\) (Fig.~\ref{fig:positive-disc}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[diagram]
\fill[branchblue!7,even odd rule] (0,0) circle[radius=1.55] (0,0) circle[radius=.775];
\draw[branchblue!80,line width=.5pt] (0,0) circle[radius=1.55];
\draw[branchblue!80,densely dashed,line width=.5pt] (0,0) circle[radius=.775];
\draw[centreteal,line width=1.3pt] (0,0) circle[radius=1.18];
\draw[leader,->] (0,0) -- (128:1.55);
\node[inner sep=1pt] at (150:.50) {\(2\rho\)};
\draw[leader] (-140:.775) -- (-1.62,-1.28) node[left,inner sep=1.5pt,text=branchblue] {\(\rho\)};
\filldraw[fill=white,draw=excludedred,densely dashed,line width=.6pt] (.20,-.50) ellipse[x radius=.20,y radius=.13];
\draw[leader] (.36,-.58) -- (1.62,-1.02) node[right,inner sep=1.5pt,text=excludedred] {hole?};
\fill (0,0) circle[radius=.04] node[right,inner sep=2.5pt] {\(a\)};
\draw[leader] (22:1.18) -- (1.86,.62) node[right,inner sep=1.5pt,text=centreteal!80!black] {\(C_t\)};
\draw[map] (2.35,0) -- node[above=1pt] {\(m(B(a,t))\in\mathbb Z\)}
  node[below=1pt] {\(0\le m(B(a,t))<1\)} (4.95,0);
\begin{scope}[shift={(7.2,0)}]
\draw[branchblue!80,line width=.5pt] (0,0) circle[radius=1.55];
\filldraw[fill=centreteal!11,draw=centreteal,line width=.8pt] (0,0) circle[radius=1.18];
\filldraw[fill=centreteal!25,draw=branchblue!80,densely dashed,line width=.5pt] (0,0) circle[radius=.775];
\fill (0,0) circle[radius=.04] node[below right,inner sep=2pt] {\(a\)};
\draw[leader] (22:1.18) -- (1.86,.62) node[right,inner sep=1.5pt,text=centreteal!80!black] {\(C_t\)};
\draw[leader] (-20:.70) -- (1.86,-.55) node[right,inner sep=1.5pt,text=branchblue] {\(B(a,\rho)\)};
\end{scope}
\node at (0,-1.90) {\(L>u/4\) on \(C_t\)};
\node at (7.2,-1.90) {\(L\) harmonic and \(L>u/4\) in \(B(a,t)\)};
\end{tikzpicture}
\caption{One circle on which \(L>u/4\) suffices to obtain a whole disc.}
\label{fig:positive-disc}
\end{figure}

Since \(L\) is harmonic in \(B(a,\rho)\), the function \(|\nabla L|^2\) is
subharmonic there. Its mean value inequality on discs of radius
\(\rho/2\) and \eqref{smallmass} give \(|\nabla L|\lesssim u\) on
\(B(a,\rho/2)\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{locallemma}]
We use Lemma~\ref{centres} with a constant \(\alpha\ge1\) to be chosen
below. Let \(a\in S\). By \eqref{gooddisc}, \(F\) is defined and has no
zeros in \(B(a,\rho)\), so it has a holomorphic logarithm \(g\) there, with
\(|g'|=|\nabla L|\le Cu\) on \(B(a,\rho/2)\). Cauchy's estimate gives
\(|g''|\le4Cu/\rho\) on \(B(a,\rho/4)\). Let
\(\tau=\min\{1/8,c/(16C)\}\). On \(B(a,2\tau\rho)\) we then have
\[
      |g'-g'(a)|\le8C\tau u\le\tfrac12cu\le\tfrac12|g'(a)| .
\]
The difference quotient of \(g\) at distinct points is the average of
\(g'\) along the segment joining them. Hence \(g\) is univalent on
\(B(a,2\tau\rho)\), we have \(|g'|\asymp u\) there, and the image of
\(B(a,\tau\rho)\) contains the disc of radius
\(cu\tau\rho/2=c\tau\alpha/2\) about \(g(a)\). As \(c\) and \(\tau\) do
not depend on \(\alpha\), we can fix \(\alpha\) such that this radius is
at least \(10\).

Choose a maximal family of points \(a\in S\) for which the closed discs
of radius \(\tau\rho\) about \(a\) are pairwise disjoint. The closed
discs of radius \(2\tau\rho\) cover \(S\), which has area
\(\gtrsim1\), so the number of points is
\(\asymp(\tau\rho)^{-2}\asymp u^2\asymp(\sigma\ell)^2\). For each of
these points let
\[
   w_\Delta=x+i\vartheta+ha,\qquad d=h\tau\rho,\qquad
   T_\Delta(w)=p+g(\zeta) .
\]
By the definition of \(F\) this is a logarithm of \(f(e^w)\). Since
\(u/h\asymp\sigma\), we have \(d\asymp1/\sigma\) and
\(|T_\Delta'|\asymp\sigma\) on \(\overline\Delta\). This proves (b). The centres lie in
the rectangle \(x+i\vartheta+h\mathcal R\), which has width \(2h\) and
height \(h/2\), and \(d\le h\) if \(\sigma\ell\) is large. As
\(h=\ell/100\), this proves (a).

We have \(y_\Delta=p+L(a)\), which lies between \(p+u/2\) and
\(p+3u/4=P(x+h)-u/4\). For large \(u\) this gives the first part of (c). For
\eqref{count} we use \eqref{band} on a narrow band. Suppose that
\(s\le y_\Delta<s+1\). On \(B(a,\tau\rho)\) we have
\[
   |L-L(a)|\lesssim u\tau\rho=\tau\alpha\lesssim1,\qquad
   |\nabla L|=|g'|\gtrsim u .
\]
Each such disc thus contributes \(\gtrsim u^2(\tau\rho)^2\asymp1\) to
the integral of \(|\nabla L|^2\) over a common band of levels of bounded
width. The discs are disjoint and lie in \(B(0,4)\), so \eqref{band}
bounds their number by \(O(u)\). This is \eqref{count}.
\end{proof}

The centres of our discs are not points of maximum modulus. As
\(u/2\le L\le3u/4\) there, we have
\[
          \MD(e^x)=e^p<|f(e^w)|<e^{p+u}=\MD(e^{x+h})
\]
on the discs for large \(u\). The lower bound is all we need for fast
escape. The discs fill a fixed proportion of the rectangle
\(x+i\vartheta+h\mathcal R\).

\section{Successive pullbacks}\label{sec:construction}

\subsection{The choice of intervals}\label{sec:intervals}
Recall that \(P(t)=\log\MD(e^t)\) by \eqref{functions}. For
\(j\in\Z\) we call the strip \(\{j<\Re w<j+1\}\) \emph{column} \(j\). The
exponential function maps it onto the annulus \(\ann{e^j}{e^{j+1}}\). To
apply Proposition~\ref{locallemma} in this column, we divide \((j,j+1)\) wherever
the slope of \(P\) passes a power of two (Fig.~\ref{fig:windows}).
An interval on which \(2^m\le P'_+<2^{m+1}\) is discarded if its length
is less than \(1/(m(m+1))\). These bounds are summable, so the remaining
intervals still cover almost the whole column.

\Needspace{11\baselineskip}
\begin{lemma}\label{lem:windows}
For every sufficiently large integer \(j\) there is a finite family
\(\calI_j\) of disjoint open subintervals of \((j,j+1)\) of
total length \(1-o(1)\) as \(j\to\infty\).
On each \(I\in\calI_j\) we have
\(\sigma_I\le P'_+\le2\sigma_I\), where \(\sigma_I\to\infty\)
uniformly as \(j\to\infty\). Moreover,
\begin{equation}\label{eq:window-small}
  |I|\ge\frac{c}{(\log\sigma_I)^2},\qquad
  \sup P(I)\le Cj\sigma_I .
\end{equation}
Under the growth assumption \eqref{growth}, the total number of
these intervals in \((N,2N)\) satisfies
\begin{equation}\label{eq:howmany}
                   \sum_{N\le j<2N}\#\calI_j\le N^{q+o(1)}.
\end{equation}
\end{lemma}

\begin{proof}
Fix \(t_0\) on the tail of strict increase of \(P\). For each integer \(m\) take the interior of the set
\[
        \{t\in (j,j+1): 2^m\le P'_+(t)<2^{m+1}\}.
\]
By monotonicity this is an interval if nonempty. There are only
finitely many such intervals and they cover \((j,j+1)\) up to
finitely many points. Since \(P'_+(t)\ge(P(t)-P(t_0))/(t-t_0)\to\infty\), the
least index \(m\) tends to infinity.

Discard intervals of length less than \(1/(m(m+1))=1/m-1/(m+1)\). If \(m_0\) is
the least index, their total length is at most \(1/m_0\). On each remaining
interval \(I\) put \(\sigma_I=2^m\). This gives the first bound in
\eqref{eq:window-small}. The second follows from
\(P(t)\le P(t_0)+(t-t_0)P'_+(t)\).

To count the intervals we make the subdivision on \((N,2N)\) before
cutting at the integers. Each \(m\) then occurs at most once.
Since \(P'_+(2N)\le P(2N+1)-P(2N)\), there are at most
\(O(1+\log P(2N+1))\) such indices. Cutting at the integers adds
at most \(N\) intervals. Under \eqref{growth} we have
\(\log P(t)\le t^{q+o(1)}\), which gives \eqref{eq:howmany}.
\end{proof}

\Needspace{6\baselineskip}
The count \eqref{eq:howmany} is the only consequence of the growth
hypothesis that we need. We shall use it in Section~\ref{sec:haus}.
Write \(\ell_I=|I|\). By \eqref{eq:window-small},
\(\sigma_I\ell_I\to\infty\) uniformly as \(j\to\infty\), as required
in Proposition~\ref{locallemma}. Since the intervals in \(\calI_j\) have
total length \(1-o(1)\), we also have, for all large \(j\),
\begin{equation}\label{eq:supply}
                    \sum_{I\in\calI_j}\ell_I\ge\tfrac12 .
\end{equation}
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[diagram,x=9.2mm,y=9mm]
\node[heading] at (-.10,3.62) {(a) Grouping comparable slopes};
\draw[leader,->] (-.18,0)--(6.55,0) node[right,inner sep=2pt,text=figink] {\(t\)};
\draw[leader,->] (0,-.11)--(0,2.95);
\foreach \a/\b/\y in {0/1.87/.62,1.87/2.04/1.05,2.04/3.21/1.48,3.21/5.23/1.91,5.23/6.2/2.34}{
  \draw[figink!25,line width=.4pt,densely dashed] (\a,0)--(\a,\y) (\b,0)--(\b,\y);
  \draw[branchblue,line width=1.3pt] (\a,\y)--(\b,\y);
}
\foreach \a/\b in {0/1.87,2.04/3.21,3.21/5.23,5.23/6.2}{
   \fill[centreteal!15] (\a,.045) rectangle (\b,.27);
   \draw[centreteal,line width=.8pt] ({\a+.50*(\b-\a)},.045)--({\a+.50*(\b-\a)},.27);
}
\fill[excludedred!30] (1.87,.045) rectangle (2.04,.27);
\node[below,inner sep=3pt] at (0,0) {\(j\)};
\node[below,inner sep=3pt] at (6.2,0) {\(j+1\)};
\node[anchor=west,text=branchblue,inner sep=2pt] at (.10,2.55) {\(\lfloor\log_2 P'_+(t)\rfloor\)};
\draw[leader,->] (1.60,-.50) -- (1.93,-.06);
\node[below,inner sep=2pt,text=excludedred] at (1.55,-.45) {omitted};
\draw[leader,->] (4.22,-.50) -- (4.22,-.06);
\node[below,inner sep=2pt,text=centreteal!80!black] at (4.22,-.45) {midpoint};
\draw[<->,draw=figink!70,line width=.45pt] (3.21,.72)--node[above,inner sep=2pt] {\(\ell_I\)}(5.23,.72);
\begin{scope}[shift={(8.35,0)}]
\node[heading] at (-.10,3.62) {(b) One interval \(I\)};
\fill[centreteal!13] (0,1.78) rectangle (6.4,2.07);
\fill[centreteal!75] (3.2,1.78) rectangle (3.264,2.07);
\draw[centreteal,line width=.7pt] (0,1.72)--(0,2.13) (6.4,1.72)--(6.4,2.13);
\draw[<->,draw=figink!70,line width=.45pt] (0,2.42)--node[above,inner sep=2pt] {\(\ell_I\)}(6.4,2.42);
\draw[leader] (3.2,1.75)--(2.88,1.46) node[below left,inner sep=1pt,text=figink] {\(x\)};
\draw[leader] (3.264,1.75)--(3.62,1.46) node[below right,inner sep=1pt,text=figink] {\(x+h\)};
\node[anchor=east,inner sep=0pt] at (6.4,1.02) {\(h=\ell_I/100\)};
\draw[map] (.90,1.63)--node[left,inner sep=2.5pt] {\(P\)}(.90,.50);
\filldraw[fill=branchblue!9,draw=branchblue,line width=.5pt] (.14,.08) rectangle (6.26,.37);
\fill[branchblue!45] (3.20,.08) rectangle (3.33,.37);
\fill[branchblue] (3.265,.08) rectangle (3.298,.37);
\draw[leader] (3.28,.40)--(3.88,.78) node[right,inner sep=1.5pt,text=branchblue] {\(y_\Delta\)};
\node[below,inner sep=3pt,text=branchblue] at (3.2,.08) {\(P(I)\)};
\end{scope}
\end{tikzpicture}
\caption{Partition of \((j,j+1)\) according to the size of \(P'_+\).}
\label{fig:windows}
\end{figure}

\subsection{Choosing the next discs}\label{sec:grid}
For each \(I\in\calI_j\) with \(j\) large we fix a family \(\calD_I\) as in
Proposition~\ref{locallemma}. We may translate its discs
by \(2\pi im\), \(m\in\Z\), since \(f(e^w)\) has period \(2\pi i\).
On the translate we use \(T_\Delta(w-2\pi im)\) as the branch of the
logarithm. Thus all translates of a disc have the same image and the same
\(y_\Delta\).

Let \(\Delta\) be one of these discs. Its image contains
\(B(T_\Delta(w_\Delta),10)\). We only use the first column to the right
of \(T_\Delta(w_\Delta)\). Let \(j(\Delta)\) be the integer with
\[
            y_\Delta<j(\Delta)\le y_\Delta+1 .
\]
For each \(I'\in\calI_{j(\Delta)}\) we translate the family \(\calD_{I'}\)
so that its discs lie in \(B(T_\Delta(w_\Delta),5)\). This is possible
because they lie in column \(j(\Delta)\) and in a horizontal strip of
height at most one. We can translate this strip so that its centre line
has distance at most \(\pi\) from \(T_\Delta(w_\Delta)\), and
\(2^2+(\pi+1/2)^2<5^2\). The discs obtained in this way from all
\(I'\in\calI_{j(\Delta)}\) are called the \emph{children} of \(\Delta\)
(Fig.~\ref{fig:onestep}). Their closures are pairwise disjoint, since the
intervals \(I'\) are disjoint, and by Proposition~\ref{locallemma}
\begin{equation}\label{eq:inclusion}
   \overline{\Delta'}\subset B(T_\Delta(w_\Delta),10)
        \subset T_\Delta(\Delta)
      \qquad\text{for every child \(\Delta'\) of \(\Delta\)} .
\end{equation}
By \eqref{lift}, \(f\) maps \(\exp\Delta\) over the annulus
\(\ann{e^{j(\Delta)}}{e^{j(\Delta)+1}}\). As in~\cite[Section~3]{Cui}, this is the only annulus we use for \(\Delta\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[diagram,child/.style={source,line width=.3pt}]
\node[heading] at (0,4.34) {(a) A disc \(\Delta\)};
\fill[centreteal!12] (.40,.46) rectangle (1.74,3.74);
\draw[guide] (.10,.46)--(.10,3.74) (2.15,.46)--(2.15,3.74);
\node[below,inner sep=2.5pt] at (.10,.46) {\(j\)};
\node[below,inner sep=2.5pt] at (2.15,.46) {\(j+1\)};
\draw[<->,draw=figink!75,line width=.45pt] (.40,.86)--node[above,inner sep=2pt]{\(I\)}(1.74,.86);
\draw[child] (0.869,1.793) circle[radius=0.048];
\draw[child] (0.866,1.946) circle[radius=0.048];
\draw[child] (0.865,2.092) circle[radius=0.048];
\draw[child] (0.894,2.252) circle[radius=0.048];
\draw[child] (0.882,2.420) circle[radius=0.048];
\draw[child] (1.033,1.778) circle[radius=0.048];
\draw[child] (1.024,1.950) circle[radius=0.048];
\draw[child] (1.021,2.092) circle[radius=0.048];
\draw[child] (1.019,2.253) circle[radius=0.048];
\draw[child] (1.031,2.434) circle[radius=0.048];
\draw[child] (1.186,1.767) circle[radius=0.048];
\draw[child] (1.182,1.955) circle[radius=0.048];
\draw[child] (1.176,2.104) circle[radius=0.048];
\draw[child] (1.186,2.266) circle[radius=0.048];
\draw[child] (1.185,2.427) circle[radius=0.048];
\draw[child] (1.346,1.783) circle[radius=0.048];
\draw[child] (1.359,1.942) circle[radius=0.048];
\draw[child] (1.335,2.086) circle[radius=0.048];
\draw[fill=centreteal!85!black,draw=centreteal!60!black,line width=.4pt] (1.360,2.260) circle[radius=0.048];
\draw[child] (1.336,2.435) circle[radius=0.048];
\draw[child] (1.504,1.786) circle[radius=0.048];
\draw[child] (1.514,1.933) circle[radius=0.048];
\draw[child] (1.498,2.112) circle[radius=0.048];
\draw[child] (1.491,2.269) circle[radius=0.048];
\draw[child] (1.489,2.427) circle[radius=0.048];
\draw[leader] (1.390,2.300)--(1.52,2.84) node[above,inner sep=1pt,text=figink] {\(\Delta\)};
\draw[map] (2.36,2.10)--node[above=1pt] {\(T_\Delta\)}(3.26,2.10);
\begin{scope}[shift={(4.46,2.10)}]
\coordinate (liftview) at (0,0);
\node[heading] at (-1.00,2.24) {(b) Its children};
\fill[branchblue!7] (-1.00,-1.64) rectangle (3.04,1.64);
\fill[branchblue!12] (.85,-1.64) rectangle (1.75,1.64)
                     (1.85,-1.64) rectangle (2.75,1.64);
\foreach \h/\ink/\idx in {.77/centreteal/1,-.77/figbrown/2}{
  \begin{scope}[shift={(0,\h)}]
  \path[fill=\ink!13,draw=\ink!78!black,line width=.46pt]
       (3.04,.32) .. controls (1.44,.32) and (-.335,.292) .. (-.335,0)
                   .. controls (-.335,-.292) and (1.44,-.32) .. (3.04,-.32);
  \node[text=\ink!88!black,inner sep=0pt,font=\scriptsize] at (1.80,{.76*\h})
       {\(\exp^{-1}(D_{\idx})\)};
  \end{scope}}
\draw[branchblue!55,line width=.5pt] (-1.00,-1.64) rectangle (3.04,1.64);
\draw[guide] (.80,-1.64)--(.80,1.64) (2.80,-1.64)--(2.80,1.64);
\fill[branchblue] (0,0) circle[radius=.045];
\node[text=branchblue,anchor=south,inner sep=1.5pt] at (-.10,.02) {\(T_\Delta(w_\Delta)\)};
\draw[branchblue,densely dotted,line width=.6pt] (0,-.06)--(0,-1.64);
\node[below,inner sep=3pt,text=branchblue] at (0,-1.64) {\(y_\Delta\)};
\node[below,inner sep=3pt] at (.84,-1.64) {\(j(\Delta)\)};
\node[below,inner sep=3pt] at (2.74,-1.64) {\(j(\Delta)+1\)};
\end{scope}
\draw[map] (7.72,2.10)--node[above=1pt] {\(\exp\)}(8.62,2.10);
\begin{scope}[shift={(10.86,2.10)}]
\coordinate (ringview) at (0,0);
\node[heading] at (-1.98,2.24) {(c) One annulus, two tracts};
\fill[branchblue!9,even odd rule] (0,0) circle[radius=1.72] (0,0) circle[radius=.63275];
\foreach \sgn/\ink/\idx in {-1/centreteal/1,1/figbrown/2}{
  \begin{scope}[xscale=\sgn]
    \path[draw=\ink!85!black,fill=\ink!12,line width=.5pt]
       (2.03,1.28) .. controls (.90,.56) and (.36,.39) .. (.36,0)
                   .. controls (.36,-.39) and (.90,-.56) .. (2.03,-1.28);
    \begin{scope}
    \pgfseteorule\clip (0,0) circle[radius=1.72] (0,0) circle[radius=.63275];
    \path[draw=\ink!85!black,fill=\ink!23,line width=.5pt]
       (2.03,1.28) .. controls (.90,.56) and (.36,.39) .. (.36,0)
                   .. controls (.36,-.39) and (.90,-.56) .. (2.03,-1.28);
    \end{scope}
    \node[text=\ink!90!black,inner sep=0pt] at (1.30,.47) {\(D_{\idx}\)};
  \end{scope}}
\draw[figink!85,line width=.5pt] (0,0) circle[radius=1.72] (0,0) circle[radius=.63275];
\fill[figink] (0,0) circle[radius=.027] node[below,inner sep=2.5pt] {\(0\)};
\draw[leader] (57:1.72)--(1.28,1.64) node[right,inner sep=1pt] {\(|\xi|=e^{j(\Delta)+1}\)};
\draw[leader] (-64:.63275)--(1.02,-1.80) node[right,inner sep=1pt] {\(|\xi|=e^{j(\Delta)}\)};
\end{scope}
\foreach \mid/\h/\argzero/\ink in {.25/.77/180/centreteal,.75/-.77/0/figbrown}{
  \foreach \dx in {-.094,0,.094}{
    \pgfmathsetmacro{\radchild}{1.72*exp(\mid+\dx-1)}
    \foreach \dy in {-.145,0,.145}{
      \path[draw=\ink!85!black,fill=\ink!43,line width=.34pt]
       ([shift={({.8+2*(\mid+\dx)},{\h+\dy})}]liftview) circle[radius=.054];
      \path[draw=\ink!90!black,fill=\ink!53,line width=.28pt]
       ([shift={({\argzero+deg(\dy)}:\radchild)}]ringview) circle[radius={.034*\radchild}];
    }}}
\end{tikzpicture}
\caption{A disc, some of its children and their images under the exponential function.}
\label{fig:onestep}
\end{figure}

Suppose that \(\Delta\) comes from the interval \(I\in\calI_j\). Then
\(j(\Delta)\in P(I)\), since \(y_\Delta\) has distance at least \(10\)
from the endpoints of \(P(I)\). Thus \eqref{eq:window-small} gives
\begin{equation}\label{eq:transition}
       P(j)\le j(\Delta)\le Cj\sigma_I,\qquad j(\Delta)\in P(I).
\end{equation}
The lower bound implies \(j(\Delta)/j\to\infty\) uniformly and will give
fast escape. The inclusion on the right also lets us work backwards.
Since \(P\) is strictly increasing and the intervals are disjoint,
\(j(\Delta)\) determines the interval \(I\).

\subsection{Pullback scales and fast escape}\label{sec:scales}
Let \(R\) be large. We fix an integer \(j_0\) with \(e^{j_0}\ge R\), an
interval \(I_0\in\calI_{j_0}\) and a disc \(\Delta_0\in\calD_{I_0}\). A
\emph{path} is a finite or infinite sequence
\(\Delta_0,\Delta_1,\ldots\) in which \(\Delta_{n+1}\) is a child of
\(\Delta_n\) for every \(n\). We write \(c_n\) for the centre of
\(\Delta_n\) and \(T_n\) for its branch \(T_{\Delta_n}\). We also write
\(I_n\) for the interval from which \(\Delta_n\) comes, \(\ell_n\) and
\(\sigma_n\) for its length and slope, and \(j_n\) for the column which
contains \(\Delta_n\). Thus \(j_{n+1}=j(\Delta_n)\).

We now pull each disc back to the initial disc along its path. Put
\(B_{n+1}=B(T_n(c_n),10)\), and let \(\psi_n\) be the inverse of \(T_n\)
with values in \(\Delta_n\). It is defined on \(B_{n+1}\). Put
\(\Psi_0=\operatorname{id}\) and, for \(n\ge1\),
\[
    \Psi_n=\psi_0\circ\psi_1\circ\cdots\circ\psi_{n-1}
            \quad\text{on } B_n,\qquad
    C_n=\Psi_n(\overline{\Delta_n}),
\]
with \(C_0=\overline{\Delta_0}\). By \eqref{eq:inclusion} the entire
composition \(\Psi_n\) is defined and univalent on \(B_n\), and
\[
            C_n\subset\Psi_n(B_n)\subset C_{n-1}\qquad(n\ge1).
\]
Figure~\ref{fig:nested-pullbacks} shows three steps. There primes
distinguish the two choices in \(B_1\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[diagram,x=7.7mm,y=7.9mm,
  first/.style={draw=branchblue,fill=branchblue!14,line width=.5pt},
  second/.style={draw=figbrown,fill=figbrown!20,line width=.45pt},
  third/.style={draw=figpurple,fill=figpurple!60,line width=.4pt},
  forward/.style={map,line width=.55pt},
  pullback/.style={->,line width=.55pt}]
  \filldraw[fill=figink!3,draw=figink!70,line width=.55pt] (0,0) circle[radius=1.62];
  \node[above,inner sep=2.5pt] at (0,1.62) {\(C_0=\overline{\Delta_0}\)};
  \draw[figink!60,densely dashed,line width=.5pt,fill=figink!2] plot[smooth cycle,tension=.8] coordinates
    {(3.02,.05) (3.40,1.16) (4.62,1.70) (5.92,1.27) (6.44,.02) (5.98,-1.24) (4.72,-1.69) (3.42,-1.20)};
  \node[above,inner sep=2.5pt] at (4.70,1.68) {\(T_0(\Delta_0)\)};
  \filldraw[fill=white,draw=figink!60,line width=.5pt] (4.72,0) circle[radius=1.42];
  \node[inner sep=1pt] at (3.86,0) {\(B_1\)};
  \draw[forward] (1.72,.20) -- node[above,inner sep=1.5pt] {\(T_0\)} (2.96,.20);
  \draw[pullback,figink] (2.96,-.20) -- node[below,inner sep=1.5pt] {\(\psi_0\)} (1.72,-.20);
  \foreach \direction/\primemark/\toplabel/\bottomlabel/\positivechild/\negativechild in
    {1/{}/above/below/a/b,-1/{\prime}/below/above/b/a} {
    \begin{scope}[shift={(-.20,{\direction*.62})},yscale=\direction]
      \draw[first] plot[smooth cycle,tension=.77] coordinates
        {(-.40,-.04) (-.20,-.35) (.26,-.29) (.40,.02) (.26,.31) (-.14,.34)};
      \draw[second] plot[smooth cycle,tension=.75] coordinates
        {(-.17,.14) (-.02,.27) (.17,.24) (.21,.13) (.08,.055) (-.11,.058)};
      \draw[third] (.073,.165) ellipse[x radius=.060,y radius=.045];
      \draw[second] plot[smooth cycle,tension=.73] coordinates
        {(-.18,-.150) (-.10,-.078) (.11,-.088) (.19,-.18) (.10,-.250) (-.13,-.252)};
      \draw[third] (.022,-.172) ellipse[x radius=.055,y radius=.045];
      \draw[leader] (-.40,0) -- (-.60,0)
        node[left,inner sep=1pt,text=branchblue,font=\scriptsize] {\(C_1^{\primemark}\)};
      \draw[leader] (.18,.20) -- (.50,.25)
        node[right,inner sep=1pt,text=figbrown,font=\scriptsize] {\(C_{2,\positivechild}^{\primemark}\)};
      \draw[leader] (.18,-.18) -- (.50,-.25)
        node[right,inner sep=1pt,text=figbrown,font=\scriptsize] {\(C_{2,\negativechild}^{\primemark}\)};
    \end{scope}
    \begin{scope}[shift={(4.85,{\direction*.62})},yscale=\direction]
      \draw[first] (0,0) circle[radius=.40];
      \draw[second] plot[smooth cycle,tension=.77] coordinates
        {(-.21,.145) (-.08,.28) (.11,.26) (.26,.15) (.16,.046) (-.10,.056)};
      \draw[third] (.087,.165) ellipse[x radius=.066,y radius=.058];
      \draw[second] plot[smooth cycle,tension=.73] coordinates
        {(-.19,-.125) (-.11,-.056) (.13,-.077) (.225,-.19) (.07,-.285) (-.12,-.243)};
      \draw[third] (.039,-.175) ellipse[x radius=.070,y radius=.056];
    \end{scope}
    \node[left,inner sep=1.5pt,text=branchblue] at (4.40,{\direction*.62}) {\(\Delta_1^{\primemark}\)};
    \begin{scope}[shift={(9.65,{\direction*1.22})}]
      \draw[image] (0,0) circle[radius=1.02];
      \node[\toplabel,inner sep=2pt,text=branchblue] at (0,{\direction*1.02}) {\(B_2^{\primemark}\)};
    \end{scope}
    \draw[forward] (5.30,{\direction*.78})
      -- node[\toplabel,inner sep=1pt] {\(T_1^{\primemark}\)} (8.60,{\direction*1.40});
    \draw[pullback,branchblue] (8.60,{\direction*1.06})
      -- node[\bottomlabel,inner sep=1pt] {\(\psi_1^{\primemark}\)} (5.30,{\direction*.48});
    \foreach \child/\offset in {a/.45,b/-.45} {
      \pgfmathsetmacro{\childy}{1.22*\direction+\offset}
      \draw[second] (10.05,\childy) circle[radius=.25];
      \draw[third] (10.09,\childy) circle[radius=.095];
      \node[left,inner sep=1pt,text=figbrown,font=\scriptsize]
        at (9.78,\childy) {\(\Delta_{2,\child}^{\primemark}\)};
      \begin{scope}[shift={(14.95,\childy)}]
        \filldraw[fill=figbrown!4,draw=figbrown,line width=.45pt] (0,0) circle[radius=.40];
        \draw[third] (0,0) circle[radius=.15];
        \node[right,inner sep=1.5pt,text=figbrown,font=\scriptsize]
          at (.43,0) {\(B_{3,\child}^{\primemark}\)};
      \end{scope}
      \draw[forward] (10.38,{\childy+.10})
        -- node[pos=.34,above,inner sep=.8pt,font=\scriptsize] {\(T_{2,\child}^{\primemark}\)}
        (14.48,{\childy+.10});
      \draw[pullback,figbrown] (14.48,{\childy-.10})
        -- node[pos=.34,below,inner sep=.8pt,font=\scriptsize] {\(\psi_{2,\child}^{\primemark}\)}
        (10.38,{\childy-.10});
    }
  }
\end{tikzpicture}
\caption{The first three generations of pullbacks in \(\Delta_0\).}
\label{fig:nested-pullbacks}
\end{figure}

The compact sets \(C_n\) are nested along each path. Since the children of
a disc have disjoint closures, different paths \(\Delta_0,\ldots,\Delta_n\)
of the same length give disjoint sets \(C_n\). Let \(K_n\) be the
union of these finitely many sets and put
\[
                    K=\bigcap_{n\ge0}K_n .
\]
A point \(z\in K\) lies in exactly one set \(C_n\) for each \(n\), and
these sets belong to a single infinite path. We call it the \emph{path} of
\(z\) and put \(w_n=\Psi_n^{-1}(z)\in\overline{\Delta_n}\). Then
\(T_n(w_n)=w_{n+1}\), and \eqref{lift} gives
\[
                 f^n(e^z)=e^{w_n}\in D\qquad(n\ge0).
\]

Let us first check how fast these points escape. The point \(w_n\)
lies in column \(j_n\), so \(|f^n(e^z)|\ge e^{j_n}\). By
\eqref{eq:transition} we have \(j_{n+1}\ge P(j_n)\), that is,
\(e^{j_{n+1}}\ge\MD(e^{j_n})\). As \(e^{j_0}\ge R\), induction gives
\begin{equation}\label{eq:escape}
       |f^n(e^z)|\ge \MD^n(R)\quad(n\ge0),\qquad \exp K\subset \AD.
\end{equation}

There are two lengths to keep track of. In the plane of \(w_n\) the disc
\(\Delta_n\) has radius \(\asymp1/\sigma_n\), while the
interval \(I_n\) has length \(\ell_n\). By the Koebe distortion theorem
(see~\cite{Duren}) both are multiplied by factors comparable to
\begin{equation}\label{eq:scales}
      \lambda_n=|\Psi_n'(w_n)|=\prod_{i=0}^{n-1}\frac1{|T_i'(w_i)|},
      \qquad |T_i'(w_i)|\asymp\sigma_i ,
\end{equation}
when we pull back to the initial disc. In the same way
\(|\Psi_n'|\le\prod_{i<n}C/\sigma_i\) on \(\overline{\Delta_n}\). Since
the slopes \(\sigma_n\) tend uniformly to infinity, the diameters of the
sets \(C_n\) tend uniformly to zero. Each infinite path therefore
determines just one point of \(K\).

We also need to know what a small ball about
\(z\) looks like in the plane of \(w_n\). By construction
\(w_n\in\overline{\Delta_n}\) has distance at most \(5\) from the centre
of \(B_n\). Hence \(B(w_n,5)\subset B_n\), and the Koebe quarter theorem
gives
\begin{equation}\label{eq:koebe}
   B(z,r)\subset\Psi_n\bigl(B(w_n,4r/\lambda_n)\bigr)\subset C_{n-1}
            \qquad(0<r\le\lambda_n,\ n\ge1).
\end{equation}

Exponentiation is bi-Lipschitz on the closed initial disc since
its diameter is less than one and \((e^z-1)/z\) extends without
zeros to \(|z|\le1\). It preserves both dimensions. It therefore suffices
to study \(K\).

\section{The dimension estimates}\label{sec:haus}

\subsection{The measure}\label{sec:packing}
For nested constructions of this kind one often estimates the
density of each generation in the preceding one, as in
McMullen~\cite[Proposition~2.2]{McMullen}. By
Proposition~\ref{locallemma}(a) the discs from an interval \(I\) have total
area comparable to \(\ell_I^2\). In a column divided into many short
intervals the sum of these squares can be small, while the sum of the
lengths is bounded below by \eqref{eq:supply}. We therefore distribute
the mass according to length.

Choose an infinite path at random as follows. Suppose that
\(\Delta_0,\ldots,\Delta_{n-1}\) have been chosen. We first
choose \(I_n\in\calI_{j_n}\) with probability
\(\ell_{I_n}/\sum_{J\in\calI_{j_n}}\ell_J\), and then choose \(\Delta_n\)
uniformly among the children of \(\Delta_{n-1}\) over \(I_n\). This gives a
probability measure on the compact space of infinite paths. Since
\(\diam C_n\to0\) uniformly, the point of \(K\) determined by a path
depends continuously on the path. Let \(\mu\) be the image measure on
\(K\). The sets \(C_n\) for different paths of length \(n\) are disjoint, so
\(\mu(C_n)\) is the probability that the random path begins with
\(\Delta_0,\ldots,\Delta_n\). By \eqref{eq:supply} and
Proposition~\ref{locallemma}(a), the conditional probability of choosing
a given child over \(I\) is at most
\begin{equation}\label{eq:prob}
      \frac{2\ell_I}{\#\calD_I}\lesssim\frac1{\sigma_I^2\ell_I}.
\end{equation}

The area of such a child is \(\asymp1/\sigma_I^2\). Thus the ratio of
mass to area increases by a factor of at most \(C/\ell_I\). By
\eqref{eq:window-small} even a small power of \(\sigma_I\) absorbs this
increase. As the slopes \(\sigma_n\) tend uniformly to infinity, we see
from \eqref{eq:scales} that, for every \(\eps>0\), a product of \(n\)
factors \(C\) or \(C/\ell_i\), \(1\le i<n\), is at most
\(C_\eps\lambda_n^{-\eps}\). Hence \eqref{eq:prob} and
\eqref{eq:transition} give, for all paths, all \(n\ge1\) and all
\(0<\eps<1\),
\begin{equation}\label{eq:mass}
  \mu(C_{n-1})\le C_\eps\lambda_n^{2-\eps},\qquad
  \lambda_n\le C_\eps\,j_n^{-1+\eps} .
\end{equation}
The constant \(C_\eps\) may depend on \(f\) and \(\Delta_0\), but not on
the path or on \(n\).

\subsection{The mass of a ball}\label{sec:balls}
Let \(z\in K\) and let \(r>0\) be small. Since \(\lambda_n\) decreases to zero, there is
a unique \(n\) with \(\lambda_{n+1}\le r<\lambda_n\). By
\eqref{eq:koebe} the ball \(B(z,r)\) is contained in \(C_{n-1}\), and its
preimage under \(\Psi_n\) in the ball about \(w_n\) of radius
\(\Lambda=4r/\lambda_n<4\). By \eqref{eq:scales} this radius is at least
comparable to the radius of \(\Delta_n\). The ball may meet children of
\(\Delta_{n-1}\) of very different sizes. We compare \(\Lambda\) with the
length \(\ell_n\) of the interval \(I_n\) (Fig.~\ref{fig:balls}).

\Needspace{9\baselineskip}
\begin{lemma}\label{ball}
Let \(z\in K\), \(n\ge1\) and \(\lambda_{n+1}\le r<\lambda_n\), and put
\(\Lambda=4r/\lambda_n\). Then
\begin{equation}\label{eq:ball}
   \mu(B(z,r))\lesssim\mu(C_{n-1})
           \min\Bigl\{\Lambda,\ \frac{\Lambda^2}{\ell_n}\Bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
Suppose that \(z'\in K\cap B(z,r)\). By \eqref{eq:koebe} we have
\(z'\in C_{n-1}\), so the paths of \(z\) and \(z'\) agree up to
\(\Delta_{n-1}\). The next disc on the path of \(z'\) is a child of
\(\Delta_{n-1}\) whose closure contains
\(\Psi_n^{-1}(z')\in B(w_n,\Lambda)\). It therefore suffices to bound the
conditional probability of all children whose closures meet
\(B(w_n,\Lambda)\). By \eqref{eq:scales} we have
\(\Lambda\ge4\lambda_{n+1}/\lambda_n\gtrsim1/\sigma_n\).

First let \(\Lambda<\ell_n/4\). By Proposition~\ref{locallemma}(a) the
point \(w_n\) has distance at least \(\ell_n/4\) from the boundary of
\(I_n+i\R\), so only children over \(I_n\) can meet
\(B(w_n,\Lambda)\). They are disjoint and have radius
\(\asymp1/\sigma_n\lesssim\Lambda\), so there are at most
\(C(\sigma_n\Lambda)^2\) of them. By \eqref{eq:prob} their conditional
probability is \(\lesssim\Lambda^2/\ell_n<\Lambda\).

Now let \(\Lambda\ge\ell_n/4\). Suppose that a child over
\(I\ne I_n\) meets \(B(w_n,\Lambda)\). Since \(\Re w_n\notin I\),
Proposition~\ref{locallemma}(a) gives \(\ell_I/4\le\Lambda\). Thus \(I\),
like \(I_n\), lies within distance \(5\Lambda\) of \(\Re w_n\). The
intervals in \(\calI_{j_n}\) are disjoint, so the total length of those that occur is at most
\(10\Lambda\). By the choice of the weights and \eqref{eq:supply}, the
conditional probability is at most \(20\Lambda\), and
\(\Lambda\le4\Lambda^2/\ell_n\).
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[diagram,child/.style={source,line width=.3pt}]
\node[heading] at (0,4.35) {(a) \(\Lambda<\ell_n/4\)};
\fill[centreteal!13] (0.000,0.35) rectangle (3.100,3.55);
\fill[centreteal!13] (3.180,0.35) rectangle (3.620,3.55);
\fill[centreteal!13] (3.700,0.35) rectangle (4.100,3.55);
\draw[child] (0.9023,1.4203) circle[radius=0.0638];
\draw[child] (0.9073,1.6351) circle[radius=0.0638];
\draw[child] (0.9171,1.8271) circle[radius=0.0638];
\draw[child] (0.8937,2.0692) circle[radius=0.0638];
\draw[child] (0.9031,2.2587) circle[radius=0.0638];
\draw[child] (0.9313,2.4803) circle[radius=0.0638];
\draw[child] (1.1377,1.4177) circle[radius=0.0638];
\draw[child] (1.1302,1.6178) circle[radius=0.0638];
\draw[child] (1.1300,1.8578) circle[radius=0.0638];
\draw[child] (1.1257,2.0655) circle[radius=0.0638];
\draw[child] (1.1314,2.2522) circle[radius=0.0638];
\draw[child] (1.1347,2.4849) circle[radius=0.0638];
\draw[child] (1.3298,1.4006) circle[radius=0.0638];
\draw[child] (1.3514,1.6301) circle[radius=0.0638];
\draw[child] (1.3458,1.8582) circle[radius=0.0638];
\draw[child] (1.3456,2.0724) circle[radius=0.0638];
\draw[child] (1.3334,2.2804) circle[radius=0.0638];
\draw[child] (1.3353,2.4981) circle[radius=0.0638];
\draw[child] (1.5645,1.4032) circle[radius=0.0638];
\draw[child] (1.5361,1.6203) circle[radius=0.0638];
\draw[child] (1.5678,1.8413) circle[radius=0.0638];
\draw[child] (1.5548,2.0487) circle[radius=0.0638];
\draw[child] (1.5503,2.2645) circle[radius=0.0638];
\draw[child] (1.5443,2.4847) circle[radius=0.0638];
\draw[child] (1.7658,1.4340) circle[radius=0.0638];
\draw[child] (1.7695,1.6476) circle[radius=0.0638];
\draw[child] (1.7762,1.8625) circle[radius=0.0638];
\draw[child] (1.7691,2.0434) circle[radius=0.0638];
\draw[child] (1.7764,2.2866) circle[radius=0.0638];
\draw[child] (1.7781,2.4841) circle[radius=0.0638];
\draw[child] (1.9833,1.4075) circle[radius=0.0638];
\draw[child] (1.9878,1.6340) circle[radius=0.0638];
\draw[child] (1.9669,1.8270) circle[radius=0.0638];
\draw[child] (1.9887,2.0750) circle[radius=0.0638];
\draw[child] (1.9594,2.2804) circle[radius=0.0638];
\draw[child] (1.9717,2.4681) circle[radius=0.0638];
\draw[child] (2.1798,1.4289) circle[radius=0.0638];
\draw[child] (2.2020,1.6137) circle[radius=0.0638];
\draw[child] (2.1921,1.8263) circle[radius=0.0638];
\draw[child] (2.1961,2.0498) circle[radius=0.0638];
\draw[child] (2.2023,2.2872) circle[radius=0.0638];
\draw[child] (2.1879,2.5005) circle[radius=0.0638];
\draw[child] (3.3190,2.0168) circle[radius=0.0158];
\draw[child] (3.3217,2.0691) circle[radius=0.0158];
\draw[child] (3.3179,2.1255) circle[radius=0.0158];
\draw[child] (3.3218,2.1759) circle[radius=0.0158];
\draw[child] (3.3693,2.0243) circle[radius=0.0158];
\draw[child] (3.3718,2.0780) circle[radius=0.0158];
\draw[child] (3.3774,2.1252) circle[radius=0.0158];
\draw[child] (3.3732,2.1794) circle[radius=0.0158];
\draw[child] (3.4278,2.0217) circle[radius=0.0158];
\draw[child] (3.4270,2.0747) circle[radius=0.0158];
\draw[child] (3.4306,2.1265) circle[radius=0.0158];
\draw[child] (3.4257,2.1813) circle[radius=0.0158];
\draw[child] (3.4767,2.0189) circle[radius=0.0158];
\draw[child] (3.4837,2.0738) circle[radius=0.0158];
\draw[child] (3.4797,2.1218) circle[radius=0.0158];
\draw[child] (3.4784,2.1800) circle[radius=0.0158];
\draw[child] (3.8239,1.6790) circle[radius=0.0144];
\draw[child] (3.8291,1.7222) circle[radius=0.0144];
\draw[child] (3.8291,1.7737) circle[radius=0.0144];
\draw[child] (3.8295,1.8207) circle[radius=0.0144];
\draw[child] (3.8778,1.6801) circle[radius=0.0144];
\draw[child] (3.8719,1.7222) circle[radius=0.0144];
\draw[child] (3.8775,1.7780) circle[radius=0.0144];
\draw[child] (3.8738,1.8216) circle[radius=0.0144];
\draw[child] (3.9248,1.6764) circle[radius=0.0144];
\draw[child] (3.9228,1.7244) circle[radius=0.0144];
\draw[child] (3.9229,1.7748) circle[radius=0.0144];
\draw[child] (3.9223,1.8209) circle[radius=0.0144];
\draw[child] (3.9744,1.6739) circle[radius=0.0144];
\draw[child] (3.9726,1.7280) circle[radius=0.0144];
\draw[child] (3.9704,1.7716) circle[radius=0.0144];
\draw[child] (3.9746,1.8197) circle[radius=0.0144];
\draw[excludedred,densely dashed,line width=.75pt] (1.346,1.858) circle[radius=0.62];
\draw[->,excludedred,line width=.5pt] (1.346,1.858)--++(-52:0.62);
\node[text=excludedred,inner sep=1pt,fill=centreteal!13] at (1.838,1.228) {\(\Lambda\)};
\fill (1.346,1.858) circle[radius=.035];
\draw[leader] (1.316,1.908)--(1.026,3.00) node[above,inner sep=1pt] {\(w_n\)};
\draw[<->,draw=figink!75,line width=.45pt] (0,.17)--node[below,inner sep=2pt]{\(I_n\)}(3.10,.17);
\node[heading] at (4.95,4.35) {(b) \(\Lambda\ge\ell_n/4\)};
\fill[centreteal!13] (5.000,0.35) rectangle (5.900,3.55);
\fill[centreteal!13] (5.950,0.35) rectangle (6.170,3.55);
\fill[centreteal!13] (6.220,0.35) rectangle (6.900,3.55);
\fill[centreteal!13] (6.950,0.35) rectangle (7.230,3.55);
\fill[centreteal!13] (7.280,0.35) rectangle (8.050,3.55);
\fill[centreteal!13] (8.100,0.35) rectangle (8.280,3.55);
\fill[centreteal!13] (8.330,0.35) rectangle (9.000,3.55);
\draw[child] (5.2723,1.5762) circle[radius=0.0259];
\draw[child] (5.2803,1.6574) circle[radius=0.0259];
\draw[child] (5.2744,1.7474) circle[radius=0.0259];
\draw[child] (5.2824,1.8354) circle[radius=0.0259];
\draw[child] (5.2827,1.9177) circle[radius=0.0259];
\draw[child] (5.3611,1.5795) circle[radius=0.0259];
\draw[child] (5.3696,1.6628) circle[radius=0.0259];
\draw[child] (5.3593,1.7441) circle[radius=0.0259];
\draw[child] (5.3641,1.8316) circle[radius=0.0259];
\draw[child] (5.3684,1.9281) circle[radius=0.0259];
\draw[child] (5.4451,1.5738) circle[radius=0.0259];
\draw[child] (5.4548,1.6658) circle[radius=0.0259];
\draw[child] (5.4548,1.7476) circle[radius=0.0259];
\draw[child] (5.4442,1.8332) circle[radius=0.0259];
\draw[child] (5.4546,1.9192) circle[radius=0.0259];
\draw[child] (5.5340,1.5759) circle[radius=0.0259];
\draw[child] (5.5352,1.6622) circle[radius=0.0259];
\draw[child] (5.5429,1.7447) circle[radius=0.0259];
\draw[child] (5.5287,1.8433) circle[radius=0.0259];
\draw[child] (5.5423,1.9304) circle[radius=0.0259];
\draw[child] (5.6218,1.5842) circle[radius=0.0259];
\draw[child] (5.6294,1.6593) circle[radius=0.0259];
\draw[child] (5.6266,1.7552) circle[radius=0.0259];
\draw[child] (5.6253,1.8367) circle[radius=0.0259];
\draw[child] (5.6195,1.9203) circle[radius=0.0259];
\draw[child] (6.0191,2.1083) circle[radius=0.0079];
\draw[child] (6.0208,2.1358) circle[radius=0.0079];
\draw[child] (6.0219,2.1610) circle[radius=0.0079];
\draw[child] (6.0223,2.1905) circle[radius=0.0079];
\draw[child] (6.0488,2.1123) circle[radius=0.0079];
\draw[child] (6.0487,2.1372) circle[radius=0.0079];
\draw[child] (6.0445,2.1644) circle[radius=0.0079];
\draw[child] (6.0452,2.1886) circle[radius=0.0079];
\draw[child] (6.0740,2.1105) circle[radius=0.0079];
\draw[child] (6.0728,2.1389) circle[radius=0.0079];
\draw[child] (6.0737,2.1624) circle[radius=0.0079];
\draw[child] (6.0720,2.1913) circle[radius=0.0079];
\draw[child] (6.0995,2.1117) circle[radius=0.0079];
\draw[child] (6.0989,2.1354) circle[radius=0.0079];
\draw[child] (6.0998,2.1647) circle[radius=0.0079];
\draw[child] (6.0980,2.1910) circle[radius=0.0079];
\draw[child] (6.4344,1.8030) circle[radius=0.0196];
\draw[child] (6.4332,1.8589) circle[radius=0.0196];
\draw[child] (6.4310,1.9343) circle[radius=0.0196];
\draw[child] (6.4242,1.9926) circle[radius=0.0196];
\draw[child] (6.4267,2.0609) circle[radius=0.0196];
\draw[child] (6.4938,1.7991) circle[radius=0.0196];
\draw[child] (6.4980,1.8589) circle[radius=0.0196];
\draw[child] (6.4895,1.9256) circle[radius=0.0196];
\draw[child] (6.4903,1.9902) circle[radius=0.0196];
\draw[child] (6.5003,2.0647) circle[radius=0.0196];
\draw[child] (6.5551,1.7995) circle[radius=0.0196];
\draw[child] (6.5578,1.8625) circle[radius=0.0196];
\draw[child] (6.5583,1.9317) circle[radius=0.0196];
\draw[child] (6.5610,1.9936) circle[radius=0.0196];
\draw[child] (6.5564,2.0585) circle[radius=0.0196];
\draw[child] (6.6209,1.8001) circle[radius=0.0196];
\draw[child] (6.6278,1.8633) circle[radius=0.0196];
\draw[child] (6.6203,1.9262) circle[radius=0.0196];
\draw[child] (6.6238,1.9965) circle[radius=0.0196];
\draw[child] (6.6286,2.0592) circle[radius=0.0196];
\draw[child] (6.6941,1.8009) circle[radius=0.0196];
\draw[child] (6.6898,1.8632) circle[radius=0.0196];
\draw[child] (6.6905,1.9324) circle[radius=0.0196];
\draw[child] (6.6896,1.9976) circle[radius=0.0196];
\draw[child] (6.6901,2.0576) circle[radius=0.0196];
\draw[child] (7.0398,2.1508) circle[radius=0.0101];
\draw[child] (7.0370,2.1827) circle[radius=0.0101];
\draw[child] (7.0392,2.2191) circle[radius=0.0101];
\draw[child] (7.0422,2.2496) circle[radius=0.0101];
\draw[child] (7.0756,2.1514) circle[radius=0.0101];
\draw[child] (7.0718,2.1830) circle[radius=0.0101];
\draw[child] (7.0709,2.2187) circle[radius=0.0101];
\draw[child] (7.0742,2.2527) circle[radius=0.0101];
\draw[child] (7.1086,2.1506) circle[radius=0.0101];
\draw[child] (7.1082,2.1836) circle[radius=0.0101];
\draw[child] (7.1044,2.2173) circle[radius=0.0101];
\draw[child] (7.1038,2.2482) circle[radius=0.0101];
\draw[child] (7.1421,2.1468) circle[radius=0.0101];
\draw[child] (7.1379,2.1808) circle[radius=0.0101];
\draw[child] (7.1427,2.2149) circle[radius=0.0101];
\draw[child] (7.1375,2.2525) circle[radius=0.0101];
\draw[child] (7.5121,1.5767) circle[radius=0.0222];
\draw[child] (7.5195,1.6506) circle[radius=0.0222];
\draw[child] (7.5232,1.7211) circle[radius=0.0222];
\draw[child] (7.5211,1.7877) circle[radius=0.0222];
\draw[child] (7.5207,1.8680) circle[radius=0.0222];
\draw[child] (7.5939,1.5669) circle[radius=0.0222];
\draw[child] (7.5944,1.6519) circle[radius=0.0222];
\draw[child] (7.5852,1.7177) circle[radius=0.0222];
\draw[child] (7.5919,1.7983) circle[radius=0.0222];
\draw[child] (7.5876,1.8636) circle[radius=0.0222];
\draw[child] (7.6617,1.5737) circle[radius=0.0222];
\draw[child] (7.6684,1.6447) circle[radius=0.0222];
\draw[child] (7.6632,1.7186) circle[radius=0.0222];
\draw[child] (7.6630,1.7928) circle[radius=0.0222];
\draw[child] (7.6595,1.8678) circle[radius=0.0222];
\draw[child] (7.7452,1.5710) circle[radius=0.0222];
\draw[child] (7.7422,1.6416) circle[radius=0.0222];
\draw[child] (7.7415,1.7234) circle[radius=0.0222];
\draw[child] (7.7412,1.7941) circle[radius=0.0222];
\draw[child] (7.7387,1.8697) circle[radius=0.0222];
\draw[child] (7.8181,1.5675) circle[radius=0.0222];
\draw[child] (7.8075,1.6494) circle[radius=0.0222];
\draw[child] (7.8184,1.7202) circle[radius=0.0222];
\draw[child] (7.8121,1.7968) circle[radius=0.0222];
\draw[child] (7.8087,1.8647) circle[radius=0.0222];
\draw[child] (8.1564,2.0179) circle[radius=0.0065];
\draw[child] (8.1569,2.0382) circle[radius=0.0065];
\draw[child] (8.1583,2.0626) circle[radius=0.0065];
\draw[child] (8.1568,2.0832) circle[radius=0.0065];
\draw[child] (8.1789,2.0190) circle[radius=0.0065];
\draw[child] (8.1795,2.0383) circle[radius=0.0065];
\draw[child] (8.1781,2.0589) circle[radius=0.0065];
\draw[child] (8.1791,2.0819) circle[radius=0.0065];
\draw[child] (8.1995,2.0171) circle[radius=0.0065];
\draw[child] (8.2001,2.0403) circle[radius=0.0065];
\draw[child] (8.1994,2.0627) circle[radius=0.0065];
\draw[child] (8.2007,2.0828) circle[radius=0.0065];
\draw[child] (8.2223,2.0189) circle[radius=0.0065];
\draw[child] (8.2237,2.0394) circle[radius=0.0065];
\draw[child] (8.2223,2.0617) circle[radius=0.0065];
\draw[child] (8.2238,2.0820) circle[radius=0.0065];
\draw[child] (8.5391,1.7767) circle[radius=0.0193];
\draw[child] (8.5360,1.8325) circle[radius=0.0193];
\draw[child] (8.5333,1.9025) circle[radius=0.0193];
\draw[child] (8.5384,1.9696) circle[radius=0.0193];
\draw[child] (8.5405,2.0257) circle[radius=0.0193];
\draw[child] (8.5971,1.7686) circle[radius=0.0193];
\draw[child] (8.5971,1.8381) circle[radius=0.0193];
\draw[child] (8.6048,1.9046) circle[radius=0.0193];
\draw[child] (8.5978,1.9685) circle[radius=0.0193];
\draw[child] (8.5985,2.0278) circle[radius=0.0193];
\draw[child] (8.6677,1.7666) circle[radius=0.0193];
\draw[child] (8.6603,1.8395) circle[radius=0.0193];
\draw[child] (8.6626,1.8983) circle[radius=0.0193];
\draw[child] (8.6659,1.9664) circle[radius=0.0193];
\draw[child] (8.6593,2.0267) circle[radius=0.0193];
\draw[child] (8.7286,1.7712) circle[radius=0.0193];
\draw[child] (8.7260,1.8367) circle[radius=0.0193];
\draw[child] (8.7346,1.8987) circle[radius=0.0193];
\draw[child] (8.7298,1.9599) circle[radius=0.0193];
\draw[child] (8.7267,2.0306) circle[radius=0.0193];
\draw[child] (8.7892,1.7758) circle[radius=0.0193];
\draw[child] (8.7984,1.8310) circle[radius=0.0193];
\draw[child] (8.7987,1.8985) circle[radius=0.0193];
\draw[child] (8.7968,1.9673) circle[radius=0.0193];
\draw[child] (8.7913,2.0307) circle[radius=0.0193];
\draw[excludedred,densely dashed,line width=.75pt] (6.558,1.932) circle[radius=0.52];
\draw[leader] (6.538,1.982)--(6.438,2.92) node[above,inner sep=1pt] {\(w_n\)};
\fill (6.558,1.932) circle[radius=.035];
\draw[<->,draw=figink!75,line width=.45pt] (6.22,.17)--node[below,inner sep=2pt]{\(I_n\)}(6.90,.17);
\draw[<->,excludedred,line width=.45pt] (6.038,.95)--(7.078,.95);
\draw[guide,densely dotted,draw=excludedred!70] (6.038,1.932)--(6.038,.95) (7.078,1.932)--(7.078,.95);
\node[text=excludedred,inner sep=1pt,fill=centreteal!13] at (6.558,.68) {\(2\Lambda\)};
\begin{scope}[shift={(10.15,.35)}]
\node[heading] at (-.55,4.00) {(c) The exponents};
\draw[leader,->] (0,0)--(3.95,0) node[right,inner sep=2pt,text=figink] {\(\xi\)};
\draw[leader,->] (0,0)--(0,3.35);
\draw[figbrown,densely dashed,line width=.55pt] (0,0)--(3.590,2.933);
\draw[guide,densely dotted] (0.000,1.400)--(1.320,1.400)--(1.320,0.000);
\draw[guide,densely dotted] (0.000,1.995)--(2.442,1.995)--(2.442,0.000);
\draw[branchblue,line width=1.3pt] (1.320,1.400)--(2.442,1.995);
\draw[centreteal,line width=1.3pt] (2.442,1.995)--(3.458,3.073);
\fill (1.320,1.400) circle[radius=.05] (2.442,1.995) circle[radius=.05];
\node[below left,inner sep=2pt] at (0,0) {\(0\)};
\node[left,inner sep=3pt] at (0.000,1.400) {\(2\)};
\node[left,inner sep=3pt] at (0.000,1.995) {\(1+q\)};
\node[below,inner sep=3pt] at (1.320,0.000) {\(1\)};
\node[below,inner sep=3pt] at (2.442,0.000) {\(q\)};
\end{scope}
\end{tikzpicture}
\caption{The two cases of Lemma~\ref{ball}, and the exponent of \(\lambda_n\) in \eqref{eq:ball} for \(P(t)=e^{t^q}\) and \(r=\lambda_n^\xi\).}
\label{fig:balls}
\end{figure}

The first bound comes from the length of the intervals which the ball can
meet, and the second from the area of the discs over \(I_n\). They agree
if \(\Lambda=\ell_n\), that is, if \(r\) is comparable to the length of
the pullback of \(I_n\). To see how the exponent \(1+1/q\) arises, consider the model
\(P(t)=e^{t^q}\). In column \(j\) the intervals between successive
doublings of the slope have length \(\asymp j^{1-q}\).
For paths in these intervals, \(j_n=\lambda_n^{-1+o(1)}\) and
\(\ell_n=\lambda_n^{q-1+o(1)}\). For \(r=\lambda_n^\xi\) the bound in
\eqref{eq:ball} is then, up to factors \(\lambda_n^{o(1)}\), equal to
\(\lambda_n^{1+\xi}\) if \(1\le\xi\le q\), and to \(\lambda_n^{2\xi-q+1}\) if
\(\xi\ge q\). The ratio of the exponent to \(\xi\) is smallest for \(\xi=q\),
where it equals \(1+1/q\) (Fig.~\ref{fig:balls}c). For the packing dimension
we can choose the radii, and we do not need a lower bound for \(\ell_n\).

\subsection{Packing dimension}\label{sec:pdim}
\begin{proof}[Proof of the packing assertion of Theorem~\ref{dimension}]
Let \(0<\eps<1\) and \(z\in K\). For \(n\ge1\) we have
\(B(z,\lambda_n)\subset C_{n-1}\) by \eqref{eq:koebe}. Thus
\(\mu(B(z,\lambda_n))\le C_\eps\lambda_n^{2-\eps}\) by \eqref{eq:mass}.
As \(\lambda_n\to0\), the upper local dimension
\(\limsup_{r\to0}\log\mu(B(z,r))/\log r\) is at least \(2-\eps\) at
every point \(z\in K\). Since \(\mu(K)=1\), this implies
\(\pdim K\ge2-\eps\) \cite[Proposition~2.3(c)]{FalconerT}. Hence
\(\pdim K=2\). Now apply \eqref{eq:escape} to
\(K_R=\exp K\).
\end{proof}

\Needspace{13\baselineskip}
\subsection{Hausdorff dimension}\label{sec:hdim}
If \eqref{growth} holds, then by \eqref{eq:howmany} the intervals in
the columns \(N\le j<2N\) have average length at least \(N^{1-q-o(1)}\).
Some columns, however, may contain only much shorter intervals, and we must
rule out the possibility that our paths visit just those columns.

Let \(\omega_n(k)=\mu\{j_n=k\}\) be the probability that a path is in
column \(k\) at depth \(n\). We first show, without using the growth
assumption, that for every \(0<\eta<1\)
\begin{equation}\label{eq:visit}
 \omega_n(k)\le C_\eta 2^{-n} k^{-1+\eta}
                          \qquad(n\ge1,\ k\ge1).
\end{equation}
The factor \(2^{-n}\) will allow us to sum over all depths, even when
the map changes at each step (Section~\ref{sec:switch}).

Work backwards from a column \(k\) reached at depth \(n+1\), where
\(n\ge1\). By \eqref{eq:transition}, \(P^{-1}(k)\) lies in the
preceding interval \(I\). This determines \(I\) and hence also
the column \(j\) at depth \(n\).
Condition on the choices up to \(\Delta_{n-1}\), and suppose that its
children lie in column \(j\). The probability of choosing \(I\) is at
most \(2\ell_I\) by \eqref{eq:supply}. Of the
\(\asymp(\sigma_I\ell_I)^2\) discs over \(I\), at most \(C\sigma_I\ell_I\)
lead to column \(k\). Indeed, these are the discs with
\(k-1\le y_\Delta<k\), and \eqref{count} bounds their number.
Averaging over all ways of entering \(j\) gives
\[
      \omega_{n+1}(k)\le C \omega_n(j)\,\ell_I\,
          \frac{\sigma_I\ell_I}{(\sigma_I\ell_I)^2}
                    = C\,\frac{\omega_n(j)}{\sigma_I}
                    \le C'\,\frac jk\,\omega_n(j) .
\]
The length of \(I\) has cancelled, and the last step uses the bound
\(k\le Cj\sigma_I\) in \eqref{eq:transition}. Thus
\(k\,\omega_{n+1}(k)\le C'j\,\omega_n(j)\). The column \(j_1\) is the same
for all paths, so induction gives \(k\,\omega_n(k)\le C^n\) after
increasing \(C\). By \eqref{eq:transition} the ratios \(j_{n+1}/j_n\) tend
uniformly to infinity. Hence \((2C)^n\le C_\eta k^\eta\) for every column
\(k\) reached at depth \(n\), and \eqref{eq:visit} follows.

\begin{proof}[Proof of the Hausdorff assertion of Theorem~\ref{dimension}]
Suppose that \eqref{growth} holds and let \(1<s<1+1/q\). For \(z\in K\) and
\(\lambda_{n+1}\le r<\lambda_n\), \(n\ge1\), Lemma~\ref{ball} gives
\begin{equation}\label{eq:Yn}
  \frac{\mu(B(z,r))}{r^s}\lesssim
     \frac{\mu(C_{n-1})}{\lambda_n^s}
        \min\Bigl\{\Lambda^{1-s},\frac{\Lambda^{2-s}}{\ell_n}\Bigr\}
     \le Y_n(z):=\frac{\mu(C_{n-1})}{\lambda_n^{s}}\,\ell_n^{1-s} .
\end{equation}
We show that \(\sum_nY_n\) is integrable. Let \(0<\eps<2-s\). By
\eqref{eq:mass} we have
\(\mu(C_{n-1})\lambda_n^{-s}\le C_\eps\lambda_n^{2-s-\eps}
\le C'_\eps j_n^{s-2+2\eps}\). In column \(j\) the interval \(I\) is chosen
with probability at most \(2\ell_I\). Hence
\[
   \int Y_n\dd\mu\le 2C'_\eps\sum_j\omega_n(j)\,j^{s-2+2\eps}
             \sum_{I\in\calI_j}\ell_I^{2-s} .
\]
By H\"older's inequality and \eqref{eq:howmany},
\[
  \sum_{N\le j<2N}\ \sum_{I\in\calI_j}\ell_I^{2-s}
     \le\Bigl(\sum_{N\le j<2N}\ \sum_{I\in\calI_j}\ell_I\Bigr)^{2-s}
        \Bigl(\sum_{N\le j<2N}\#\calI_j\Bigr)^{s-1}
     \le N^{2-s+q(s-1)+o(1)} .
\]
Together with \eqref{eq:visit} we see that the columns \(N\le j<2N\)
contribute at most
\[
   C_{\eps,\eta}\,2^{-n}\,N^{-1+\eta+(s-2+2\eps)+(2-s)+q(s-1)+o(1)}
     =C_{\eps,\eta}\,2^{-n}\,N^{q(s-1)-1+\eta+2\eps+o(1)}
\]
to \(\int Y_n\dd\mu\). Since \(q(s-1)<1\), we can choose \(\eta\) and
\(\eps\) so small that the exponent is negative and bounded away from zero
for large \(N\). Summing over \(N=2^i\) and over \(n\) we get
\(\sum_n\int Y_n\dd\mu<\infty\).

Thus \(\sup_nY_n(z)<\infty\) for almost every \(z\in K\). By \eqref{eq:Yn}
there are a set \(K'\subset K\) of positive measure and constants \(H\) and
\(r_0\) such that \(\mu(B(z,r))\le Hr^s\) for \(z\in K'\) and
\(0<r<r_0\). The mass distribution principle \cite[\S4.1]{Falconer} gives
\(\hdim K\ge s\). The set \(K\) does not depend on \(s\). Letting
\(s\uparrow1+1/q\) and using \eqref{eq:escape}, we conclude that
\(\hdim K_R=\hdim K\ge1+1/q\).
\end{proof}

\Needspace{9\baselineskip}
Lemma~\ref{ball} also gives information about
the size of \(K_R\) when there is no growth bound.

\begin{proposition}\label{length}
The compact set \(K_R\) constructed in the proof of Theorem~\ref{dimension}
has non-\(\sigma\)-finite one-dimensional Hausdorff measure.
\end{proposition}

\begin{proof}
For \(\lambda_{n+1}\le r<\lambda_n\), the first bound in \eqref{eq:ball}
and \eqref{eq:mass} give
\[
  \frac{\mu(B(z,r))}r\lesssim\frac{\mu(C_{n-1})}{\lambda_n}
      \le C_\eps\lambda_n^{1-\eps} .
\]
Hence \(\mu(B(z,r))=o(r)\) uniformly for \(z\in K\). In particular,
\(\mu\) has no atoms.

If \(E\subset K\) has finite \(\mathcal H^1\)-measure, cover it by sets
\(U_i\) meeting \(E\), of arbitrarily small diameter and with bounded sum of diameters. A set
\(U_i\) of positive diameter lies in a ball of radius \(2\diam U_i\)
centred at a point of \(E\), so \(\mu^*(E)\le o(1)\sum_i\diam U_i\), and
thus \(\mu^*(E)=0\). Since \(\mu(K)=1\), no countable family of
such sets covers \(K\). Exponentiation on the initial disc preserves
this conclusion.
\end{proof}

In general Proposition~\ref{length} does not extend to smaller gauges. For every gauge
\(h\) with \(h(t)=o(t)\) as \(t\downarrow0\), Bergweiler and Peter
\cite[Theorem~2, with \(p_n=n\)]{BP} give a function \(f\in\mathcal B\)
for which the set of all \(z\) with \(|f^n(z)|>n\) for infinitely many
\(n\) has zero Hausdorff measure with respect to \(h\). By \eqref{rapid}
this set contains \(\AD\) for every direct tract \(D\) of \(f\) and all
large \(R\).

\Needspace{11\baselineskip}
\section{Applications}\label{sec:further}

\subsection{The Julia set}\label{location}

\begin{proposition}\label{julia}
Suppose that \(f\) extends to a transcendental meromorphic
function on the plane. The set \(K_R\) constructed in the proof
of Theorem~\ref{dimension} lies in \(J(f)\) if every sufficiently large
circle \(|z|=r\) meets \(\partial D\cup J(f)\).
\end{proposition}

The condition holds, in particular, if either \(\partial D\) or
\(J(f)\) has an unbounded component.
Thus \(\hdim(\AD\cap J(f))\ge1+1/q\) if \(\partial D\) has an unbounded
component and \eqref{growth} holds. This partially answers a question of
Waterman~\cite[Introduction]{WVWaterman}, who asked whether an unbounded
component of \(\partial D\) alone forces \(\hdim J(f)>1\).

\begin{proof}
Suppose that \(x=\exp z\), \(z\in K\), belongs to the Fatou
set. The sets \(\exp C_n\) for the path of \(z\) shrink to \(x\).
By local spherical equicontinuity and \eqref{eq:escape}, for
all large \(n\) they lie in the Fatou set and
\(|f^{n+2}|>B\) throughout \(\exp C_n\). Thus
\(f^{n+1}(\exp C_n)\) misses both \(J(f)\) and \(\partial D\).
On the other hand, by the construction and \eqref{lift},
\[
   f^{n+1}(\exp C_n)=\exp T_n(\overline{\Delta_n})
          \supset\exp B(T_n(c_n),10) .
\]
The last set contains the circle \(|z|=e^y\) with
\(y=\Re T_n(c_n)\), and \(y\to\infty\) by \eqref{eq:transition}.
This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{globaljulia}]
Fix \(a\in J(f)\). Every circle \(|z|=r\) with \(r>|a|\)
meets \(J(f)\). Otherwise the circle would lie in a single
Fatou component which, being simply connected, would contain
\(a\). Thus Proposition~\ref{julia} applies to \(D=\{|f|>B\}\)
as in the proof of Theorem~\ref{global}. For \(R'\ge R\)
sufficiently large we obtain \(K_{R'}\subset A_R(f)\cap J(f)\).
Theorem~\ref{dimension} gives both assertions.
\end{proof}

\Needspace{10\baselineskip}
Bergweiler, Rippon and Stallard~\cite[\S4, Remark~2]{BRS} separated
the two rates of escape using \(e^{-z}+\exp(e^z)\). We modify the
first term to obtain a tract with unbounded critical values.

\begin{proposition}\label{outside}
The entire function
\[
                 f(z)=e^{z^2}\sin z+\exp(e^z)
\]
has a direct tract \(D\) with \(\log\log\MD(r)=O(\log r)\) and another
direct tract \(D'\) in which \(f\) has infinite order.
The critical values of \(f|_D\) are unbounded. For all large~\(R\),
\[
       \AD\cap A(f)=\emptyset,\qquad
                         \hdim(\AD\cap J(f))=2 .
\]
\end{proposition}

\begin{proof}
In the closed left half-plane \(|\exp(e^z)|\le e\). Thus
\(|f(iy)|\le e^{-y^2}\sinh |y|+e<10\) for real \(y\), while
\(|f(x+i)|\ge e^{x^2-1}\sinh 1-e\to\infty\) as \(x\to-\infty\).
Let \(D\) be the component of \(\{|f|>10\}\) containing \(x+i\) for
all sufficiently negative \(x\). It lies in the left half-plane,
and \(\partial D\) meets every sufficiently large circle, since
such a circle meets both this half-line and the imaginary axis.

For large \(k\) let \(c_k\) be a point of \([-(k+1)\pi,-k\pi]\) at
which \(|f|\) is maximal. Then \(|f(c_k)|\to\infty\). The endpoint
values have modulus at most \(e\), and \(f\) is real on the real
axis, so \(c_k\) is an interior point with \(f'(c_k)=0\). For
\(0\le y\le1\) we have
\[
 |f(c_k+iy)|\ge e^{-1}(|f(c_k)|-e)-e,
\]
since \(|\sin(c_k+iy)|\ge|\sin c_k|\). Hence the segment from
\(c_k\) to \(c_k+i\) lies in \(D\) for large \(k\), proving the
claim about critical values.

In the left half-plane \(|f(z)|\le e^{|z|^2+|z|}+e\), so
\(\log\log\MD(r)=O(\log r)\). On the positive real axis,
\(f(r)\ge\exp(e^r)-e^{r^2}\). Hence a tail of this axis lies in a
component \(D'\) of \(\{|f|>10\}\), separated from \(D\) by the imaginary
axis. Thus \(M_{D'}(r)\ge f(r)\) for all large \(r\), so \(f\) has
infinite order in \(D'\). Let \(\exp^n\) denote the \(n\)-th iterate of
\(\exp\). These bounds give, for large \(r\) and for \(\Re z\le0\),
\[
       M(r,f)-1\ge\exp^2(r-1),\qquad
       16(1+|f(z)|)^2\le\exp\bigl(16(1+|z|)^2\bigr).
\]
Suppose an orbit in \(A(f)\) stays in the left half-plane.
After shifting its starting point to an iterate \(x\),
we have \(|f^n(x)|\ge M^n(S,f)\) for all \(n\ge0\), where
\(S>1\) is as large as we like. Put
\(a_n=M^n(S,f)-1\) and \(b_n=16(1+|f^n(x)|)^2\).
Then \(a_n\le b_n\), \(a_{n+1}\ge\exp^2(a_n)\) and
\(b_{n+1}\le\exp(b_n)\). Consequently
\(\exp^{2n}(a_0)\le a_n\le b_n\le\exp^n(b_0)\), whence
\(\exp^n(a_0)\le b_0\) for all \(n\), a contradiction.
The dimension assertion follows from Theorem~\ref{dimension}
and Proposition~\ref{julia}.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Non-autonomous iteration}\label{sec:switch}

Let \((g_n,D_n)\), \(n\ge0\), satisfy the assumptions on \((f,D)\) in
Section~\ref{sec:intro}. Recall that \(M_n\) is the maximum modulus of
\(g_n\) in \(D_n\) and that
\[
       \mathcal A_R=\{z:z_n\in D_n,\ |z_n|\ge R_n
                                  \text{ for every }n\ge0\},
\]
where \(z_0=z\), \(R_0=R\), \(z_{n+1}=g_n(z_n)\) and \(R_{n+1}=M_n(R_n)\).
Huang and Yao~\cite[Section~4]{HY} considered this set for bounded affine
perturbations of a transcendental entire function. For non-autonomous
exponential iteration, see Bara\'nski and Karpi\'nska~\cite{BarKar}.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:switch}
Suppose that the \(M_n\) are defined on a common interval
\([r_0,\infty)\) with \(\sup_nM_n(r_0)<\infty\), and that
\(\log M_n(r)/\log r\to\infty\) as \(r\to\infty\), uniformly in \(n\).
For all sufficiently large \(R\) there is a compact set
\(E\subset\mathcal A_R\) with \(\pdim E=2\) and \(\hdim E\ge1\). If, for some \(q\ge1\),
\[
      \log\log M_n(r)\le(\log r)^{q+o(1)}\qquad(n,r\to\infty),
\]
then \(\hdim E\ge1+1/q\).
\end{theorem}

For a finite family of pairs, the lower bounds follow from \eqref{rapid},
and the upper bound holds if each member satisfies \eqref{growth} with
the same \(q\). 

In particular, let \(U_1,\ldots,U_m\) be direct tracts of a single
function \(f\). For any sequence \((i_n)_{n\ge0}\) in \(\{1,\ldots,m\}\),
take \(g_n=f\) and \(D_n=U_{i_n}\). Thus we may prescribe the tract visited
at every step. In this case Bergweiler, Rippon and
Stallard~\cite[Remark at the end of \S3]{BRS} obtained an unbounded
component of the set of escaping points with the given itinerary.

If the \(g_n\) are entire, we can take \(D_n=\{|g_n|>B_n\}\) with
\(0<B_n<\min\{1,M(r_0,g_n)\}\). Then \(M_n(r)=M(r,g_n)\) for
\(r\ge r_0\). The lower growth bound gives \(R_{n+1}\ge R_n^2\) for
large \(R\), so the modulus inequalities in \(\mathcal A_R\) already
imply \(z_n\in D_n\).

\begin{proof}
Put \(P_n(t)=\log M_n(e^t)\) and \(t_0=\log r_0\). Convexity gives
\[
    P'_{n,+}(t)\ge\frac{P_n(t)-P_n(t_0)}{t-t_0}.
\]
Thus the slopes tend uniformly to infinity and
\(P_n(t)\le CtP'_{n,+}(t)\) for all large \(t\), uniformly in \(n\).
The proof of Lemma~\ref{lem:windows} now gives intervals
\(\calI_{n,j}\) with uniform bounds in \eqref{eq:window-small} and
\eqref{eq:supply}. Proposition~\ref{locallemma} has absolute constants.

Repeat the construction of Section~\ref{sec:construction}, using
\(g_n\) and \(D_n\) at depth \(n\) and the intervals in \(\calI_{n,j}\).
In place of \eqref{eq:transition} we have
\(P_n(j_n)\le j_{n+1}\le Cj_n\sigma_n\) and
\(j_{n+1}\in P_n(I_n)\). In particular, \(j_n\to\infty\) uniformly
along paths, and as in \eqref{eq:escape} we get
\(z_n\in D_n\) and \(|z_n|\ge R_n\), so \(E=\exp K\subset\mathcal A_R\).

The estimates of Section~\ref{sec:haus} use only the uniform bounds
and the branches along a path. In \eqref{eq:visit}, \(n+1\) and the
arrival column \(k\) determine the preceding interval via \(P_n^{-1}(k)\),
so the same proof applies. We obtain \(\pdim E=2\). As in
Proposition~\ref{length}, \(E\) also has non-\(\sigma\)-finite
one-dimensional Hausdorff measure.

For the Hausdorff assertion fix \(1<s<1+1/q\) and \(\delta>0\)
with \((q+\delta)(s-1)<1\). The upper growth bound gives
\(\sum_{N\le j<2N}\#\calI_{n,j}\lesssim N^{q+\delta}\) uniformly for
all large \(n,N\). As \(j_n\to\infty\) uniformly, the argument
following \eqref{eq:Yn}, with \(q+\delta\) in place of \(q\), gives
\(\int Y_n\dd\mu\lesssim2^{-n}\) for all large \(n\).
The earlier \(Y_n\) are bounded, since each generation is finite
and its inverse branches have derivatives bounded away from zero
on the relevant closed discs. Hence \(\sum_n\int Y_n\dd\mu<\infty\),
and the Hausdorff assertion follows as before.
\end{proof}

\Needspace{10\baselineskip}
\begin{corollary}\label{cor:period}
Let \(F=f_m\circ\cdots\circ f_1\), where \(m\ge1\) and the \(f_i\)
are transcendental entire functions. Suppose that, for some
\(q\ge1\),
\[
   \log\log M(r,f_i)\le(\log r)^{q+o(1)}
               \qquad (1\le i\le m,\ r\to\infty).
\]
For every \(R>0\) such that \(M(r,F)>r\) for \(r\ge R\),
\[
        \hdim I(F)\ge\hdim A(F)=\hdim A_R(F)\ge 1+1/q .
\]
In particular, all three dimensions are two if the factors have
finite order.
\end{corollary}

\begin{proof}
Write \(M_{f_i}(r)=M(r,f_i)\) and use \(f_1,\ldots,f_m\) periodically,
starting with \(f_1\) and with \(R_0=S\ge R\) sufficiently large.
By the maximum modulus principle,
\(M(\cdot,F)\le M_{f_m}\circ\cdots\circ M_{f_1}\).
Hence \(M^k(R,F)\le R_{mk}\) for all \(k\ge0\).
Since \(z_{mk}=F^k(z)\), this gives \(\mathcal A_S\subset A_R(F)\).
Now apply Theorem~\ref{thm:switch} and use
\(\hdim A_R(F)=\hdim A(F)\) from Theorem~\ref{global}.
\end{proof}

For example, take \(g_n(z)=e^z+c_nz\), where \(|c_n|\le1\).
Since \(e^r-r\le M(r,g_n)\le e^r+r\), Theorem~\ref{thm:switch}
gives \(\hdim\mathcal A_R=2\) for any such sequence. Alternating
\(c_n=0,1\) gives \(F(z)=e^{e^z}+e^z\), so \(\hdim A(F)=2\).
This function has infinite order and lies outside \(\mathcal B\),
since the points with \(e^z=(2k+1)\pi i\) have critical values
\((2k+1)\pi i-1\), \(k\in\Z\).

The bound of Theorem~\ref{thm:switch} depends only on the upper limit of
the growth exponents, and it is sharp for every sequence of exponents.

\Needspace{9\baselineskip}
\begin{theorem}\label{prop:sharp}
Let \(g_n\) be transcendental entire functions and let \((q_n)\) be a
bounded sequence in \([1,\infty)\). Suppose that, uniformly in \(n\),
\[
   \frac{\log M(r,g_n)}{\log r}\to\infty
   \quad\text{and}\quad
   \log\log M(r,g_n)\le(\log r)^{q_n+o(1)}
   \qquad(r\to\infty).
\]
Then, for all sufficiently large \(R\) and \(q_*=\limsup_{n\to\infty}q_n\),
\[
   \hdim\{z:|g_n\circ\cdots\circ g_0(z)|\to\infty\}
         \ge\hdim\mathcal A_R\ge1+1/q_* .
\]
There are functions \(f_q\in\mathcal B\), \(q\ge1\), such that for every
such sequence \((q_n)\) the functions \(g_n=f_{q_n}\) satisfy these conditions
and both inequalities are equalities. If \((q_n)\) is unbounded and
\(g_n=f_{q_n}\), then both dimensions are one.
\end{theorem}

\begin{proof}
As \((q_n)\) is bounded, the second condition bounds \(M(r_0,g_n)\)
uniformly for some \(r_0\), and gives
\(\log\log M(r,g_n)\le(\log r)^{q_*+o(1)}\) as \(n,r\to\infty\). Hence the
lower bound follows from Theorem~\ref{thm:switch}.

We now construct the functions \(f_q\).
All constants below are independent of \(q\). For \(\zeta\) in
\(U_0=\{\Re\zeta>0,\ |\Im\zeta|<\pi\}\) put
\(\Phi_q(\zeta)=\exp(\zeta^{1/q})\). If \(\theta=\arg\zeta\), then
\(|\Im\zeta^{1/q}|=|\zeta|^{1/q}\sin(|\theta|/q)\) is at most
\(\max\{1,|\Im\zeta|\}<\pi\). Hence \(\Phi_q\) is univalent in \(U_0\).
Define \(F_q\) on \(\Phi_q(U_0)\) by \(F_q(\Phi_q(\zeta))=\exp(e^\zeta)\), that is,
\(F_q(z)=\exp(\exp((\log z)^q))\).

Let \(\gamma_1\) and \(\gamma_2\) be the boundaries of
\[
  G_1=\{\Re\zeta>\tfrac32,\ |\Im\zeta|<\tfrac58\pi\}
  \quad\text{and}\quad
  G_2=\{\Re\zeta>\tfrac12,\ |\Im\zeta|<\tfrac78\pi\},
\]
oriented with \(G_i\) on the right. For \(z\notin\Phi_q(\gamma_i)\) put
\[
  J_i(z)=\frac1{2\pi i}\int_{\Phi_q(\gamma_i)}\frac{F_q(u)}{u-z}\dd u .
\]
Let \(\zeta\in\gamma_i\). The disc \(B(\zeta,1/4)\) lies in \(U_0\). If \(z\)
is not in its image, then
\(|\Phi_q(\zeta)-z|\ge|\Phi_q'(\zeta)|/16\) by Koebe's theorem. Thus, if this
holds for all \(\zeta\in\gamma_i\),
\begin{equation}\label{eq:cauchybound}
  |J_i(z)|\le\frac8\pi\int_{\gamma_i}|\exp(e^\zeta)|\,|\dd\zeta|\le C,
\end{equation}
because \(|\exp(e^\zeta)|=\exp(e^{\Re\zeta}\cos\Im\zeta)\) and
\(\cos\Im\zeta\le\cos(5\pi/8)<0\) on the unbounded parts of \(\gamma_i\).
By Cauchy's theorem the functions equal to \(J_i+F_q\) in
\(\Phi_q(G_i)\) and to \(J_i\) outside its closure agree for \(i=1,2\)
where both are defined. As \(\gamma_1\) and \(\gamma_2\) are disjoint, they
define an entire function \(f_q\).

The distance between \(\gamma_1\) and \(\gamma_2\) exceeds \(1/2\), so for
every \(z\) the estimate \eqref{eq:cauchybound} applies with \(i=1\) or
\(i=2\). Moreover, \(F_q\) is bounded on \(\Phi_q(G_2\setminus G_1)\).
With \(S=\{\Re\zeta>1,\ |\Im\zeta|<3\pi/4\}\) this gives
\begin{equation}\label{eq:modelfunction}
  |f_q-F_q|\le C\ \text{ in }\Phi_q(S),\qquad
  |f_q|\le C\ \text{ in }\C\setminus\Phi_q(S).
\end{equation}

Let \(|z|=e^t\), \(t>1\), and \(z=\Phi_q(\zeta)\) with \(\zeta\in S\),
\(\theta=\arg\zeta\). Then
\(\Re\zeta=t^q\cos\theta/\cos^q(\theta/q)\le t^q\), since \(\log\cos\) is
concave. Equality holds for \(\theta=0\), so
\begin{equation}\label{eq:modelgrowth}
         M(e^t,f_q)=\exp(\exp(t^q))+O(1)\qquad(t>1).
\end{equation}
In particular \(\log\log M(r,f_q)\sim(\log r)^q\) uniformly in \(q\ge1\), and
\(M(e,f_q)\le C\). Thus the conditions in the theorem hold. By the first part of
Theorem~\ref{thm:switch}, \(\hdim\mathcal A_R\ge1\) also if \((q_n)\) is unbounded.

Next we describe the inverse branches. Let \(\kappa_q(\xi)=(\log\xi)^{1/q}\)
for \(\Re\xi>L\), where \(L\) is large. Then \(\log\xi\in S\), and
\eqref{eq:modelfunction} gives \(f_q(e^{\kappa_q(\xi)})=e^\xi+O(1)\).
This function has a logarithm \(G(\xi)=\xi+O(e^{-\Re\xi})\).
After increasing \(L\) we have \(|G(\xi)-\xi|<1\), and Cauchy's
estimate gives \(|G'-1|\le1/2\). Thus \(G\) is univalent, and
Rouch\'e's theorem on unit circles
shows that its image contains \(\{\Re\eta>L+2\}\).
There \(|(G^{-1})'|\le2\) and \(|G^{-1}(\eta)-\eta|\le1\).
Conversely, if \(|f_q(z)|\) is large, then \(z\in\Phi_q(S)\) and
\(\xi=\exp((\log z)^q)\) has large real part by \eqref{eq:modelfunction}.
Hence \(z=e^{\kappa_q(\xi)}\). It follows that
\(f_q\) is a universal covering of \(\{|w|>K\}\) by
\(\{|f_q|>K\}\) for some \(K\), so \(f_q\in\mathcal B\). We also have
\[
        |\kappa_q'(\xi)|
        =\frac{|\log\xi|^{1/q-1}}{q|\xi|}
        \le\frac1{|\xi|} .
\]
Finally, let \(w=\kappa_q(\xi)\), \(\zeta=\log\xi\) and \(\theta=\arg\zeta\).
Since \(|\Im\zeta|<\pi/2\), we have \(|\theta|\le\pi^2/(4|\zeta|)\) and
\begin{equation}\label{eq:modelstrip}
  |\Im w|\le|\zeta|^{1/q}\frac{|\theta|}q\le3|w|^{1-q}\le3(\Re w)^{1-q},
  \qquad |\Im w|<\pi/2 .
\end{equation}

Let \(U\subset\{\Re w\ge x,\ |\Im w|<\pi\}\) have diameter at most
\(1/4\), where \(x\) is large. The logarithms of the inverse images
of \(\exp U\) under \(f_q\) are the sets
\(U_k=\kappa_q(G^{-1}(U+2\pi ik))\), \(k\in\Z\).
On segments between points of \(U+2\pi ik\) we have
\(|G^{-1}(\eta)|\gtrsim x+|k|\). The derivative estimates give
\(\diam U_k\lesssim\diam U/(x+|k|)\). For \(s>1\) it follows that
\begin{equation}\label{eq:switchpull}
     \sum_{k\in\Z}(\diam U_k)^s
           \le C_s x^{1-s}(\diam U)^s .
\end{equation}

If \((q_n)\) is unbounded, put \(q_*=\infty\) and \(1/q_*=0\).
The upper bound is trivial if \(q_*=1\). Let \(q_*>1\) and
\(s>1+1/q_*\), and choose \(q'\in(1,q_*)\) with \(q'(s-1)>1\). Fix an
integer \(N\) so large that \(\theta_s=C_sN^{1-s}<1\). Let \(X_n\) be the
starting points at time \(n\) whose orbits satisfy \(|z_k|\ge e^N\) for all
\(k\ge n\). Then \(X_n\) lies in the right half-plane, so \(W_n=\log X_n\)
is defined by the principal logarithm. By \eqref{eq:switchpull},
a cover of \(W_{n+1}\) by sets of diameter at most \(1/4\) pulls
back, after intersection with \(W_n\), to a cover of \(W_n\)
with the same mesh bound and at most \(\theta_s\) times the
\(s\)-\emph{cost} (the sum of the \(s\)-th powers of the diameters).

We only need covers of uniformly bounded cost at arbitrarily late
times (compare Fu and Su~\cite[Theorem~2.3 and \S7.2]{FuSu}). Let
\(q_n\ge q'\). By \eqref{eq:modelstrip} the part of \(W_n\) in
\(j\le\Re w<j+1\), \(j\ge N\), can be covered by \(O(j^{q_n-1})\) sets of
diameter at most \(j^{1-q_n}/4\). Pulling back once by
\eqref{eq:switchpull} gives a cover of \(W_{n-1}\) of \(s\)-cost
at most
\[
     C'_s\sum_{j\ge N}j^{q_n-1}j^{s(1-q_n)}j^{1-s}
           = C'_s\sum_{j\ge N} j^{-q_n(s-1)}
           \le C'_s\sum_{j\ge N} j^{-q'(s-1)}=:C''_s<\infty .
\]
Since \(q_n\ge q'\) for infinitely many \(n\), for every fixed \(n_1\) we
obtain covers of \(W_{n_1}\) of cost at most \(C''_s\theta_s^{n-1-n_1}\) for
arbitrarily large \(n\). Hence
\(\mathcal H^s(W_{n_1})=0\) and \(\mathcal H^s(X_{n_1})=0\).
Every escaping orbit belongs to such
a tail from some time \(n_1\) onwards. Taking preimages under the
finite compositions preserves this nullity by local inversion off
their countable critical sets. Countable stability now gives
\(\hdim\{z:|z_n|\to\infty\}\le s\). Let \(s\downarrow1+1/q_*\).
\end{proof}

For periodic repetition this also proves sharpness in
Corollary~\ref{cor:period} with \(q=\max_i q_i\), in any order.
Indeed, escape at the ends of periods implies escape at all
intermediate times, since a bounded subsequence at one stage
would give a bounded subsequence at the ends of periods.

\appendix
\section{A proof using the Nevanlinna characteristic}\label{app:nev}

For entire functions of finite order, Theorem~\ref{global} and
Theorem~\ref{globaljulia} contain the following result. We give a second
proof, which is based on the method of Cui~\cite{Cui} and does not use
Sections~\ref{local}--\ref{sec:haus}.

\begin{theorem}\label{nv:main}
Let \(f\) be a transcendental entire function of finite order and let
\(R>0\) be such that \(M(r)>r\) for all \(r\ge R\). Then
\(\hdim A_R(f)=2\). If \(f\) has no multiply connected Fatou components,
then \(\hdim(A_R(f)\cap J(f))=2\).
\end{theorem}

Cui~\cite[Theorem~1.2]{Cui} proved that \(\hdim(I(f)\cap J(f))=2\) if, in
addition, \(f\) is bounded on a curve tending to infinity. Every large
circle meets this curve, so that \(\log|f|\) takes a large range of values
there. Without the curve, \(|f|\) may vary very little on a circle. In this
case we use that the circular mean of \(\log^+|f|\) increases with the
radius, so that the same values are taken on radial segments. The width of
the annulus on which we do this depends on the radius.

We denote the normalised angular mean by \(\langle\cdot\rangle\) and put
\[
 U_t(\theta)=\log^+|f(e^{t+i\theta})|,\qquad
 V(t)=T(e^t,f)=\langle U_t\rangle,\qquad s(t)=V'_+(t),
\]
where \(T(r,f)\) is the Nevanlinna characteristic.
Then \(V\) is increasing and convex. The Poisson inequality gives
\begin{equation}\label{nv:poisson}
 P(t):=\log M(e^t)\le\frac{e^d+1}{e^d-1}\,V(t+d)\qquad(d>0).
\end{equation}
Since \(P(t)/t\to\infty\) by Cauchy's inequalities, we have
\(V(t)/t\to\infty\) and \(s(t)\to\infty\). For large \(t\) we have
\(s(t)\le V(t+1)-V(t)\le P(t+1)\), so finite order gives
\(\log s(t)=O(t)\).

\subsection{The choice of radii}
The estimate of the logarithmic derivative will involve the mean deviation
\[
 \Theta(t)=\langle (U_t-V(t))^+\rangle .
\]
For a sufficiently large integer \(j_*\) we claim that
\begin{equation}\label{nv:dev}
 \int_{j_*}^X\frac{\Theta(t)}{s(t)}\dd t\lesssim X\quad(X\ge j_*),
 \qquad \Theta(t)\lesssim s(2t)\quad(t\ge j_*).
\end{equation}
On \([0,j_*)\) we put \(\Theta=0\) and replace \(V\) by the linear function
with \(V(0)=0\) and the same value at \(j_*\), keeping \(s=V'_+\). The new
function \(V\) is convex, since
\(V(j_*)\le V(1)+(j_*-1)s(j_*)\le j_*s(j_*)\) for the original one. In
particular \(V(t)\le ts(t)\).

Let \(p\) be the Poisson kernel of the unit disc at radius \(e^{-1}\), with
mean one. Then \(U_t\le p*U_{t+1}\). The function \(U_{t+1}-V(t+1)\) has
mean zero, so its convolutions with \(p\) and with \(p-\min p\ge0\) are
equal. This gives
\begin{equation}\label{nv:contract}
 \Theta(t)\le\alpha\,\Theta(t+1)+V(t+1)-V(t),\qquad
 \alpha=1-\min p<1 .
\end{equation}
We integrate up to \(X-1\) and use \(\Theta\le V\) on the last unit
interval. This gives \((1-\alpha)\int_{j_*}^X\Theta(t)\dd t\le 2V(X)\), which
is also clear for \(X<j_*+1\). Since \(V(X)=\int_0^X s(t)\dd t\), we may
multiply both integrands by \(1/s\) to obtain the first bound in
\eqref{nv:dev}. Here we use that an inequality between integrals over all
initial intervals \([0,X]\) is preserved when both integrands are
multiplied by the same nonnegative decreasing function, as one sees by
integrating over its superlevel sets. For the second bound we iterate
\eqref{nv:contract} \(\lfloor t\rfloor\) times. The differences are at most
\(s(2t)\), and the remainder is at most
\(\alpha^{\lfloor t\rfloor}V(2t)\le 2t\alpha^{\lfloor t\rfloor}s(2t)\).

For integers \(j\ge j_*\) put
\[
 b_j=1+\log_2\frac{s(j+1)}{s(j)}
             +\int_j^{j+1}\frac{\Theta(t)}{s(t)}\dd t .
\]
The first two terms bound the number of intervals into which \((j,j+1)\) is
divided where \(s\) passes \(2s(j),4s(j),\ldots\). By telescoping, finite
order and \eqref{nv:dev},
\begin{equation}\label{nv:budget}
   \sum_{j_*\le j<m} b_j\le c_1m,\qquad
   b_j\lesssim \frac{s(2j+2)}{s(j)} .
\end{equation}
As in \cite[Lemma~2.2]{Cui}, we look for radii at which the construction can
be repeated. A bound for \(b_j\) alone gives no control of the next radius.
We therefore also exclude an interval if too large a part of it leads to
excluded intervals in the next generation.

\begin{lemma}\label{nv:select}
There are constants \(c_2,\gamma>1\) and sets \(\mathcal J_n\), \(n\ge0\),
of integers \(j\ge j_*\), with \(\mathcal J_0\) unbounded, such that
\(b_j\le c_2\gamma^n\) for \(j\in\mathcal J_n\). For every such \(j\) there
are an interval \(I=(x-8h,x+8h)\subset(j,j+1)\) and a number
\(\sigma\ge s(j)\) with
\begin{equation}\label{nv:window}
 \sigma\le s\le2\sigma\ \text{ on } I,\qquad h^{-1}\lesssim b_j,\qquad
                         h\gtrsim\sigma^{-1/5},
\end{equation}
and a \(t\in(x+3h,x+4h)\) with \(\Theta(t)\lesssim b_j\sigma\).
Moreover, there is a finite union \(Y\subset[V(x),V(x+h)]\) of intervals
of total length at least \(\sigma h/2\) such that, for every \(y\in Y\),
\begin{equation}\label{nv:target}
    k=\lfloor y\rfloor\in\mathcal J_{n+1},\qquad
    V(j)\le k,\qquad k+1\le V(j+1).
\end{equation}
\end{lemma}

\begin{proof}
For a measurable set \(E\subset[0,\infty)\) let
\(d(E)=\sup_{X>0}|E\cap[0,X]|/X\). The inverse \(V^{-1}\) is concave and
Lipschitz, so its derivative is decreasing. As above,
\[
 |V^{-1}(E)\cap[0,X]|=\int_0^{V(X)}\mathbf 1_E(y)\,(V^{-1})'(y)\dd y\le Xd(E).
\]
Fix a small \(\eps>0\) and an integer \(m\). Starting with
\(E_{m+1}=\varnothing\), let \(E_n\), for \(n=m,\ldots,0\), be the
union of the intervals \([j,j+1)\), \(j\ge j_*\), for which
\[
 b_j>c_2\gamma^n\quad\text{or}\quad
 |(j,j+1)\cap V^{-1}(E_{n+1})|>\eps .
\]
Since \(E_n\) is a union of such intervals, it suffices to take integers
\(X\) in the definition of \(d(E_n)\). Counting the excluded intervals and using
\eqref{nv:budget}, we obtain
\[
 d(E_n)\le \frac{c_1}{c_2\gamma^n}+\frac{d(E_{n+1})}{\eps}
           \le\frac{2c_1}{c_2\gamma^n}
\]
by induction, if \(\gamma\ge2/\eps\) and \(c_2>2c_1\). For each \(n\) the
sets \(E_n\) increase with \(m\). Their unions satisfy the same bounds and,
by continuity from below, the same exclusion rule. We denote these unions
again by \(E_n\) and let \(\mathcal J_n\) consist of the integers
\(j\ge j_*\) with \([j,j+1)\not\subset E_n\). Then \(\mathcal J_0\) is
unbounded since \(d(E_0)<1\).

Let \(j\in\mathcal J_n\). We divide \((j,j+1)\) into the intervals on which
\(\sigma\le s<2\sigma\), where \(\sigma=2^as(j)\) and \(a=0,1,\ldots\),
ignoring endpoints, and discard those shorter than \(1/(4b_j)\) or
\(\sigma^{-1/5}\). The total discarded length is at most
\(1/4+s(j)^{-1/5}\sum_{a\ge0}2^{-a/5}<1/2\) if \(j_*\) is large.
The integral over \((j,j+1)\) of
\[
        \frac{\Theta}{b_j s}+\frac{1}{\eps}\,\mathbf 1_{V^{-1}(E_{n+1})}
\]
is at most two, so its average over some remaining interval \(I\) is at
most four. This gives \eqref{nv:window} and, by averaging over
\((x+3h,x+4h)\), the number \(t\). Since \(s\le2\sigma\) on \(I\), the part
of \(V(I)\) in \(E_{n+1}\) has length at most
\(8\eps\sigma|I|=128\eps\sigma h\). We take \(\eps\le1/256\).
Removing this part from \([V(x),V(x+h)]\), which has length at least
\(\sigma h\), leaves the required set \(Y\), up to endpoints. The two
inequalities in \eqref{nv:target} hold because
\(V(x)-V(j)\) and \(V(j+1)-V(x+h)\) are at least \(7\sigma h\), and
\(\sigma h\to\infty\) by \eqref{nv:window}. In particular
\(k\ge V(j)\ge j_*\).
\end{proof}

\subsection{Discs over the selected radii}
Put \(r=e^x\). Since \(V(x)\ge 8\sigma h\) and
\(V(x+4h)-V(x)\le8\sigma h\), we have \(T(e^{4h}r,f)\le2T(r,f)\).
This replaces the condition \(T(4r,f)\le KT(r,f)\) in~\cite{Cui}. The
relevant scale is now the increment \(T(e^hr,f)-T(r,f)\asymp\sigma h\).

\begin{lemma}\label{nv:discs}
Let \(j\in\mathcal J_n\), take \(x,h,\sigma,t\) and \(Y\) as in
Lemma~\ref{nv:select}, and put \(L=1+\Theta(t)/\sigma\).
There are at least \(c\sigma^2h^6/L\) univalent maps
\[
 \psi:B(k,10)\longrightarrow
 \Omega_j=\{w:j<\Re w<j+1,\ |\Im w|<4\}
\]
with pairwise disjoint images, where \(k=\lfloor y\rfloor\) for some
\(y\in Y\) depending on \(\psi\). They satisfy
\begin{equation}\label{nv:inverse}
 f(\exp\psi(w))=e^w,\qquad
 \frac{h^2}{L\sigma}\lesssim|\psi'(w)|\lesssim\frac1{\sigma h}
                      \qquad(w\in\overline{B(k,5)}).
\end{equation}
\end{lemma}

\begin{proof}
Put \(f_r(z)=f(rz)\), \(U=\log^+|f_r|\),
\(\mathcal A=\ann{e^{-2h}}{e^{2h}}\) and
\(\mathcal A_Y=\{z\in\mathcal A:U(z)\in Y\}\). We claim that
\begin{equation}\label{nv:cross}
       \int_{\mathcal A_Y} |f_r'/f_r|\dd A\gtrsim h|Y|\gtrsim\sigma h^2 .
\end{equation}
Choose \(y_1<y_2\) dividing \(Y\) into thirds by length. On each circle
\(|z|=e^v\), \(-2h<v<0\), the mean of \(U\) is less than \(V(x)\), and hence
so is its minimum. If the maximum of \(U\) is at least \(y_1\) on all these
circles, then \(U\) takes all values in the first third of \(Y\) on each of
them. For \(h<v<2h\) the maximum exceeds \(V(x+h)\). If the minimum is at
most \(y_2\) on all these circles, then \(U\) takes all values in the last
third of \(Y\) on each of them. Otherwise there are an inner circle on which
\(U<y_1\) and an outer circle on which \(U>y_2\). Then \(U\) takes all values
in the middle third of \(Y\) on every radial segment between them. In each case the
integral of \(|f_r'/f_r|\) with respect to arc length over the part of the
circle or segment in \(\mathcal A_Y\) is at least \(|Y|/3\). Integration
over the radii or the angles gives \eqref{nv:cross}, since \(|z|\asymp1\) in
\(\mathcal A\).

To use the argument of \cite[Lemma~2.5]{Cui} we need a bound of order
\(\sigma\) for a number of zeros. We obtain it for a suitable translate of
\(f\). Put
\(\Phi_a(v)=\langle\log|f(e^{v+i\theta})-a|\rangle\).
The mean of \(\log|w-a|\) over \(|a|=1\) is \(\log^+|w|\), so the mean of
\(\Phi_a(v)\) is \(V(v)\). Thus \(\Phi_a(x)\ge V(x)\) for a set of \(a\) of
positive length. The set \(f(\{|z|=e^t\})\) meets the unit circle in only
finitely many points, by real analyticity and since \(V(t)>0\). We choose
\(a\) outside this set. Since \(\Phi_a\) is increasing,
\[
 V(x)\le \Phi_a(v)\le V(v)+\log2\qquad(v\ge x).
\]
Put \(G=f_r-a\) and \(R_1=e^{t-x}\), so that \(e^{3h}<R_1<e^{4h}\). Let
\(a_1,\ldots,a_N\) be the zeros of \(G\) in \(\overline{B(0,R_1)}\), with
multiplicities. Jensen's formula gives
\[
 Nh\le \Phi_a(t+h)-\Phi_a(t)\le V(t+h)-V(x)+\log2\lesssim\sigma h .
\]
Since \(\log|G(R_1e^{i\theta})|-V(x)\) has nonnegative mean, the mean of its
modulus is at most twice the mean of its positive part. Hence
\[
 \big\langle |\log|G(R_1e^{i\theta})|-V(x)|\big\rangle
       \le 2\big(\Theta(t)+V(t)-V(x)+\log2\big)\lesssim L\sigma .
\]
We differentiate the Poisson--Jensen formula in \(|z|<R_1\) (compare
\cite[Lemma~2.3]{Cui}). The constant \(V(x)\) drops out of the
boundary integral, the differentiated kernel is \(O(h^{-2})\) for
\(|z|\le e^{5h/2}\), and each zero contributes at most \(2/|z-a_\nu|\). Thus
\begin{equation}\label{nv:ld}
 \Lambda(z):=\left|\frac{G'(z)}{G(z)}\right|
 \le C L\sigma h^{-2}+2S(z),\qquad
 S(z)=\sum_{\nu=1}^N\frac1{|z-a_\nu|},
\end{equation}
for \(|z|\le e^{5h/2}\) with \(G(z)\ne0\).

On \(\mathcal A_Y\) we have \(|f_r|\ge e^{V(x)}\), so \eqref{nv:cross} also
holds with \(\Lambda\) in place of \(|f_r'/f_r|\). We discard points of
\(\mathcal A_Y\) in three steps, retaining a fixed proportion of this
integral. First we discard the points with \(\Lambda<c_0\sigma h\), where
\(c_0>0\) is small, using \(|\mathcal A|\lesssim h\).

Next let \(\eta>0\). By the lemma of Fuchs and Macintyre
\cite[Lemma~2.2(i)]{BergweilerPacking} there is a set \(\mathcal E\) of area
\(O(\eta^2h^4/L^2)\) such that \(S\lesssim L\sigma/(\eta h^2)\) outside
\(\mathcal E\). If \(N=0\), we take \(\mathcal E=\varnothing\). The integral
of \(|z-a_\nu|^{-1}\) over \(\mathcal E\) is at most
\(2\sqrt{\pi|\mathcal E|}\), so \eqref{nv:ld} gives
\[
   \int_{\mathcal A_Y\cap\mathcal E}\Lambda\dd A
       \lesssim L\sigma h^{-2}|\mathcal E|+N\sqrt{|\mathcal E|}
       \lesssim \eta\sigma h^2\qquad(\eta\le1).
\]
We fix \(\eta\) sufficiently small and discard \(\mathcal E\).

Finally we fix \(\kappa>1\), to be chosen below, and discard the points
\(\zeta\) with \(\Lambda(\zeta)|\zeta-a_\nu|\le 2\kappa\) for some \(\nu\).
Since \(\Lambda(\zeta)\ge c_0\sigma h\), the loss is at most
\[
  \sum_{\nu=1}^N\int_{|\zeta-a_\nu|\le 2\kappa/(c_0\sigma h)}
           \frac{2\kappa}{|\zeta-a_\nu|}\dd A(\zeta)
       \lesssim \kappa^2/h=o(\sigma h^2)
\]
by \eqref{nv:window}. For each remaining point \(\zeta\) put
\(B_\zeta=B(\zeta,\kappa/\Lambda(\zeta))\). Its radius is \(o(h)\), so
\(B_\zeta\subset B(0,e^{5h/2})\). By the last step \(G\) has no zeros in
\(B_\zeta\) and \(S\le2S(\zeta)\) there. Hence
\[
 \Lambda(\zeta)\ge c_0\sigma h,\qquad
 \Lambda(z)\lesssim L\sigma/h^2\quad(z\in B_\zeta).
\]
In particular \(\Lambda\lesssim L\sigma/h^2\) at the remaining points, so
that they form a set of area at least \(ch^4/L\). We take a maximal family
of disjoint discs with centres \(\zeta\) in this set and common radius
\(\kappa/(c_0\sigma h)\). The discs of twice the radius cover the set, so
there are at least \(c_\kappa\sigma^2h^6/L\) of them. They contain the
corresponding discs \(B_\zeta\).

We return to \(f_r\) on such a disc \(B_\zeta\). Put
\(y=\log|f_r(\zeta)|\in Y\). Since \(y\ge V(x)\ge8\sigma h\) and
\(\Theta(t)\le V(t)\le y+8\sigma h\le2y\), the variation of \(\log|G|\) on
\(B_\zeta\) from its value at \(\zeta\) is at most
\[
 C\kappa L/h^3\lesssim\kappa y/(\sigma h^4)=o(y),
\]
since \(\sigma h^4\to\infty\) by \eqref{nv:window}. Hence
\(|G|\ge e^{y/2}\) on \(B_\zeta\) if \(j_*\) is large, so that
\(f_r\ne0\) and \(|f_r'/f_r|\asymp\Lambda\) there.

Let \(g\) be a branch of \(\log f_r\) on \(B_\zeta\). As in
\cite[Lemma~2.7]{Cui}, we apply Ahlfors' three islands theorem
\cite[Lemma~2.4]{BergweilerPacking} to the function
\(z\mapsto g(\zeta+\kappa z/\Lambda(\zeta))-g(\zeta)\) on the unit disc. It
vanishes at \(0\), where its derivative has modulus at least \(\kappa/2\). Take
three fixed discs of radius \(20\) with disjoint closures and centres on the
imaginary axis. If \(\kappa\) is large enough, a subdomain is mapped
conformally onto one of them. Thus \(g\) has an inverse branch on a disc
\(B(\xi,20)\) with \(\Re\xi=y\) and values in \(B_\zeta\). Adding a multiple
of \(2\pi i\) to \(g\), we may assume that \(|\Im\xi|\le\pi\). Then this disc
contains \(B(k,10)\) for \(k=\lfloor y\rfloor\).

Let \(\psi\) be the composition of this inverse branch with
\(z\mapsto x+\log z\), where the argument of \(\zeta\) is taken in
\([-\pi,\pi]\). Its image lies in \(\Omega_j\), since
\(|\log|\zeta||<2h\) and the radius of \(B_\zeta\) is \(o(h)\). The lower
bound in \eqref{nv:inverse} follows from the upper bound for
\(|f_r'/f_r|\) on \(B_\zeta\). The upper bound follows from Cauchy's
estimate, since the inverse branch takes values in \(B_\zeta\).
\end{proof}

\subsection{Iteration}
\begin{proof}[Proof of Theorem~\ref{nv:main}]
Let \(j_0\in\mathcal J_0\) be large. Starting with
\(C_0=\overline{B(j_0,5)}\), we form at generation \(n\) the sets
\[
    C_n=\Psi_n(\overline{B(j_n,5)}),\qquad
    \Psi_n=\psi_0\circ\cdots\circ\psi_{n-1},\qquad \Psi_0=\operatorname{id},
\]
where \(\psi_i\) is one of the maps of Lemma~\ref{nv:discs} for \(j=j_i\) and
\(j_{i+1}\) is the corresponding \(k\). At each step we use a finite family
of the size given by the lemma. By \eqref{nv:target} we have
\(j_i\in\mathcal J_i\) for all \(i\). Since \(\Omega_j\subset B(j,5)\), each
\(\Psi_n\) is univalent on \(B(j_n,10)\), and the sets of generation \(n+1\)
obtained from \(C_n\) are disjoint compact subsets of its interior.

We use the subscript \(i\) for the data at \(j_i\). By the Koebe distortion
theorem applied to \(\Psi_i\) on \(\overline{B(j_i,5)}\), the sets of
generation \(i+1\) in \(C_i\) occupy a proportion of its area at least
\begin{equation}\label{nv:area}
  c\,\frac{\sigma_i^2 h_i^6}{L_i}
     \left(\frac{h_i^2}{L_i\sigma_i}\right)^2
      =c\,\frac{h_i^{10}}{L_i^3}\gtrsim b_{j_i}^{-13},
\end{equation}
since \(h_i^{-1}\lesssim b_{j_i}\) and \(L_i\lesssim b_{j_i}\). To obtain
bounds which depend only on the generation, put \(\tau_i=V^i(j_0)\),
\(H_i=\log s(\tau_i)\) and \(\Gamma_n=\sum_{i<n}H_i\), and take \(j_0\) so
large that \(\tau_1\ge2(j_0+1)\). By \eqref{nv:target},
\(V(j_i)\le j_{i+1}\) and \(j_{i+1}+1\le V(j_i+1)\). Induction gives
\[
        \tau_i\le j_i,\qquad 2(j_i+1)\le\tau_{i+1},
\]
where we use \(2V(t)\le V(2t)\) for the second inequality. Thus
\(\sigma_i\ge s(j_i)\ge s(\tau_i)\). By \eqref{nv:inverse} and
\eqref{nv:window},
\[
     \diam C_n\le 10\prod_{i<n} C\sigma_i^{-4/5}
                \le d_n:=10\, C^n e^{-4\Gamma_n/5}.
\]
By \eqref{nv:budget} and Lemma~\ref{nv:select},
\(b_{j_i}\lesssim\min\{\exp(H_{i+1}-H_i),\gamma^i\}\).
Hence the proportion in \eqref{nv:area} is at least
\(\delta_i=\exp(-c_3(1+\min\{H_{i+1}-H_i,i\}))\).

The differences \(H_{i+1}-H_i\) telescope, but the last of them may be large
compared with \(\Gamma_n\). We therefore fix an integer \(l\ge2\) and use the
bound in terms of \(i\) for the last \(l+1\) terms. For \(n\ge l\) this gives
\[
 \sum_{i=0}^{n+1}|\log\delta_i|
 \lesssim (l+1)(n+2)+H_{n-l+1}-H_0
 \le(l+1)(n+2)+\frac{\Gamma_n}{l-1},
\]
since the last \(l-1\) terms of \(\Gamma_n\) are at least \(H_{n-l+1}\).
Now \(H_i\to\infty\), so \(n=o(\Gamma_n)\). Dividing by \(\Gamma_n\) and
letting first \(n\to\infty\) and then \(l\to\infty\), we see that the sum is
\(o(|\log d_n|)\). By McMullen's lemma \cite[Proposition~2.2]{McMullen}
(see also \cite[Lemma~3.1]{Cui}), the set \(K\) of points which lie in a set
of generation \(n\) for every \(n\) has Hausdorff dimension two.

It remains to compare the escape rates. Put \(\beta(t)=t+\sqrt t\). By
convexity and \eqref{nv:poisson} with \(d=\sqrt t/2\) we have, for large \(t\),
\[
 V(\beta(t))\ge\frac{t+\sqrt t}{t+\sqrt t/2}\,V(t+\sqrt t/2)
       \ge\left(1+\frac1{4\sqrt t}\right)P(t)\ge \beta(P(t)),
\]
since \(P(t)/t\to\infty\). Choose a large \(t_0\) with \(e^{t_0}\ge R\) and
then \(j_0\ge\beta(t_0)\). Induction gives \(\tau_n\ge\beta(P^n(t_0))\). For
\(w\in K\) we have \(w=\Psi_n(w_n)\) with \(w_n\in\Omega_{j_n}\). Thus
\[
 |f^n(e^w)|=e^{\Re w_n}\ge e^{j_n}\ge e^{\tau_n}\ge M^n(R)\qquad(n\ge0),
\]
so \(\exp K\subset A_R(f)\). As \(\exp\) is locally bi-Lipschitz,
\(\hdim\exp K=2\).

Suppose finally that all Fatou components are simply connected. Then every
circle which surrounds a point of \(J(f)\) meets \(J(f)\). For large \(n\)
the set \(f^n(\exp C_n)=\exp\overline{B(j_n,5)}\) contains the circle
\(|z|=e^{j_n}\), which surrounds a point of \(J(f)\). By complete invariance
\(\exp C_n\) meets \(J(f)\). Since \(\diam C_n\to0\) and \(J(f)\) is closed,
\(\exp K\subset J(f)\).
\end{proof}

\section*{Acknowledgements}
We thank Lasse Rempe for helpful discussions, and in particular for
suggesting that we also consider the packing dimension. We thank Xiao Yao
for discussions on Wiman--Valiron theory and non-autonomous iteration.
The second author acknowledges support from the China
Scholarship Council (CSC No.~202508440485).

\section*{Use of artificial intelligence}
This paper grew out of two approaches to the finite-order case. Cui's
proof in~\cite{Cui} was developed without AI assistance. Using the
Nevanlinna characteristic, Cui selects discs in the \(z\)-plane and
pulls back many pieces from a single annulus for each disc. Drawing on
ideas from Wiman--Valiron theory, Li used AI to develop his initial
proof of the general result (Question~9.9 of Bergweiler and
Rempe~\cite{BR}). In logarithmic coordinates, Li's construction pulls
back families of discs from large squares in the images of local lifts.
At Lasse Rempe's suggestion, Li investigated whether his argument extended
to packing dimension and, with AI assistance, obtained an initial proof
of the result in Question~9.14.

In discussing our approaches, we found that we could shorten the proof
by combining Cui's construction with Li's estimates for local inverse
branches. Appendix~\ref{app:nev} adapts Cui's Nevanlinna argument to the
general finite-order case.

In this paper, we extend the combined construction to direct tracts and
obtain the Hausdorff dimension bound in Question~9.8. Discussions of
escape rates along prescribed tract itineraries led to the result on
finite compositions of entire functions. With further AI assistance, we
extended the estimates to non-autonomous iteration.

We used ChatGPT and Codex (OpenAI) and Claude (Anthropic) extensively
to develop and check the proofs, review the literature, draft parts of the
text and prepare the figures. The second author revised the abstract and
reworked the structure and wording of the introduction. With the help of
Codex and Claude, we formalised the main dimension results in Lean~4.
The separate proof in Appendix~\ref{app:nev} has been formalised only
in part.
We are still working through the details of the proofs and exploring ways
to simplify the arguments and make the paper more readable.

\section*{Note on Question 9.14}
On 7 December 2026, the second author obtained an initial proof of the
packing dimension assertion of Theorem~\ref{global} and circulated a
draft privately on 8 December 2026. On 26 December 2026, D.~Titov~\cite{Titov}
posted a proof answering Question~9.14 in the Physics Commons repository
on GitHub. The two proofs were obtained independently.

\end{document}